\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,graphicx,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{deepsea}{RGB}{19,79,115}
\definecolor{lagoon}{RGB}{14,117,108}
\definecolor{ochre}{RGB}{161,76,28}
\definecolor{mist}{RGB}{238,245,248}
\usepackage[colorlinks=true,linkcolor=deepsea,citecolor=lagoon,urlcolor=deepsea,pdfauthor={Eren Ercan}]{hyperref}
\newcommand{\reslink}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\maprow}[3]{\reslink{#1}& #2 & #3\\[2pt]}
\newenvironment{resultmap}{\par\medskip\noindent\begin{minipage}{\linewidth}
\centering\small\textsc{Table of results}\par\smallskip
\begin{tabular}{@{}p{.073\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule\textbf{Link}&\textbf{Hypotheses}&\textbf{Conclusion}\\\midrule}
{\bottomrule\end{tabular}\end{minipage}\par\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}

\allowdisplaybreaks[2]
\title[Operator-concave bounds for compositions]{Operator-concave bounds for prescribed compositions and sharp Bernstein inequalities}
\author[Eren Ercan]{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Operator-concave bounds for prescribed compositions and sharp Bernstein inequalities}}
\begin{document}
\begin{abstract}
Let $Y_0=X$ and $Y_j=f_j(\Phi_jY_{j-1})$ for prescribed continuous real
functions on compact intervals and unital positive maps. We characterize
every lower bound $Y_q\succeq(\Phi_q\cdots\Phi_1)h(X)$ by a chain of
operator-concave functions between the prescribed scalar functions.
A failed comparison has a finite real witness using only averages of
two orthogonal conjugations at each stage. One chain also treats
families of noncommuting source and payoff pairs. On the positive
half-line, $A\succeq B\succeq0$ implies $F(A)\succeq h(B)$ universally
for continuous nonnegative $F,h$ precisely when a nonnegative operator-monotone
function lies between them. For Bernstein functions the sharp coefficient
for moving positive subunital maps outside $q$ nonlinear blocks after the first map is
$\eta^{\circ q}(1)\downarrow1/2$, where
$\eta(c)=\inf_{t>0}ct/[(1+ct)(1-e^{-t})]$.
In fact $c_q=\eta^{\circ q}(1)=1/2+2/(3q)+O(q^{-2}\log q)$.
The one-step constant is $0.770163492\ldots$.
We determine the largest lower function for a bounded endpoint class
and prove the optimal exponential inequality at every normalized
second-moment cap. The proof determines the attainable logarithmic moments
for any strictly feasible pair of first and second moments. The kernel
of the normalized increment must reduce the normalized first moment,
and this condition suffices with at most $d+2$ atoms for $d$-dimensional output.
Without a cap the second-moment restriction still gives the sharp
constant $0.770163492\ldots$ with just four atoms. A two-sided
order interval gives the sharp finite-depth recurrence even when
the functions have nonzero constant terms.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\begin{resultmap}
\maprow{paths:word:classification}{Continuous functions on reached intervals}{A scalar chain and finite paths characterize universal comparison.}
\maprow{sources:word:common-potentials}{Source families bounded below with compact spectral hull}{One chain suffices for all finite direct sums, including noncommuting payoffs.}
\maprow{order:interleaving}{Bernstein functions and common positive maps}{Iteration of $\eta$ gives the sharp depth coefficients.}
\maprow{order:pick-sandwich}{Two continuous nonnegative bounds}{A positive Pick interpolant characterizes order comparison.}
\maprow{order:general:classification}{Fixed continuous $f\ge0$, $f(0)=0$, $f\ne0$}{The scalar transition determines all finite depths and the limiting constant.}
\maprow{rearrangement:sharp-rearrangement}{Bernstein blocks after the first subunital map}{Sharpness with a shared input, even for mixtures of two exponential kernels.}
\maprow{rearrangement:bounded-word}{Bounded monotone functions satisfying the reciprocal condition}{Endpoint data give the largest lower function.}
\maprow{intervalprop}{Arbitrary continuous nonnegative functions}{Two endpoints describe the closed range of ordered pairs at each step.}
\maprow{logrange}{$H^2\prec Q\prec H$}{A reducing subspace criterion decides attainment on the whole boundary.}
\maprow{bestmoment}{$\Phi(X^2)=I$, $0<X\preceq\sqrt M I$}{The resolvent of the two-moment bound is optimal, already with two-dimensional output.}
\maprow{kernels:exp:completion}{Normalized positive tuple under a spectral cap}{The simplex matrix achieves the optimal block bound.}
\end{resultmap}

\section{Comparison through a sequence of maps}
Throughout, UCP means unital and completely positive. The order of
the functions in a composition matters even when their scalar composite
is the identity. Consider $x^2$ followed by $\sqrt{x}$ on the positive
half-line. Operator concavity of the square root allows the maps to
move outside with coefficient one. In reverse order no nonzero
nonnegative lower function works. Figure~\ref{paths:fig:word-order}
illustrates the differing orders.

Let the maps be unital and positive, and take the $f_j$ continuous and real on successive compact intervals. With $Y_0=X$,
$Y_j=f_j(\Phi_jY_{j-1})$, and $\Psi=\Phi_q\cdots\Phi_1$, its universal
lower comparisons are precisely those admitting
\[
 h\le u_1,\qquad u_j\le u_{j+1}\circ f_j,
 \qquad u_q\le f_q,
\]
where each $u_j$ is operator concave on the interval reached before
$f_j$. Theorem~\ref{paths:word:classification} proves necessity as well
as sufficiency, and expresses these functions using positive scalar
measures. It allows arbitrary continuous real nonlinearities.
Every failed comparison has a finite real witness formed from averages
of two orthogonal conjugations.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{arbitrary-operator-composition.pdf}
\caption{The order of the nonlinearities is retained by the scalar
criterion. Take $\Phi_1=\operatorname{id}$ and the displayed bistochastic
$\Phi_2=\Phi_\varepsilon$. In the first vector state, the two outputs
are $\sqrt\varepsilon$ and $\varepsilon^2$, although both scalar
composites are $x$. The potentials $u_1=x$, $u_2=\sqrt x$ certify the
first comparison. Scaling the initial nonzero eigenvalue to $b$ and
letting $\varepsilon$ tend to zero forces every nonnegative lower
function for the second order to vanish. The general proof realizes
every finite admissible scalar path by the same class of maps.}
\label{paths:fig:word-order}
\end{figure}

The Bernstein and bounded endpoint classes below give explicit
evaluations of this criterion and sharp coefficients at every depth.

A Bernstein function is a nonnegative smooth function on $(0,\infty)$ whose derivative is completely monotone. Thus
$(-1)^{k-1}f^{(k)}\ge0$ for every integer $k\ge1$. We use its finite continuous extension to zero. Such functions are precisely the functions
\[
 f(x)=\alpha+\beta x+\int_{(0,\infty)}(1-e^{-sx})\,\rho(ds),
 \qquad
 \alpha,\beta\ge0,\quad \int(1\wedge s)\,\rho(ds)<\infty;
\]
see \cite[Chapter~3]{SSV}. Fractional powers $x^p$, $0<p\le1$, $\log(1+x)$, and $1-e^{-x}$ are examples. The class is closed under positive sums and finite composition.

For bounded selfadjoint operators, $A\succeq B$ means that $A-B$ is nonnegative. For unbounded nonnegative selfadjoint operators, it means
$D(A^{1/2})\subseteq D(B^{1/2})$ and
$\norm{A^{1/2}v}\ge\norm{B^{1/2}v}$ on $D(A^{1/2})$.
The notation $X>0$ in a C*-algebra means positive invertibility.
A positive map sends nonnegative elements to nonnegative elements; it is unital when $\Phi(I)=I$ and subunital when $\Phi(I)\preceq I$.

For arbitrary continuous nonnegative $F,h$, a complete scalar test for their universal operator comparison is
\begin{equation}
 \boxed{\quad
 \bigl[A\succeq B\Longrightarrow F(A)\succeq h(B)\bigr]
 \quad\Longleftrightarrow\quad
 \exists\,g\text{ operator monotone}:\ h\le g\le F.
 \quad}
 \label{order:intro:pick}
\end{equation}
Theorem~\ref{order:pick-sandwich} proves both directions. Its scalar separation criterion detects failure using finitely many scalar values. Theorem~\ref{order:general:classification} then identifies every continuous nonnegative function vanishing at zero whose comparison constant stays positive through arbitrary positive maps. The Bernstein class gives an explicit sharp instance of this classification.

Consider a comparison $A_0\succeq B_0\succeq0$ and apply the same positive operations to both sides. A positive linear map preserves its coefficient. A Bernstein function changes the coefficient according to one scalar function:
\begin{equation}
 A\succeq cB
 \quad\Longrightarrow\quad
 f(A)\succeq\eta(c)f(B),
 \qquad
 \eta(c)=\inf_{t>0}\frac{ct}{(1+ct)(1-e^{-t})}.
 \label{order:intro:transition}
\end{equation}
The key identity is $\eta(c)=c$ for $0<c\le1/2$. Starting from coefficient one, successive functional calculi therefore give
\[
 c_0=1,\qquad c_{j+1}=\eta(c_j),\qquad
 c_j\downarrow\tfrac12.
\]
This proves a bound for arbitrarily long constructions. Theorem~\ref{order:interleaving} proves that every finite-depth coefficient is optimal, while Proposition~\ref{order:operations} includes Schur complements, parallel sums and jointly monotone homogeneous operations. The bound depends on the greatest number of nonlinear stages along a path, and is independent of the number of branches.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=\textwidth]{bernstein_composition.pdf}
 \caption{A fixed interval of comparison coefficients controls arbitrary depth. Left: the sharp transition $\eta$ fixes every $c\le1/2$; the coefficient for an initially ordered pair is $\eta(1)=\kappa_0$. Right: the optimal coefficients $c_n$ decrease to $1/2$. Positive maps and the homogeneous operations in Proposition~\ref{order:operations} preserve the current coefficient. The dashed decaying curve shows the product $\kappa_0^n$, whereas the transition retains the order information needed at the next stage. The curves illustrate the analytic proof, including the two-dimensional sharpness construction.}
 \label{order:fig:composition}
\end{figure}

Theorems~\ref{order:word} and \ref{order:perspective-word} also compare two arrangements of the same operations. Positive subunital maps can be moved outside the scalar composition with coefficient at least $1/2$. Normalizing a positive map relative to its current base gives the corresponding statement for operator perspectives without a subunitality assumption.

The complete Bernstein functions are operator monotone and operator concave, so their order and Jensen coefficients are $1$ \cite[Chapters~6 and~12]{SSV}. Theorems~\ref{kernels:exp:bernstein} and \ref{kernels:exp:jensen} determine the coefficient valid throughout the full Bernstein class:
\begin{equation}
 \boxed{\qquad
 \kappa_0=\min_{t>0}\frac{t}{(1+t)(1-e^{-t})}
 =0.770163492\ldots.
 \qquad}
 \label{eq:bernstein-intro-constant}
\end{equation}
The stronger combined statement is
\begin{equation}
 \Phi(I)\preceq I,\quad \Phi(X)\preceq Y
 \quad\Longrightarrow\quad
 f(Y)\succeq\kappa_0\Phi(f(X)).
 \label{eq:bernstein-intro-dominated}
\end{equation}
No complete-positivity assumption or spectral condition number enters this bound. In particular, a contraction $T$ satisfying $T^*AT\preceq B$ obeys
$T^*f(A)T\preceq\kappa_0^{-1}f(B)$. Thus the comparison of squared Hilbert seminorms has factor $\kappa_0^{-1}$, and the corresponding norm of $T$ is at most $\kappa_0^{-1/2}$.

The decisive scalar comparison is
\[
 \kappa_0(1-e^{-t})\le\frac{t}{1+t}\le1-e^{-t}.
\]
Replacing each exponential kernel in the Bernstein representation by its resolvent kernel produces
\begin{equation}
 \widetilde f(x)
 =\alpha+\beta x+\int_{(0,\infty)}\frac{sx}{1+sx}\,\rho(ds),
 \qquad \kappa_0 f\le\widetilde f\le f.
 \label{eq:bernstein-intro-comparator}
\end{equation}
The function $\widetilde f$ preserves both operator order and positive-map Jensen inequalities. Using it throughout the comparison gives the single coefficient in \eqref{eq:bernstein-intro-dominated}. A two-dimensional family with one eigenvalue tending to zero and the other to infinity forces the same scalar ratio, proving operator optimality.

A previous comparison for the Riemann $\xi$ function
\cite[Theorem C]{xi} uses a specific chain of operator-monotone
minorants obtained by estimating the contribution of its zeros.
Here the functions are prescribed independently, and the necessity
of an operator-concave chain is part of the conclusion.

The comparator in \eqref{eq:bernstein-intro-comparator} is established: Grzywny, Le\.{z}aj and Trojan use this construction and scalar comparability in \cite[Lemma~2.9]{GLT}. Operator Jensen inequalities for operator convex or concave functions are classical; we use the formulation of Hansen and Pedersen \cite[Theorem~2.1]{HansenPedersen}. For one stage with $h=f_1$ the criterion reduces to operator concavity.
The general two-bound statement also belongs to the classical setting
of Hilbert-couple interpolation. Donoghue \cite{Donoghue} treats the
case of one interpolation function. Here the lower and upper functions
can be prescribed separately. The classification uses Ameur's contraction theorem for Hilbert couples \cite[Theorem~2.2]{refAmeurCalderon}; the positive Pick representation is classical.

For all positive concave functions, the classical comparison with positive Pick functions has sharp factor $2$, and the corresponding Hilbert-couple interpolation norm has sharp factor $\sqrt2$; see Ameur \cite[Lemma~1.1 and Theorems~2.1, 2.6]{Ameur}. Theorem~\ref{kernels:exp:approximation} and Corollary~\ref{kernels:jensen:singlecouple} determine the sharp constants $\kappa_0^{-1}$ and $\kappa_0^{-1/2}$ on the Bernstein class. The approximation result is optimal over every possible complete Bernstein minorant. The interpolation result is sharp for one finite-dimensional Hilbert couple.

For the moment applications, the quantity $\exp(\Phi(\log X))$ is the operator-valued determinant studied by Fujii, Nakamura and Seo \cite{FNS}. The normalization $\Phi(X^2)=I$ makes $\Phi X$ a contraction. Its defect from $I$ then controls the exponential, and the one-sided bound $X\preceq\sqrt2 I$ improves that control to
\[
 \exp(2\Phi(\log X))\preceq\frac{3(\Phi X)^2-I}{2}.
\]
The coefficient $3/2$ is certified explicitly; Section~\ref{sec:bernstein-variational} gives a larger coefficient determined by a scalar variational formula. The proof needs the first two moments of $X$ and no uniform lower spectral bound beyond invertibility of the individual input.

\section[Arbitrary prescribed compositions]{Scalar criteria for arbitrary prescribed compositions}
\label{paths:sec:general-word}

Fix a nondegenerate compact interval $I_0=[a_0,b_0]$ and continuous real
functions $f_1,\ldots,f_q$ on the successive reached intervals
\[
 F_0(x)=x,\qquad F_j=f_j\circ F_{j-1},\qquad I_j=F_j(I_0).
\]
For compatible unital positive maps between unital C*-algebras, put
\begin{equation}
 Y_0=X,\qquad Y_j=f_j(\Phi_jY_{j-1}),\qquad
 W_\Phi(X)=Y_q,\qquad \Psi=\Phi_q\circ\cdots\circ\Phi_1.
 \label{paths:word:definition}
\end{equation}
The input $X$ is selfadjoint with spectrum in $I_0$. Positivity and
unitality keep every intermediate spectrum in its stated interval.

\begin{theorem}[Criterion for an arbitrary prescribed composition]
\label{paths:word:classification}
Let $h:I_0\to\R$ be continuous. The following are equivalent.
\begin{enumerate}
\item For every input and map sequence in \eqref{paths:word:definition},
\[
 W_\Phi(X)\succeq\Psi(h(X)).
\]
\item There are continuous operator-concave functions
$u_j:I_{j-1}\to\R$, $1\le j\le q$, satisfying
\begin{equation}
 \boxed{\qquad
 h\le u_1,\qquad u_j\le u_{j+1}\circ f_j\ (j<q),\qquad
 u_q\le f_q.
 \qquad}
 \label{paths:word:potentials}
\end{equation}
\item Every scalar path in Definition~\ref{paths:word:path} satisfies
$\int f_q\,d\mu_q\ge\int h\,d\mu_0$.
\item The preceding assertion holds for finitely supported scalar paths.
\end{enumerate}
It suffices in the first condition to test finite real symmetric matrices
on one common $M_D$ and maps
\begin{equation}
 \Phi_j(Z)=\tfrac12(U_jZU_j^T+V_jZV_j^T),
 \qquad U_j,V_j\text{ real orthogonal}.
 \label{paths:word:two-conjugations}
\end{equation}
Every strict failure has such a witness. If a finite scalar path has $n_j$
atoms at level $j$, it has a witness with
$D\le n_0+\sum_{j=1}^q(n_j-1)$.
Each potential in the second condition may be written using an affine
function and a finite positive scalar measure as in
\eqref{paths:word:positive-representation}.
\end{theorem}

If $I_j$ is a singleton for some $j<q$, all later outputs are a fixed
scalar $c$. The criterion reduces to $h\le c$, and constant potentials
give \eqref{paths:word:potentials}. Below $I_0,\ldots,I_{q-1}$ are
nondegenerate; $f_q$ is allowed to be constant.

The sufficiency of \eqref{paths:word:potentials} is a backward use of
Jensen's inequality:
\begin{align*}
 f_q(\Phi_qY_{q-1})
 &\succeq u_q(\Phi_qY_{q-1})
 \succeq\Phi_q(u_q(Y_{q-1}))\\
 &=\Phi_q\bigl((u_q\circ f_{q-1})(\Phi_{q-1}Y_{q-2})\bigr)
 \succeq\Phi_q\bigl(u_{q-1}(\Phi_{q-1}Y_{q-2})\bigr).
\end{align*}
Continue to $u_1$ and then use $u_1\ge h$. This proof uses operator
concavity of the potentials. The prescribed functions can have arbitrary
changes of monotonicity and curvature.

\subsection{Scalar transition measures}

For $I=[a,b]$, $L=b-a>0$, define
\begin{equation}
 k_{I,s}(x)=\frac{(x-a)(b-x)}{b-x+s(x-a)},\qquad s>0.
 \label{paths:word:kernel}
\end{equation}
\begin{definition}\label{paths:word:path}
Two probabilities $\alpha,\beta$ on $I$ form an admissible transition if
\begin{equation}
 \int x\,d\alpha=\int x\,d\beta,\qquad
 \int k_{I,s}\,d\alpha\ge\int k_{I,s}\,d\beta\quad(s>0).
 \label{paths:word:transition}
\end{equation}
On a singleton interval, its unique pair of probability measures is declared admissible.
Put $f_0=\operatorname{id}$. A scalar path consists of a probability
$\mu_0$ on $I_0$ and probabilities $\mu_j$ on $I_{j-1}$, $1\le j\le q$,
such that $(\mu_j,(f_{j-1})_\#\mu_{j-1})$ is an admissible transition
at every stage.
\end{definition}

The constraints are linear in the measures. For finite supports their
kernel inequalities are rational inequalities in one scalar variable
$s>0$. Multiplication by the positive denominators converts each
transition test to nonnegativity of a univariate polynomial on $(0,\infty)$.

Every kernel \eqref{paths:word:kernel} is operator concave. After
translation to $[0,L]$, for $s\ne1$,
\begin{equation}
 k_{[0,L],s}(x)
 =-\frac{x}{s-1}+\frac{Ls}{(s-1)^2}
 -\frac{sL^2}{(s-1)^2}\frac1{L+(s-1)x}.
 \label{paths:word:resolvent}
\end{equation}
The inverse is operator convex, and its denominator is positive on the
whole interval. For $s=1$, the kernel is $x-x^2/L$.

Given an operator composition and a state $\omega$ on its last algebra,
pull that state backwards through the maps and put $A_0=X$. Let $\mu_0$ be the spectral
law of $X$ in the initial pulled-back state, and let $\mu_j$ be that of
$A_j=\Phi_jY_{j-1}$ in the state at stage $j$. Unitality preserves mass.
The identity $A_j=\Phi_j(f_{j-1}(A_{j-1}))$ preserves the means, and
Jensen for \eqref{paths:word:kernel} gives
\eqref{paths:word:transition}. Moreover,
\begin{equation}
 \omega(W_\Phi(X))=\int f_q\,d\mu_q,
 \qquad \omega(\Psi(h(X)))=\int h\,d\mu_0.
 \label{paths:word:state-cost}
\end{equation}
Thus the scalar criterion implies the operator comparison. This argument
uses states on arbitrary unital C*-algebras and requires positivity of
the maps, with no further hypothesis.

\subsection{A compression for every scalar transition}

\begin{lemma}[Compression realization]\label{paths:word:compression}
Let $A,B$ be real symmetric matrices with spectra in $[a,b]$, and let
$u,v$ be real unit vectors. Suppose their vector spectral measures obey
\eqref{paths:word:transition}. There are a real symmetric $C$ with
spectrum in $[a,b]$ and a real isometry $V$ such that
\begin{equation}
 V^*(B\oplus C)V=A,\qquad Vu=v\oplus0.
 \label{paths:word:completion}
\end{equation}
The dimension of $C$ is at most $\dim A-1$.
\end{lemma}

\begin{proof}
Translate to $a=0$ and put $L=b-a$. First suppose both spectra lie in
$(0,L)$. On the domain of $A$, take the Hilbert couple with squared
forms $A$ and $LI-A$; on the domain of $B$, use $B$ and $LI-B$.
The quadratic $K$-functional is
\[
 K(t,u)=\left\langle u,
 \frac{tA(LI-A)}{A+t(LI-A)}u\right\rangle
 =\langle u,k_{[0,L],1/t}(A)u\rangle.
\]
Ameur's relative $K$-property for Hilbert couples
\cite[Theorem I and Section 2]{refAmeurHilbert} therefore gives $T$ with
\begin{equation}
 Tu=v,\qquad T^*BT\preceq A,\qquad
 T^*(LI-B)T\preceq LI-A.
 \label{paths:word:couple-contraction}
\end{equation}
The quadratic normalization in this application is essential: both
endpoint inequalities have coefficient one. The data are real; taking
the real part of a complex $T$ preserves the inequalities by convexity
of the quadratic forms, so $T$ may be real.

Set $S=I-T^*T$ and $Q=A-T^*BT$. Addition and rearrangement of
\eqref{paths:word:couple-contraction} give $0\preceq Q\preceq LS$.
On the support of $S$, put $C=S^{-1/2}QS^{-1/2}$, so
$0\preceq C\preceq LI$ and $Q=S^{1/2}CS^{1/2}$.
Because $Tu=v$ and both vectors are unit, $S^{1/2}u=0$.
The map $V=(T,S^{1/2})^T$, with the second component restricted to
the support of $S$, is an isometry with
\eqref{paths:word:completion}. Its auxiliary space has dimension
at most $\dim A-1$.

For endpoint spectra add $\varepsilon I$ to both endpoint forms.
The interval becomes $[0,L+2\varepsilon]$ and $x$ becomes
$x+\varepsilon$. Put
\[
 d=L+\varepsilon(1+s),\qquad
 r=\frac{sL+\varepsilon(1+s)}{d}.
\]
Direct differentiation shows that
\begin{equation}
 k_{[0,L+2\varepsilon],s}(x+\varepsilon)
 -\frac{s(L+2\varepsilon)^2L}{r d^3}\,k_{[0,L],r}(x)
 \quad\text{is affine in }x.
 \label{paths:word:regularization}
\end{equation}
Equal masses and means cancel the affine part, so every regularized
$K$-inequality holds. The resulting $T_\varepsilon$ are contractions
and send $u$ to $v$. A convergent subsequence gives
\eqref{paths:word:couple-contraction} at the endpoints. The same
completion and translation prove the lemma.
\end{proof}

Represent a finite scalar law $\mu_j$ by its diagonal support matrix
$A_j$ and a vector $u_j$ whose coordinates are the square roots of its
weights. At stage $j$, apply Lemma~\ref{paths:word:compression} to
$A_j,u_j$ and $f_{j-1}(A_{j-1}),u_{j-1}$. The auxiliary block $C$
has eigenvalues in $I_{j-1}=F_{j-1}(I_0)$. Choose a scalar prefix
preimage for each eigenvalue, and add those scalar histories as
direct-sum identity maps at every preceding stage. An orthogonal change
of basis at the last such stage realizes the required $C$.
All added vector coordinates are zero, so every preceding vector
spectral measure and the initial $h$-cost remain unchanged.

Iteration realizes the full scalar path by compressions. Stage $j$
adds at most $n_j-1$ dimensions, which proves the dimension bound in
Theorem~\ref{paths:word:classification}. The retained dimensions
decrease along the resulting composition. On one common $M_D$, extend
each isometry to an orthogonal matrix and pinch into its next retained
subspace and complement. If $P$ is the retained projection and
$J=2P-I$, this pinching is
\[
 Z\longmapsto PZP+(I-P)Z(I-P)=\tfrac12(Z+JZJ).
\]
After the change of basis it has form
\eqref{paths:word:two-conjugations}. The unused block stays outside
the tested vector at every later stage. Both the nonlinear output
and propagated $h$-cost therefore have the required scalar values.
Every strict finite scalar violation gives a finite bistochastic
witness. By continuity, an inward affine perturbation of the initial
matrix preserves any strict violation and makes its spectrum interior.

\subsection{Finite scalar paths suffice}

Two compactness points are needed: a uniformly strict feasible path,
and quadrature which preserves the means while controlling all kernels.
Choose a finite $S\subset I_0$ containing preimages under every $F_j$,
$0\le j<q$, of both endpoints of $I_j$. Give all points of $S$
positive initial mass, fix $0<\eta<1$, and recursively set
\begin{equation}
 \sigma_j=(f_{j-1})_\#\mu_{j-1}^{\circ},\qquad
 m_j=\int x\,d\sigma_j,\qquad
 \mu_j^{\circ}=\eta\sigma_j+(1-\eta)\delta_{m_j}.
 \label{paths:word:strict-path}
\end{equation}
The inherited $\eta$-components give $\sigma_j$ positive mass at both
endpoints; in particular $m_j$ is interior.

Normalize $K_{I,s}=(1+s)k_{I,s}$. On $[0,L]$,
$0\le K_{I,s}\le L$, since
\[
 L(L-x+sx)-(1+s)x(L-x)=(L-x)^2+sx^2.
\]
For fixed $x$, the kernel is continuous in the compactified parameter
$s\in[0,\infty]$. At $s=0$ its limit is $x$ for $x<L$ and zero
at $x=L$; at $s=\infty$ it is $L-x$ for $x>0$ and zero at $x=0$.
The Jensen gap $K_{I,s}(m_j)-\int K_{I,s}\,d\sigma_j$ is positive
for finite $s$ by strict scalar concavity. Its parameter endpoint
limits are respectively $L\sigma_j(\{L\})$ and
$L\sigma_j(\{0\})$. Dominated convergence therefore makes its
minimum over the compactified parameter strictly positive.
Mixing a violating path with a small positive multiple of
\eqref{paths:word:strict-path} preserves the violation and produces
a uniform positive normalized gap at every transition.

For any probability on a compact interval, finite quadrature can
approximate its normalized kernel integrals uniformly in $s$, while
preserving any fixed finite list of bounded measurable integrals.
Indeed,
\[
 \partial_s K_{[0,L],s}(x)
 =\frac{x(L-x)(L-2x)}{(L-x+sx)^2}.
\]
Split the interval at $L/2$. The kernel is monotone in the parameter
on each half, and its integrated values are continuous in that
compactified parameter. Choose a finite parameter grid on which the
successive changes of those integrals are small. Finite positive
quadrature can match both half-interval integrals at all grid points
and the prescribed extra integrals. Monotonicity bounds the errors
between grid points. The same argument applies to
$K_{I_j,s}(f_j(x))$, splitting by whether $f_j(x)$ is below or above
the midpoint of $I_j$.

The finite quadrature assertion follows from the finite-dimensional
convex-hull theorem for a barycentre of bounded measurable functions;
see \cite[Corollary 2]{refBayerTeichmann}. One proof takes the
expectation in the closed convex hull. If it lies on a proper
supporting face, the supporting affine functional vanishes almost
surely, and one restricts to that face. After at most the ambient
dimension many restrictions, the point is in the relative interior
of the convex hull and is a finite convex combination of values.

At each level include $1,x,f_j(x)$ among the matched integrals,
as applicable, together with $h$ at the initial level and $f_q$ at the
final level. All mean equations and both endpoint costs are then
preserved. Take each uniform kernel error smaller than half the least of the
strict gaps just constructed. This gives a finite admissible path
with the same strict violation, proving the equivalence of conditions
3 and 4 in Theorem~\ref{paths:word:classification}.

\subsection{Duality produces a chain of potentials}

Consider the compact product of the probability spaces at all levels,
with the weak topology, and write
\[
 C=\int f_q\,d\mu_q-\int h\,d\mu_0,\qquad
 H_j=\int x\,d\mu_j-\int f_{j-1}\,d\mu_{j-1}.
\]
For every finite $s>0$, the kernel gaps $G_{j,s}$ are continuous affine
functionals on this product. Suppose the scalar criterion holds.
For every $\varepsilon>0$, compactness and the finite-intersection
property give finitely many kernel constraints which, together with
$H_j=0$, already force $C> -\varepsilon$.

The resulting finite-dimensional moment problem has strong linear
programming duality. Here is an explicit constraint qualification.
The path \eqref{paths:word:strict-path} has every chosen kernel gap
strictly positive and every level has positive masses at both
endpoints. Varying endpoint weights at levels $1,\ldots,q$ changes
the $q$ mean constraints through a triangular matrix with nonzero
diagonal entries $|I_{j-1}|$. Thus arbitrary small changes of the
mean constraints can be made while retaining strict kernel gaps.
Mix with a relative-interior point of the finite moment body and
correct the resulting small mean changes using those endpoint weights.
This gives relative strict feasibility, so finite-dimensional convex
duality applies.

Consequently there are real $\lambda_j$ and nonnegative
$\tau_{j\ell}$ for which
\[
 \min\left(C-\sum_j\lambda_jH_j
              -\sum_{j,\ell}\tau_{j\ell}G_{j,s_{j\ell}}\right)
 \ge-\varepsilon.
\]
Put $v_j(x)=\lambda_jx+\sum_\ell\tau_{j\ell}k_{I_{j-1},s_{j\ell}}(x)$.
The minimum separates into the sum of
\[
 m_0=\min(v_1-h),\qquad
 m_j=\min(v_{j+1}\circ f_j-v_j)\ (j<q),\qquad
 m_q=\min(f_q-v_q).
\]
Set $c_q=m_q$ and $c_j=m_j+c_{j+1}$ backwards. Then
$u_j=v_j+c_j$ satisfy
\begin{equation}
 h-\varepsilon\le u_1,
 \qquad u_j\le u_{j+1}\circ f_j,
 \qquad u_q\le f_q.
 \label{paths:word:approximate-potentials}
\end{equation}
Each is an affine function plus a finite positive sum of kernels.
Prefix surjectivity and the chain imply the common bounds
$\min h-\varepsilon\le u_j\le\max f_q$.

To remove the approximation error, normalize
\[
 p_{I,s}(x)=\frac{2(1+s)}{L}k_{I,s}(x).
\]
This function vanishes at both spatial endpoints, equals one at the
midpoint, and lies between zero and two. Write each approximate
potential as its endpoint chord $\ell$ plus
$\int p_{I,s}\,d\eta(s)$, where $\eta$ is a finite positive measure.
The chord coefficients are uniformly bounded, and
$\eta((0,\infty))=u((a+b)/2)-\ell((a+b)/2)$ is uniformly bounded.
Extract limits of the chord endpoints and weak limits of these
measures on $[0,\infty]$.

At each interior spatial point, the integrand is continuous in the
compactified parameter. Its limits at $s=0$ and $s=\infty$ are
$2(x-a)/L$ and $2(b-x)/L$. Absorb the parameter endpoint atoms
into the affine part. The resulting function is
\begin{equation}
 \boxed{\qquad
 u(x)=\ell(x)+\int_{(0,\infty)}
 \frac{2(1+s)}{b-a}
 \frac{(x-a)(b-x)}{b-x+s(x-a)}\,\eta(ds),
 \qquad \eta\ge0\text{ finite}.
 \qquad}
 \label{paths:word:positive-representation}
\end{equation}
Bounded convergence extends the integral continuously to the spatial
endpoints, where it is zero. The new endpoint values have increased
from their old limiting values by the nonnegative parameter endpoint
atoms. Operator concavity passes first on interior spectra and then
to the closed interval by continuity.

For an interior $x$, if $f_j(x)$ is interior, pass
\eqref{paths:word:approximate-potentials} directly. If $f_j(x)$ is
an endpoint, its new target value is at least the limit of the old
endpoint values, so the same inequality still passes. Extend the
source variable to its endpoints by continuity. The initial and
terminal inequalities pass by the same interior-then-continuity
argument. This proves \eqref{paths:word:potentials} and
completes Theorem~\ref{paths:word:classification}.

\subsection{The half-line, subunital maps, and optimal coefficients}

\begin{corollary}\label{paths:word:halfline}
Let $f_1,\ldots,f_q,h$ be arbitrary continuous nonnegative functions
on $[0,\infty)$, all vanishing at zero. Their universal comparison
\eqref{paths:word:definition} for positive subunital maps and bounded
positive inputs holds if and only if the scalar or potential criterion
of Theorem~\ref{paths:word:classification} holds on $[0,M]$ for every
finite $M$.
Equivalently, one chain of continuous nonnegative operator-concave
potentials, vanishing at zero, satisfies
\eqref{paths:word:potentials} on all the closed reached intervals.
Every strict failure has a finite witness of
\eqref{paths:word:two-conjugations}.
\end{corollary}

\begin{proof}
Unitalize each subunital map by
\[
 \widetilde\Phi(a\oplus z)
   =\bigl(\Phi(a)+z(I-\Phi(I))\bigr)\oplus z.
\]
Starting with $X\oplus0$, every additional coordinate stays zero.
Thus the compact unital criterion gives precisely the subunital one.
On each compact reached interval the potentials are nonnegative by
$u_1\ge h$ and prefix surjectivity. Their values at zero are zero:
the terminal bound and the chain propagate this fact backwards.

The closed reached intervals are the closures of $\bigcup_{M>0}I_j(M)$,
which includes finite unattained upper endpoints.
Let $M\uparrow\infty$. On every compact interior subinterval, the
potentials are bounded below by zero and above by the continuous tail
composite $f_q\circ\cdots\circ f_j$. Scalar concavity gives local
equicontinuity, hence a diagonal locally uniform limit. At a finite
upper endpoint use the finite one-sided limit. For a fixed interior
$x$, if $f_j(x)=0$ then every target value there is zero. Otherwise $f_j(x)$ is eventually interior or is the full reached
upper endpoint. In the latter case the reached endpoint has already
stabilized once $x$ lies in the source interval. Concavity gives
$\limsup u_{j+1}^{(M)}(R)\le u_{j+1}(R-)$, so the chain still passes.
At zero all approximants vanish. The bound $u_q\le f_q$ forces
continuity at zero of $u_q$, and the chain and $f_j(0)=0$ propagate
it backwards. Extend source endpoints by continuity. These are the
required global potentials. Conversely, repeated subunital Jensen
proves the comparison.
\end{proof}

On an unbounded reached interval the nonnegative operator-concave
potential is operator monotone, so it has the positive Pick form
\[
 u(x)=b x+\int_{(0,\infty)}\frac{x}{x+s}\,\nu(ds),
 \qquad b\ge0,\qquad\int\frac1{1+s}\,\nu(ds)<\infty.
\]
On a bounded interval use \eqref{paths:word:positive-representation}.
Thus the criterion consists entirely of scalar functions or positive
scalar measures on the individual reached intervals.

\begin{corollary}[Sharp coefficient]\label{paths:word:coefficient}
For the nonnegative setting of Corollary~\ref{paths:word:halfline}, the
largest coefficient in $W_\Phi(X)\succeq c\Psi(F_q(X))$, provided
$F_q$ is not identically zero, is
\begin{equation}
 c_* =\inf
 \frac{\int f_q\,d\mu_q}{\int F_q\,d\mu_0},
 \label{paths:word:optimal-ratio}
\end{equation}
over finite admissible paths with positive denominator and over finite
initial intervals. The same infimum is obtained using arbitrary
positive subunital maps or only the finite bistochastic maps
\eqref{paths:word:two-conjugations}.
\end{corollary}

The explicit bounded-class theorem below evaluates this criterion as
$h\le G_F$. Different prescribed lists with the same scalar composite
can otherwise have different admissible lower functions.
For $(f_1,f_2)=(x^2,\sqrt{x})$, the potentials $u_1=x$, $u_2=\sqrt{x}$
show that the largest lower function is $h=x$; scalar identity maps
prove maximality. For $(f_1,f_2)=(\sqrt{x},x^2)$, take
\[
 \mu_0=\mu_1=(1-\epsilon)\delta_0+\epsilon\delta_b,
 \qquad \mu_2=\delta_{\epsilon\sqrt b}.
\]
Scalar Jensen makes this path admissible. Its final cost is
$\epsilon^2b$, while its initial cost is $\epsilon h(b)$.
Letting $\epsilon\downarrow0$ shows that every admissible
nonnegative $h$ vanishes. Both scalar composites are $x$.
Figure~\ref{paths:fig:word-order} displays an explicit $M_2$ realization.

\begin{corollary}[Positive maps and varying positive bases]
\label{paths:word:perspectives}
Let $A_0$ be positive and invertible, let $B_0=A_0^{1/2}XA_0^{1/2}$,
and let $\Lambda_j$ be arbitrary compatible positive maps such that
$A_j=\Lambda_j(A_{j-1})$ remains invertible. Define
\[
 B_j=A_j^{1/2}f_j\!\left(A_j^{-1/2}\Lambda_j(B_{j-1})A_j^{-1/2}\right)A_j^{1/2}.
\]
Then the universal comparison
\[
 B_q\succeq(\Lambda_q\circ\cdots\circ\Lambda_1)
       \bigl(A_0^{1/2}h(X)A_0^{1/2}\bigr)
\]
holds precisely under the scalar criteria of
Theorem~\ref{paths:word:classification}. The maps need not be subunital.
\end{corollary}

\begin{proof}
The normalized maps
\[
 \Phi_j(Z)=A_j^{-1/2}\Lambda_j
       (A_{j-1}^{1/2}ZA_{j-1}^{1/2})A_j^{-1/2}
\]
are unital and positive. Their composition telescopes, so the displayed
comparison is the congruence by $A_q^{1/2}$ of the comparison in
Theorem~\ref{paths:word:classification}. Necessity follows by taking
all $A_j=I$ and the finite unital witnesses of that theorem.
\end{proof}

\section[Common potentials for source families]{Common potentials for arbitrary source and payoff families}
\label{sources:sec:source-families}

The initial payoff can be an arbitrary selfadjoint operator in a unital
C*-algebra. A common scalar chain removes every subsequent map
quantifier while retaining the complete initial operator inequality.
This also permits a tensor construction, or another preceding
construction, to be followed by an arbitrary prescribed serial tail.

Let $\mathcal F$ be a nonempty family of selfadjoint pairs $(S,C)$,
each in a unital C*-algebra, with a common lower bound $C\succeq mI$.
The algebras may differ across the family. Assume that
\[
 I_0=\overline{\operatorname{conv}}
       \bigcup_{(S,C)\in\mathcal F}\sigma(S)
\]
is compact. Fix continuous real functions $f_j$ on the successive
intervals $I_{j-1}$, where $F_0(x)=x$, $F_j=f_j\circ F_{j-1}$,
and $I_j=F_j(I_0)$.
For a finite C*-algebra direct sum of source pairs, again denoted $(S,C)$,
and compatible UCP maps between unital C*-algebras, put
\[
 Y_0=S,\qquad Y_j=f_j(\Phi_jY_{j-1}),\qquad
 \Psi=\Phi_q\circ\cdots\circ\Phi_1.
\]

\begin{theorem}[Common potentials for arbitrary source and payoff operators]
\label{sources:word:common-potentials}
The universal comparison $Y_q\succeq\Psi(C)$ holds for every finite
source sum and every compatible UCP map sequence if and only if there
are continuous scalar operator-concave functions
$u_j:I_{j-1}\to\mathbb R$ satisfying
\begin{equation}
 \boxed{\begin{gathered}
 C\preceq u_1(S)\quad((S,C)\in\mathcal F),\\
 u_j\le u_{j+1}\circ f_j\quad(j<q),\qquad u_q\le f_q.
 \end{gathered}}
 \label{sources:word:source-chain}
\end{equation}
The same chain serves the entire source family. It can be chosen with
$m\le u_j\le M$, where $M=\max_{I_{q-1}}f_q$, and every potential
has the finite positive scalar-measure representation
\eqref{paths:word:positive-representation}.

It suffices to test UCP maps whose output algebra at every stage is a
finite matrix algebra. The criterion is also equivalent to the
comparison for all compatible unital positive maps between arbitrary
unital C*-algebras. The source algebra has no dimension or separability
restriction, and $C$ need not commute with $S$.
Only the common lower bound on $C$ is assumed;
under the universal comparison its upper bound follows from
$C\preceq F_q(S)$.
\end{theorem}

Finite direct sums can be omitted from the wording when the family is
closed under them. More generally, it suffices that every finite source
sum is a simultaneous compression of another family pair: absorb that
compression into the first channel. The direct-sum condition matters.
The scalar pairs $(0,0)$ and $(1,1)$ separately obey the one-stage
comparison with $f(t)=t^2$, whereas their direct sum fails under scalar
averaging.

\begin{proof}
Sufficiency is successive operator Jensen, starting from
$C\preceq u_1(S)$ and then using the chain. This argument works for
unital positive maps and retains arbitrary noncommuting $C$.
If a reached interval collapses to a singleton, the terminal output is
a fixed scalar $cI$. The assertion is equivalent to $C\preceq cI$,
and the constant chain $u_j=c$ suffices. We assume henceforth that
$I_0,\ldots,I_{q-1}$ are nondegenerate and prove necessity.

\paragraph{Virtual scalar sources.}
The universal comparison remains valid after adjoining any scalar pairs
$(s,m)$ with $s\in I_0$ and taking finite direct sums. Indeed, approximate
$s$ by convex combinations of spectral values of finitely many original
sources. States on their singly generated commutative subalgebras,
extended to the source algebras, give scalar UCP maps $\theta_n$ on
finite source sums with
\[
 \theta_n(S_n)=s_n\longrightarrow s,
 \qquad\theta_n(C_n)\ge m.
\]
Replace the proposed scalar source block by
$(s_n,\theta_n(C_n))$, and precompose the first tail channel with
$\theta_n$ on that block and the identity on the other blocks.
The original universal comparison applies. Decreasing the scalar payoff
to $m$ weakens its right side. Norm continuity of continuous functional
calculus then gives the virtual block $(s,m)$.
Finitely many blocks are treated simultaneously. This precomposition
occurs before the first prescribed nonlinearity.

In particular, auxiliary blocks at later stages can be given by
scalar prefix histories. Every point of $I_{j-1}$ has a preimage under
$F_{j-1}$. Start at that scalar preimage with payoff $m$ and use identity
maps up to the required stage.

\paragraph{A finite source family and its scalar paths.}
Fix finitely many original pairs. Adjoin virtual pairs at both endpoints
of $I_0$ and at scalar preimages under every $F_j$, $0\le j<q$, of
both endpoints of $I_j$. Denote the resulting source pair by $(S_0,C_0)$
in its direct-sum algebra $\mathcal A_0$. For a state $\omega$ on
$\mathcal A_0$, let $\beta_\omega$ be the spectral law defined by
\[
 \int r\,d\beta_\omega=\omega(r(S_0))\quad(r\in C(I_0)),
 \qquad c_\omega=\omega(C_0).
\]
The initial variable is the full state $\omega$, so $c_\omega$ retains
its value on the arbitrary noncommuting payoff $C_0$.

Take probabilities $\mu_j$ on $I_{j-1}$ and impose the mean and kernel
conditions \eqref{paths:word:transition} on
$(\mu_1,\beta_\omega)$ and on
$(\mu_j,(f_{j-1})_\#\mu_{j-1})$ for $j>1$. We claim that every such
path satisfies
\begin{equation}
 \int f_q\,d\mu_q\ge\omega(C_0).
 \label{sources:word:source-path}
\end{equation}

First suppose that $\mu_1,\ldots,\mu_q$ have finite support; the
initial law $\beta_\omega$ may have arbitrary support. Take a GNS
representation $(\pi,\mathcal H,v)$ of $\omega$ and compress to
the closed cyclic subspace $\mathcal K$ generated by $\pi(S_0)$ and
$v$. This is a separable reducing subspace for $\pi(S_0)$. The map
$a\mapsto P_{\mathcal K}\pi(a)|_{\mathcal K}$ is UCP; it sends
$S_0$ to a bounded selfadjoint $B$, sends $C_0$ to an operator $D$,
and preserves both $\beta_\omega$ and $\langle v,Dv\rangle=c_\omega$.

Represent $\mu_1$ by a finite diagonal matrix $A$ and a unit vector
$u$. The compression argument of Lemma~\ref{paths:word:compression}
also applies with this bounded, possibly infinite-dimensional $B$.
Indeed, translate the interval to $[0,L]$ and regularize both endpoint
forms by $\varepsilon I$. Identity
\eqref{paths:word:regularization} preserves every $K$-inequality.
Ameur's full relative $K$-property for regular Hilbert couples
\cite[Theorem I and Section 5]{refAmeurHilbert} gives contractions
$T_\varepsilon:\mathbb C^{\dim A}\to\mathcal K$ with
$T_\varepsilon u=v$ and both regularized endpoint inequalities.
Take a weak-operator convergent subsequence. The identity $Tu=v$
survives, and weak lower semicontinuity of the two positive quadratic
forms gives
\[
 T^*BT\preceq A,\qquad
 T^*(LI-B)T\preceq LI-A.
\]
Set $Q=A-T^*BT$ and $R=I-T^*T$. Then $0\preceq Q\preceq LR$.
On the finite-dimensional support of $R$ put
$E=R^{-1/2}QR^{-1/2}$. The isometry
$V=(T,R^{1/2})^T$ satisfies
\begin{equation}
 V^*(B\oplus E)V=A,\qquad Vu=v\oplus0,
 \qquad \sigma(E)\subset[0,L].
 \label{sources:word:infinite-source-compression}
\end{equation}
Its auxiliary space has dimension at most $\dim A-1$.
After translation back, diagonalize $E$ and realize its eigenvalues by
virtual scalar source blocks. Composition with the GNS compression
therefore gives a first UCP channel with finite matrix output and the
required source state and payoff. Apply
Lemma~\ref{paths:word:compression} to the subsequent finite transitions,
realizing every additional eigenvalue by a virtual scalar prefix
history. All auxiliary coordinates have zero distinguished-state
weight. A violation of \eqref{sources:word:source-path} would give
a UCP violation with finite matrix output at every stage, which the
testing hypothesis excludes.

For general scalar paths, use the strict-path and finite-quadrature
argument in Theorem~\ref{paths:word:classification}, keeping the full
initial state as a variable. The chosen virtual preimages provide the
initial law of that strict path. Recursively mix each incoming law with
its mean as in \eqref{paths:word:strict-path}. Every incoming law retains
positive mass at both endpoints. For the normalized kernels
\[
 p_{I,s}=\frac{2(1+s)}{|I|}k_{I,s},\qquad 0\le p_{I,s}\le2,
\]
strict scalar concavity and the two positive endpoint masses give a
uniform positive gap on the compactified parameter interval. Mixing a
violating path with a sufficiently small part of this path preserves
the violation and creates strict uniform gaps.

Keep the resulting initial state fixed and apply positive finite
quadrature only to $\mu_1,\ldots,\mu_q$,
preserving all means, the required $f_j$ integrals and the terminal
cost. The normalized-kernel approximation is uniform: split each
spatial interval at its midpoint, where
\[
 \partial_s\bigl((1+s)k_{[0,L],s}(x)\bigr)
 =\frac{x(L-x)(L-2x)}{(L-x+sx)^2}
\]
changes sign, and match a finite parameter grid on each half.
Monotonicity controls the intervening parameters. The same procedure
applies to kernels composed with $f_j$. Taking each error below half the least of the
strict gaps gives a finite admissible violation, a contradiction.
This proves \eqref{sources:word:source-path} without a lifting
assumption for weak limits of kernel transitions.

\paragraph{State-space duality.}
The product of the weak* compact state space of $\mathcal A_0$ with
the $q$ probability spaces is compact and convex. Let $C_{\rm path}$
be the left side minus the
right side of \eqref{sources:word:source-path}; let $H_j,G_{j,s}$ be
the mean and kernel differences. For each fixed $s>0$ these are
continuous affine functions. Compactness shows that, for each
$\varepsilon>0$, finitely many kernel inequalities and the mean
equations already force $C_{\rm path}>-\varepsilon/2$.

Finite-dimensional duality applies with the following constraint
qualification. The strict path has positive endpoint masses at each
level. Varying those masses at levels $1,\ldots,q$ changes the mean
vector through a triangular matrix with nonzero diagonal entries
$|I_{j-1}|$. Small arbitrary mean perturbations therefore preserve the
strict selected kernel gaps. Mix a relative-interior point of the
finite moment body with the strict path and correct the mean error by
varying the strict-path component. A positive amount of the
relative-interior component remains, so the corrected feasible point
is relatively interior and has all selected inequalities strict.

There are consequently real $\lambda_j$ and nonnegative
$\tau_{j\ell}$ for which
\[
 \min\left(C_{\rm path}-\sum_j\lambda_jH_j
             -\sum_{j,\ell}\tau_{j\ell}G_{j,s_{j\ell}}\right)
 \ge-\varepsilon.
\]
Put $v_j(x)=\lambda_jx+\sum_\ell\tau_{j\ell}
k_{I_{j-1},s_{j\ell}}(x)$. The first separated minimum is precisely
\begin{equation}
 m_0=\min_{\omega\in\mathcal S(\mathcal A_0)}
       \omega\bigl(v_1(S_0)-C_0\bigr)
     =\inf\sigma\bigl(v_1(S_0)-C_0\bigr).
 \label{sources:word:matrix-dual}
\end{equation}
The other minima are
\[
 m_j=\min(v_{j+1}\circ f_j-v_j)\quad(1\le j<q),\qquad
 m_q=\min(f_q-v_q).
\]
Set $d_q=m_q$, $d_j=m_j+d_{j+1}$ backwards, and $u_j=v_j+d_j$.
Then
\begin{equation}
 C_0-\varepsilon I\preceq u_1(S_0),\qquad
 u_j\le u_{j+1}\circ f_j,\qquad u_q\le f_q.
 \label{sources:word:approximate-source-chain}
\end{equation}
In particular, the dual gives a simultaneous operator inequality with
the complete payoff $C_0$.

The virtual endpoint pairs give $u_1(a_0),u_1(b_0)\ge m-\varepsilon$.
Scalar concavity gives this lower bound on all of $I_0$; surjectivity
of each prefix propagates it to every later potential. The terminal
upper bound and the chain give $u_j\le M$. These uniform bounds are
independent of the finite source family.

\paragraph{Common potentials.}
Write every approximate $u_j$ as its endpoint chord plus a finite
positive measure of the normalized kernels. The chord endpoints are
uniformly bounded, and the representing mass equals the midpoint
value minus the midpoint of that chord, so it too is uniformly bounded.
Pass to weak limits on the compactified parameter interval. Parameter
atoms at zero and infinity have interior spatial limits
$2(x-a)/(b-a)$ and $2(b-x)/(b-a)$; absorb them into the affine part.
The remaining integral is continuous at the spatial endpoints by
dominated convergence, since $p_{I,s}\le2$. This gives
\eqref{paths:word:positive-representation} and continuous
operator-concave limits. Endpoint values can only increase relative to
the old limiting endpoint values.

Index the approximate chains by finite subsets of the source family
and by $\varepsilon\downarrow0$, and take a convergent subnet of
their bounded affine coefficients and scalar measures. Every fixed
source pair eventually occurs. To pass its operator inequality, fix
any source state with spectral law $\beta$ on $[a,b]$. The function
\[
 r_\beta(s)=\int p_{[a,b],s}(x)\,d\beta(x)
\]
extends continuously to the compactified parameter interval by
dominated convergence. At $s=0$ the spatial integrand is
$2(x-a)/(b-a)$ except that it remains zero at $x=b$; at
$s=\infty$ it is $2(b-x)/(b-a)$ except that it remains zero at
$x=a$. Weak convergence of the representing measures consequently
gives convergence of these state expectations before the endpoint
atoms are absorbed. Their absorption into the affine part adds
\begin{equation}
 2\eta_1(\{0\})\beta(\{b\})
 +2\eta_1(\{\infty\})\beta(\{a\})\ge0.
 \label{sources:word:state-endpoint-correction}
\end{equation}
Thus every state still satisfies
$\omega(C)\le\omega(u_1(S))$. States determine the positive cone,
so the full initial operator inequality passes for every source,
without a finite-spectrum or separability assumption.

The scalar chain passes at interior points directly
unless $f_j(x)$ is an endpoint, in which case that target value only
increases. Continuity then handles source endpoints and the terminal
bound. The uniform bounds $m\le u_j\le M$ pass first in the interior
and then by continuity. This produces one chain for the entire
source family and completes necessity.
\end{proof}

The proof uses bounded scalar measures and affine coefficients. It
does not form a supremum of noncommuting payoffs or assume that the
selfadjoint order is a lattice. The full state-space minimum
\eqref{sources:word:matrix-dual} is what retains the initial operator
information.

\begin{corollary}[Finite initial matrix constraints]
\label{sources:word:finite-source-lmi}
For a finite family of matrices $(S_\alpha,C_\alpha)$, the universal comparison
through the prescribed tail is equivalent to scalar positive measures
and affine coefficients in \eqref{paths:word:positive-representation},
the scalar chain inequalities, and the finitely many matrix inequalities
\begin{equation}
 \ell_1(S_\alpha)+\int p_{I_0,s}(S_\alpha)\,\eta_1(ds)
 \succeq C_\alpha.
 \label{sources:word:initial-lmis}
\end{equation}
This is a convex feasibility problem in scalar measures and affine
coefficients. It removes every subsequent map and dimension quantifier,
and its certificate proves the comparison for all unital positive maps.
\end{corollary}

\begin{corollary}[Positive subunital future maps]
\label{sources:word:subunital-source-futures}
Suppose $S,C\succeq0$ for every source pair, $I_0=[0,b]$, and every
prescribed $f_j$ is nonnegative with $f_j(0)=0$. Universal validity
for UCP future maps is then equivalent to validity for all compatible
positive subunital future maps between unital C*-algebras.
\end{corollary}
\begin{proof}
Every reached interval has the form $[0,b_j]$. The main theorem gives
$u_j\ge0$ on that interval. If $\Phi$ is positive and
$\Phi(I)\preceq I$, the unital positive extension
\[
 \widehat\Phi(a\oplus z)=\Phi(a)+z(I-\Phi(I))
\]
and Jensen at $A\oplus0$ give
\[
 u_j(\Phi A)\succeq\Phi(u_j(A))
                   +u_j(0)(I-\Phi(I))
 \succeq\Phi(u_j(A)).
\]
The same backward chain proves the comparison. Positivity and
subunitality keep all intermediate spectra in the reached intervals.
If the original source hull omits zero, adjoin $(0,0)$ and test finite
source sums containing that pair; the prescribed functions must be
defined on the enlarged reached intervals and still vanish at zero.
\end{proof}

\begin{corollary}[Finite positive sums under a uniform margin]
\label{sources:word:finite-atomic-margin}
If $Y_q\succeq\Psi(C)+\delta I$ holds universally for some
$\delta>0$, then the unshifted comparison has a chain in which every
representing measure is a finite positive atomic measure, for the
entire source family.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{sources:word:common-potentials} to $C+\delta I$.
Approximate each resulting $u_j$ uniformly within $\varepsilon$ by
an affine function plus a finite positive sum of kernels, denoted $v_j$.
For this approximation, truncate the finite parameter measure to a
compact subinterval of $(0,\infty)$, using $p_{I,s}\le2$ to control
the discarded mass, and then use joint uniform continuity of the
kernel on the remaining compact product. Set
\[
 \widetilde u_j=v_j-(2(q-j)+1)\varepsilon.
\]
Successive shifts differ by $2\varepsilon$, so the chain inequalities
and the terminal bound hold. Initially,
$\widetilde u_1(S)\succeq C+(\delta-2q\varepsilon)I$.
Take $\varepsilon<\delta/(2q)$. No uniform bound on the required
number of atoms is asserted.
\end{proof}

\begin{corollary}[A common outer potential]
\label{sources:word:outer-potential}
For $q=1$, universal $g(\Phi S)\succeq\Phi C$ over finite source
sums and UCP maps is equivalent to one continuous scalar
operator-concave $u$ satisfying
$C\preceq u(S)$ for every source pair and $u\le g$ on its closed
spectral hull. The same $u$ works for every unital positive map.
\end{corollary}

\subsection{A tensor construction followed by an arbitrary tail}

Let $K_1,K_2$ be compact positive input intervals, let $a_1,a_2$ be
continuous nonnegative functions on them, and let $h$ be continuous and
real on $K_1\times K_2$. Consider the family
\begin{equation}
 S=a_1(\Phi_1X)\otimes a_2(\Phi_2Y),\qquad
 C=(\Phi_1\otimes\Phi_2)h(X\otimes I,I\otimes Y),
 \label{sources:word:tensor-core}
\end{equation}
over finite inputs and local UCP maps. It has the lower bound
$C\succeq(\min h)I$. Its closed spectral hull is the interval
$J=\{a_1(x)a_2(y):x\in K_1,y\in K_2\}$, since scalar inputs
attain every point of this continuous image of a connected rectangle.

\begin{corollary}[Removing the subsequent map quantifiers]
\label{sources:word:tensor-tail-reduction}
For the family \eqref{sources:word:tensor-core}, universal comparison
through any prescribed continuous real serial tail $t_1,\ldots,t_q$
is equivalent to a common scalar operator-concave chain with
\begin{equation}
 (\Phi_1\otimes\Phi_2)h(X,Y)
 \preceq u_1\bigl(a_1(\Phi_1X)\otimes a_2(\Phi_2Y)\bigr)
 \label{sources:word:tensor-core-barrier}
\end{equation}
for every core choice, and
$u_j\le u_{j+1}\circ t_j$, $u_q\le t_q$ on the reached intervals.
For one outer function $g$, this says that
\eqref{sources:word:tensor-core-barrier} and $u_1\le g$ are precisely
necessary and sufficient.
\end{corollary}
\begin{proof}
Finite sums of core pairs are simultaneous reducing corners of a larger
core pair. Take local direct sums of all first inputs and all second
inputs, and define the local channels by pinching to input blocks and
applying each original channel on its block. The tensor pair is block
diagonal with two local source labels. Its matching diagonal blocks
give the requested direct sum; the other cross blocks are removed by a
common compression. Absorb that compression into the first tail map
and apply Theorem~\ref{sources:word:common-potentials}.
\end{proof}

\section[Interleaved positive maps]{Sharp comparison under interleaved positive maps}
\label{order:sec:interleaving}

For $c>0$, define
\begin{equation}
 \eta(c)=\inf_{t>0}
 \frac{ct}{(1+ct)(1-e^{-t})}.
 \label{order:eta:def}
\end{equation}
This scalar function determines the sharp change in an operator comparison
when a Bernstein function is applied to both operators.

\begin{theorem}[Sharp relative-order comparison]
\label{order:relative-order}
Let $f$ be a Bernstein function and let $c>0$. For bounded positive
operators, or nonnegative selfadjoint operators ordered as quadratic forms,
\begin{equation}
 A\succeq cB
 \quad\Longrightarrow\quad
 f(A)\succeq\eta(c)f(B).
 \label{order:relative-order:ineq}
\end{equation}
For each fixed $c$, the coefficient is optimal over all Bernstein
functions, already for $f(x)=1-e^{-x}$ and real $2\times2$ matrices.
Moreover,
\begin{equation}
 \eta(c)=c\quad(0<c\le\tfrac12).
 \label{order:eta:fixed}
\end{equation}
If $c>\tfrac12$, the infimum in \eqref{order:eta:def} is attained at the
unique positive solution $t_c$ of
\begin{equation}
 e^{t_c}=1+t_c+ct_c^2,
 \qquad
 \eta(c)=\frac{ct_c}{(1+ct_c)(1-e^{-t_c})}<c.
 \label{order:eta:critical}
\end{equation}
The function $\eta$ is positive, nondecreasing, concave and continuous on
$(0,\infty)$, and $\eta(c)\le\min\{c,1\}$.
\end{theorem}

\begin{proof}
The scalar inequality $1-e^{-x}\ge x/(1+x)$, functional calculus,
and the order-reversing property of the resolvent give
\begin{equation}
 I-e^{-A}\succeq A(I+A)^{-1}
 \succeq cB(I+cB)^{-1}
 \succeq\eta(c)(I-e^{-B}).
 \label{order:relative-order:resolvent}
\end{equation}
The limits of the ratio in \eqref{order:eta:def} at zero and infinity
are $c$ and $1$. Thus $\eta(c)\le\min\{c,1\}$, which also controls the
constant and linear terms in the Bernstein representation. Apply
\eqref{order:relative-order:resolvent} to $sA,sB$ and integrate against
the positive L\'evy measure. For bounded operators the integral converges
in norm, since $\|I-e^{-sA}\|\le\min\{s\|A\|,1\}$. For form-ordered
nonnegative selfadjoint operators the same resolvent comparison is
valid, and integration of the nonnegative quadratic forms proves both
the inequality and the required form-domain inclusion.

The inequality
\[
 1-e^{-t}\le\frac{t}{1+t/2}\qquad(t\ge0)
\]
proves \eqref{order:eta:fixed}. For $0<t<2$ it follows from
$e^{-t}\ge(1-t/2)/(1+t/2)$ by differentiating logarithms; for $t\ge2$
the right side of the displayed inequality is at least $1$.
For the remaining range, differentiation gives
\[
 \frac{d}{dt}\log\frac{ct}{(1+ct)(1-e^{-t})}
 =\frac1{t(1+ct)}-\frac1{e^t-1}.
\]
The power series of $(e^t-1-t)/t^2$ shows that it increases strictly
from $1/2$ to infinity. This proves the uniqueness and the minimum
assertion in \eqref{order:eta:critical}.
For fixed $t$, the ratio defining $\eta$ is a positive increasing
concave function of $c$. Its infimum is increasing and concave.
The positive endpoint limits and compactness away from the endpoints
show positivity; continuity follows from finite concavity on the open
half-line. Optimality follows from Lemma~\ref{order:rank-one-sharpness}
with $s=L=1$.
\end{proof}

\begin{lemma}[Rank-one comparison at the two spectral endpoints]
\label{order:rank-one-sharpness}
Let $f:[0,\infty)\to[0,\infty)$ be continuous and positive on
$(0,\infty)$, and suppose
\[
 f(0)=0,\qquad
 \lim_{x\downarrow0}\frac{f(x)}x=s>0,\qquad
 \lim_{x\to\infty}f(x)=L>0.
\]
For every $c,t>0$ there are real positive definite $2\times2$ matrices
$A$ and nonzero rank-one positive matrices $B$ whose largest comparison
coefficient in $A\succeq dB$ is $c$, and whose largest coefficient in
$f(A)\succeq d f(B)$ approaches
\begin{equation}
 \frac{csLt}{(L+cst)f(t)}.
 \label{order:rank-one:limit}
\end{equation}
\end{lemma}

\begin{proof}
For $0<\varepsilon<ct<R$, set
\[
 A=\begin{pmatrix}\varepsilon&0\\0&R\end{pmatrix},
 \qquad B=tuu^*,
 \qquad
 u=\begin{pmatrix}\sqrt p\\\sqrt{1-p}\end{pmatrix},
 \qquad
 p=\frac{(ct)^{-1}-R^{-1}}{\varepsilon^{-1}-R^{-1}}.
\]
For a positive definite $C$, the largest $d$ such that
$C\succeq d\,tuu^*$ is $[t\langle u,C^{-1}u\rangle]^{-1}$.
The definition of $p$ therefore makes the input coefficient $c$.
Since $f(B)=f(t)uu^*$, the output coefficient is
\[
 \left[
 f(t)\left(\frac p{f(\varepsilon)}
              +\frac{1-p}{f(R)}\right)
 \right]^{-1}.
\]
As $\varepsilon\downarrow0$ and $R\to\infty$,
$p/\varepsilon\to1/(ct)$, so this expression tends to
\eqref{order:rank-one:limit}.
\end{proof}

\begin{theorem}[Interleaving at arbitrary depth]
\label{order:interleaving}
Set
\begin{equation}
 c_0=1,\qquad c_{n+1}=\eta(c_n).
 \label{order:interleaving:recurrence}
\end{equation}
Starting from bounded positive $A_0\succeq B_0$, apply any finite
sequence of common positive linear maps between compatible unital
C*-algebras and common Bernstein functional calculi.
If the sequence contains $n$ functional-calculus stages, then
\begin{equation}
 A_{\rm out}\succeq c_n B_{\rm out}
 \succeq\tfrac12 B_{\rm out}.
 \label{order:interleaving:bound}
\end{equation}
The maps need not be unital. Consecutive Bernstein functions may be
combined into one stage.

For every $n$, the coefficient $c_n$ is optimal for this class of
sequences. Positive maps given by congruences on real $2\times2$
matrices and the single function $1-e^{-x}$ suffice for this
optimality. The coefficients decrease to $1/2$, which is consequently
the largest coefficient uniform over all depths.

The same optimal coefficients hold when the maps are restricted to
unital completely positive maps on $M_3$ and the nonlinear functions
are restricted to $1-e^{-s_jx}$, with $s_j>0$ allowed to vary by stage.
Positive definite initial matrices suffice.
\end{theorem}

\begin{proof}
A positive linear map preserves every comparison $A\succeq cB$.
Theorem~\ref{order:relative-order} updates $c$ to $\eta(c)$ at a
functional-calculus stage. This proves the recurrence and the first
inequality in \eqref{order:interleaving:bound}. Since $\eta$ is
nondecreasing, fixes $1/2$, and is smaller than $c$ for $c>1/2$,
the sequence decreases while remaining at least $1/2$.
Its limit is a fixed point by continuity, and
\eqref{order:eta:critical} forces that limit to be $1/2$.
Thus the successive losses have a positive fixed point; their
products need not be estimated separately.

For optimality, consider a pair $(A,B)$ with $A>0$ and $B\ne0$ of
rank one. Under a simultaneous invertible congruence, it is equivalent
to $(I,A^{-1/2}BA^{-1/2})$. The second member has one nonzero
eigenvalue, the reciprocal of the largest $d$ satisfying
$A\succeq dB$. Hence any two such pairs with the same largest
coefficient are related by a simultaneous invertible congruence.
After applying $1-e^{-x}$, the first member remains positive definite
and the second remains rank one. We may therefore use a congruence
to place the output of one near-minimizing stage at the input of the
next construction in Lemma~\ref{order:rank-one-sharpness}.
Continuity of $\eta$ permits the endpoint errors to be chosen
successively small at each of finitely many stages.
The final largest coefficient can consequently be made arbitrarily
close to $\eta^{\circ n}(1)=c_n$.

For the unital realization, let $S\in M_2$ be a contraction, and
choose vectors $r_j\in\mathbb C^2$ such that
$\sum_jr_jr_j^*=I_2-SS^*$. Put
\[
 K_0=\begin{pmatrix}S&0\\0&1\end{pmatrix},
 \qquad K_j=\begin{pmatrix}r_j\\0\end{pmatrix}e_3^*,
 \qquad
 \Phi(X)=\sum_jK_jXK_j^*.
\]
Then $\sum_jK_jK_j^*=I_3$, and
\begin{equation}
 \Phi\begin{pmatrix}A&0\\0&0\end{pmatrix}
 =\begin{pmatrix}SAS^*&0\\0&0\end{pmatrix}.
 \label{order:interleaving:ucp}
\end{equation}
Scale each required congruence $C$ to a contraction $S=C/a$.
Replacing the next function $1-e^{-x}$ by $1-e^{-a^2x}$
recovers the required nonlinear output on the upper block.
This embeds every finite near-minimizing construction in $M_3$.
For any proposed coefficient larger than $c_n$, choose a construction
with a strict violation, and then add a sufficiently small common
$\delta I_3$ to the initial pair. The initial order is preserved,
and continuity of the fixed finite sequence preserves the violation.
All resulting intermediate matrices are positive definite.
\end{proof}

\begin{corollary}\label{asymptotic}
The sharp depth coefficients satisfy
\[
 c_n=\frac12+\frac{2}{3n}+O\left(\frac{\log n}{n^2}\right).
\]
\end{corollary}
\begin{proof}
Put $x=c-1/2>0$. The critical equation gives $t_c=6x+O(x^2)$ as
$x\downarrow0$. At $t=t_c$, the defining quotient divided by $c$ is
$1-xt+(1/12+O(x))t^2+O(t^3)$. Therefore
$\eta(c)=c-3x^2/2+O(x^3)$. These iterates stay strictly above $1/2$,
since the minimum at each finite $t_c>0$ increases strictly with $c$.
For $y_n=(c_n-1/2)^{-1}$ this gives
$y_{n+1}-y_n=3/2+O(1/y_n)$. As $y_n\to\infty$ the increments
eventually exceed one. Summation now yields $y_n=3n/2+O(\log n)$.
\end{proof}

\begin{remark}
\label{order:interleaving:scope}
The coefficient $c_n$ is a sharp infimum over the stated class.
Its endpoint construction uses increasingly small and large
eigenvalues. The unital realization allows time scaling of the
nonlinear functions. For a prescribed bounded function with no
argument scaling, the unital realization does not establish
finite-depth optimality.
\end{remark}

\subsection{Joint operations, shorting and parallel sum}
\label{order:subsec:operations}

\begin{proposition}
\label{order:operations}
Let $\mathcal F$ send a finite tuple of positive operators to a
positive operator. Suppose it is jointly order preserving and
\begin{equation}
 \mathcal F(cX_1,\ldots,cX_k)
 \succeq c\,\mathcal F(X_1,\ldots,X_k)
 \qquad(0<c\le1).
 \label{order:operations:scaling}
\end{equation}
Then $A_i\succeq cB_i$ for all $i$ implies
$\mathcal F(A_1,\ldots,A_k)\succeq
c\mathcal F(B_1,\ldots,B_k)$.
Consequently, operations with these properties may be interspersed
with the stages of Theorem~\ref{order:interleaving} without an
additional loss.

More generally, form a finite directed acyclic construction from
these operations and Bernstein functional calculus, with corresponding
ordered inputs. If every path from an input to a chosen output has
at most $n$ functional-calculus stages, that output satisfies
\eqref{order:interleaving:bound}.
\end{proposition}

\begin{proof}
Joint monotonicity and \eqref{order:operations:scaling} give
\[
 \mathcal F(A_1,\ldots,A_k)
 \succeq\mathcal F(cB_1,\ldots,cB_k)
 \succeq c\,\mathcal F(B_1,\ldots,B_k).
\]
For the directed acyclic construction, assign to each node the
largest number of functional-calculus stages along a path ending
there. The numbers $c_n$ decrease with $n$. Thus all incoming
comparisons at a joint operation hold with the coefficient
corresponding to the largest incoming depth. The displayed argument
preserves this coefficient, while a functional-calculus node applies
$\eta$ once. Induction over the nodes proves the assertion.
\end{proof}

Positive homogeneity implies \eqref{order:operations:scaling}.
Examples therefore include positive linear maps, positive sums,
Kubo--Ando means, and weighted Karcher means on their positive
invertible domains. Joint monotonicity is an axiom for Kubo--Ando
means, and their transformer inequality applied to scalar multiples
of the identity gives homogeneity \cite{refKuboAndo}.
The corresponding properties of the Karcher mean are
\cite[Theorem~6.6]{refLawsonLim}. Positive affine maps also satisfy
\eqref{order:operations:scaling}.

Two elimination operations admit direct proofs. If $A\succeq0$
acts on $\mathcal H_1\oplus\mathcal H_2$, its shorted operator to
$\mathcal H_1$ is characterized by
\begin{equation}
 \langle v,S(A)v\rangle
 =\inf_{w\in\mathcal H_2}
   \left\langle\binom vw,A\binom vw\right\rangle.
 \label{order:shorted:variational}
\end{equation}
The right side is the squared distance from
$A^{1/2}(v,0)$ to
$\overline{A^{1/2}(\{0\}\oplus\mathcal H_2)}$, and hence defines a
bounded positive quadratic form. Taking infima in the full block
comparison $A\succeq cB$ proves $S(A)\succeq cS(B)$.
If the lower diagonal block is invertible, $S(A)$ is the Schur
complement. Thus common Schur complements, Galerkin compressions,
and compatible Kron reductions preserve the comparison coefficient.

The parallel sum has the variational expression
\begin{equation}
 \langle v,(A:B)v\rangle
 =\inf_{v=x+y}\{\langle x,Ax\rangle+\langle y,By\rangle\}.
 \label{order:parallel:variational}
\end{equation}
It is jointly monotone and positively homogeneous by this formula;
for invertible $A,B$, it equals $(A^{-1}+B^{-1})^{-1}$.
The common factor survives every combination of these operations
and the Bernstein stages. Optimality for the enlarged class follows
from the congruence constructions already contained in it.
The hypotheses in Proposition~\ref{order:operations} are essential
when branches are combined: a tensor product of two inputs has
degree two under common scaling.

\subsection{Two-sided comparison and the Thompson metric}
\label{order:subsec:thompson}

For positive invertible $A,B$, write
\[
 d_T(A,B)=\inf\{d\ge0:e^{-d}A\preceq B\preceq e^dA\}.
\]

\begin{corollary}
\label{order:thompson}
Let $W$ be a common finite construction from Bernstein functional
calculus and the operations in Proposition~\ref{order:operations}.
Inversion may also be used wherever its arguments are invertible.
For corresponding input tuples $\mathbf A,\mathbf B$, set
$d=\max_i d_T(A_i,B_i)$, and assume the compared outputs are
invertible. Then
\begin{equation}
 d_T(W(\mathbf A),W(\mathbf B))
 \le\max\{d,\log2\}.
 \label{order:thompson:bound}
\end{equation}
For a chain with $n$ nonlinear stages, the stronger bound is
$d_T(W(A),W(B))\le-\log\eta^{\circ n}(e^{-d_T(A,B)})$.
\end{corollary}

\begin{proof}
The input pairs satisfy both order comparisons with coefficient
$e^{-d}$. Every coefficient $c\le1/2$ is preserved by
Theorem~\ref{order:relative-order}, and every operation in
Proposition~\ref{order:operations} preserves it.
Inversion preserves the two-sided comparison because
$A\succeq cB$ gives $B^{-1}\succeq cA^{-1}$.
Use $c=\min\{e^{-d},1/2\}$ throughout. Tracking the transition
$\eta$ at each nonlinear stage gives the stronger finite-depth
bound for a chain.
\end{proof}

The one-sided examples in Theorem~\ref{order:interleaving} do not
determine optimality of \eqref{order:thompson:bound} at a prescribed
initial Thompson distance.

\section[Coefficients uniform in depth]{Endpoint data and coefficients uniform in depth}
\label{order:sec:endpoints}

\begin{theorem}
\label{order:endpoint}
Let $f:[0,\infty)\to[0,\infty)$ be bounded and continuous, with
\begin{equation}
 f(0)=0,\qquad
 \lim_{t\downarrow0}\frac{f(t)}t=s>0,\qquad
 \lim_{t\to\infty}f(t)=L>0,\qquad
 f(t)\ge\frac{sLt}{L+st}.
 \label{order:endpoint:hypotheses}
\end{equation}
For $c>0$, put
\begin{equation}
 \eta_f(c)=
 \inf_{t>0}\frac{csLt}{(L+cst)f(t)},\qquad
 \sigma_f=
 \inf_{t>0}\left(\frac L{f(t)}-\frac L{st}\right).
 \label{order:endpoint:constants}
\end{equation}
Then $\eta_f(c)$ is the largest coefficient such that
\begin{equation}
 A\succeq cB\succeq0
 \quad\Longrightarrow\quad
 f(A)\succeq\eta_f(c)f(B)
 \label{order:endpoint:comparison}
\end{equation}
for all bounded positive operators. The same assertion holds for
nonnegative selfadjoint operators ordered as quadratic forms.
Optimality is witnessed in real dimension two.

The function $\eta_f$ is positive, nondecreasing, concave and continuous,
with $\eta_f(c)\le\min\{c,1\}$. Moreover $\sigma_f\le1$, and
\begin{equation}
 \eta_f(c)=c
 \quad\Longleftrightarrow\quad c\le\sigma_f
 \qquad(0<c\le1).
 \label{order:endpoint:fixed}
\end{equation}
The sharp coefficients for $n$ uses of $f$, interspersed with arbitrary
common positive linear maps and starting from $A_0\succeq B_0$, are
\begin{equation}
 c_n(f)=\eta_f^{\circ n}(1),\qquad
 \lim_{n\to\infty}c_n(f)=\max\{0,\sigma_f\}.
 \label{order:endpoint:depth}
\end{equation}
Here $\sigma_f$ is allowed to be negative or $-\infty$.
Thus a positive coefficient uniform in depth exists precisely when
$\sigma_f>0$, and its largest value is $\sigma_f$.
\end{theorem}

\begin{proof}
The function $g(t)=sLt/(L+st)$ is operator monotone, including for
form order. Therefore
\[
 f(A)\succeq g(A)\succeq g(cB)\succeq\eta_f(c)f(B).
\]
Lemma~\ref{order:rank-one-sharpness} proves optimality.
The defining ratio tends to $c$ at zero and $1$ at infinity, and is
positive and continuous in between. This proves positivity and
$\eta_f(c)\le\min\{c,1\}$. Its dependence on $c$, for fixed $t$,
is increasing and concave, so the same is true of the infimum.
Continuity follows.

Since $\eta_f(c)\le c$, it equals $c$ precisely when every defining
ratio is at least $c$. Rearranging this condition gives
\[
 \frac{csLt}{(L+cst)f(t)}\ge c
 \quad\Longleftrightarrow\quad
 c\le\frac L{f(t)}-\frac L{st}.
\]
This proves \eqref{order:endpoint:fixed}, and the limit of the
right side as $t\to\infty$ gives $\sigma_f\le1$.
The congruence reuse in Theorem~\ref{order:interleaving}, now with
Lemma~\ref{order:rank-one-sharpness} for this $f$, proves the
finite-depth optimality. The iterates decrease.
If $\sigma_f>0$, monotonicity and
$\eta_f(\sigma_f)=\sigma_f$ keep them above $\sigma_f$.
Any positive limit must be a fixed point by continuity.
Equation~\eqref{order:endpoint:fixed} then proves
\eqref{order:endpoint:depth} in every case.
\end{proof}

Replacing $f(t)$ by $f(at)$, $a>0$, leaves $\eta_f$ and $\sigma_f$
unchanged. Thus the unital completely positive realization from
Theorem~\ref{order:interleaving} also proves finite-depth optimality
for the scaled family $\{f(a\,\cdot):a>0\}$ on $M_3$.
Scalar monotonicity and scalar concavity are not hypotheses of
Theorem~\ref{order:endpoint}.

\begin{corollary}
\label{order:clipped}
For $f(t)=\min\{t,1\}$,
\[
 \eta_f(c)=\frac c{1+c},\qquad
 c_n(f)=\frac1{n+1},\qquad \sigma_f=0.
\]
\end{corollary}

\begin{proof}
Here $s=L=1$ and the harmonic lower bound in
\eqref{order:endpoint:hypotheses} holds.
For $t\le1$ the ratio defining $\eta_f$ is $c/(1+ct)$ and decreases
to $c/(1+c)$. For $t\ge1$ it is $ct/(1+ct)$ and increases from the
same value. The recurrence gives the assertion.
\end{proof}

\subsection{Generalized Stieltjes derivatives}
\label{order:subsec:stieltjes}

For $R>0$, let $\mathcal S_{R+1}$ denote the generalized Stieltjes
class of order $R+1$:
\[
 h(x)=b+\int_{[0,\infty)}(x+s)^{-R-1}\,\mu(ds),
 \qquad b\ge0,
\]
where $\mu$ is a positive measure and the integral is finite for
$x>0$. In the standard notation for higher order
Thorin--Bernstein functions,
\begin{equation}
 \mathcal T_{1,1-R}
 =\{f:(0,\infty)\to[0,\infty):f'\in\mathcal S_{R+1}\}.
 \label{order:thorin:definition}
\end{equation}
This identification is \cite[Definition~1.1, Theorem~2.14 and
Remark~2.15(c)]{refKoumandosPedersen}.
Each such $f$ has a finite continuous value at zero.
The class $\mathcal T_{1,0}$ is the complete Bernstein class.

\begin{theorem}[Sharp comparison for generalized Stieltjes derivatives]
\label{order:thorin}
Let $R>0$. Define
\begin{equation}
 \eta_R(c)=
 \begin{cases}
   \min\{c,1\},&0<R\le1,\\[3pt]
   \displaystyle\inf_{t>0}
    \frac{cRt}{(1+cRt)\,[1-(1+t)^{-R}]},&R>1,
 \end{cases}
 \qquad
 \sigma_R=
 \begin{cases}
   1,&0<R\le1,\\[2pt]
   \dfrac{R+1}{2R},&R>1 .
 \end{cases}
 \label{order:thorin:constants}
\end{equation}
For every $f\in\mathcal T_{1,1-R}$ and bounded positive operators,
\begin{equation}
 A\succeq cB\succeq0
 \quad\Longrightarrow\quad
 f(A)\succeq\eta_R(c)f(B).
 \label{order:thorin:order}
\end{equation}
The one-step assertion also holds for nonnegative selfadjoint
operators ordered as quadratic forms.
For fixed $R$ and $c$, this coefficient is optimal over the class.
The optimal coefficient after $n$ arbitrary interleavings with
positive linear maps on bounded operators is $\eta_R^{\circ n}(1)$,
and its limit is $\sigma_R$. In particular, $\sigma_R$ is the largest
coefficient uniform in depth for the full class. The operations of
Proposition~\ref{order:operations} preserve the same coefficient.
\end{theorem}

\begin{proof}
Put $f_r(t)=1-(1+t)^{-r}$. For $r\ge1$, Bernoulli's inequality gives
$f_r(t)\ge rt/(1+rt)$, so Theorem~\ref{order:endpoint} applies with
$s=r$ and $L=1$. To calculate its fixed points, let
\[
 g_r(t)=\frac1{1-(1+t)^{-r}}-\frac1{rt}.
\]
Direct differentiation shows that $g_r'(t)\ge0$ is equivalent to
\[
 (1+t)^{(r+1)/2}-(1+t)^{(1-r)/2}\ge rt.
\]
On putting $u=\tfrac12\log(1+t)$, this becomes
$\sinh(ru)\ge r\sinh u$, which follows because
$\sinh v/v$ increases for $v>0$.
The limit $g_r(0+)=(r+1)/(2r)$ therefore gives
$\sigma_{f_r}=(r+1)/(2r)$.

For $0<r<1$, the resolvent integral
\[
 x^{-r}=\frac{\sin(\pi r)}{\pi}
         \int_0^\infty\frac{\lambda^{-r}}{x+\lambda}\,d\lambda
 \qquad(x>0)
\]
shows that $f_r$ is operator monotone. Scalar concavity and
$f_r(0)=0$ imply $f_r(cB)\succeq c f_r(B)$ for $c\le1$;
for $c\ge1$, monotonicity gives coefficient $1$.
The case $r=1$ follows directly from the resolvent.
Scalar limits at zero and infinity show that $\min\{c,1\}$ is optimal.

It remains to pass from one kernel to the full class.
By \eqref{order:thorin:definition}, or directly by the
L\'evy representation, its functions have the form
\begin{align}
 f(x)
 &=a+bx+\int_0^\infty(1-e^{-xt})t^{R-1}h(t)\,dt \notag\\
 &=a+bx+\Gamma(R)\int_{(0,\infty)}
       s^{-R}f_R(x/s)\,\nu(ds),
 \label{order:thorin:mixture}
\end{align}
where $a,b\ge0$, $h(t)=\int e^{-st}\nu(ds)$ is completely monotone,
and the displayed integrals are finite. The second identity follows
by Tonelli and the gamma integral.
A mass at $s=0$ is excluded by finiteness.
Conversely, differentiating the second line gives
\[
 f'(x)=b+\Gamma(R+1)
            \int_{(0,\infty)}(x+s)^{-R-1}\nu(ds),
\]
which proves the stated generalized Stieltjes condition.
All scaled kernels $f_R(x/s)$ have the same transition $\eta_R$.
Positive integration preserves it, and the affine terms preserve it
because $\eta_R(c)\le\min\{c,1\}$.
The class contains $f_R$ and all its argument scalings, so the
rank-one construction and congruence reuse prove optimality at
every finite depth. For $R\le1$ the coefficient remains $1$, and
equal inputs prove its optimality. The fixed-point calculation
gives the limit for $R>1$.
\end{proof}

For $0<r<R$, the smaller-shape kernels already belong to the same
mixture class:
\begin{equation}
 f_r(t)=\mathbb E[f_R(Ut)],
 \qquad U\sim\operatorname{Beta}(r,R-r).
 \label{order:thorin:beta}
\end{equation}
To verify the identity, take independent unit-rate gamma variables
of shapes $r$ and $R-r$. Their sum $T$ and the first variable divided
by $T$ are independent, with distributions $\operatorname{Gamma}(R,1)$
and $\operatorname{Beta}(r,R-r)$. Since $UT$ has distribution
$\operatorname{Gamma}(r,1)$, their Laplace transforms give
$(1+t)^{-r}=\mathbb E(1+tU)^{-R}$.
Thus allowing all shapes $r\le R$ does not enlarge the positive
mixture class in \eqref{order:thorin:mixture}.
For this class, the Thompson estimate
\eqref{order:thompson:bound} holds with $\log2$ replaced by
$-\log\sigma_R$.

\section{Sharp order and Jensen comparisons}
\label{kernels:exp:section}

Set
\begin{equation}
 \kappa_0=\inf_{t>0}\frac{t}{(1+t)(1-e^{-t})}.
 \label{kernels:exp:kappa0}
\end{equation}
The infimum occurs at the unique positive solution $t_0$ of
$e^{t_0}=1+t_0+t_0^2$. Thus
\[
 t_0\approx1.793282133,\qquad \kappa_0\approx0.770163492.
\]
These decimals describe the constant in \eqref{kernels:exp:kappa0}.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=\textwidth]{bernstein_order_constant.pdf}
 \caption{The scalar comparison and the operator obstruction have the same constant. Left: the resolvent kernel $g(t)=t/(1+t)$ lies between $f(t)=1-e^{-t}$ and $\kappa_0f(t)$; tangency occurs at the unique positive solution $t_0$ of $e^{t_0}=1+t_0+t_0^2$. Right: the largest coefficient permitted by the ordered real $2\times2$ pair $A=\diag(a,M)$, $B=t_0pp^*$, approaches $\kappa_0$ as $M\to\infty$ and $a\downarrow0$. The vector $p$ is chosen so that $t_0p^*A^{-1}p=1$. The plotted curves illustrate the analytic equalities and limits proved in Theorem~\ref{kernels:exp:order}.}
 \label{fig:bernstein-constant}
\end{figure}

\begin{theorem}\label{kernels:exp:order}
For positive operators $0\preceq B\preceq A$ in any unital C*-algebra,
\begin{equation}
 \boxed{\quad e^{-A}\preceq(1-\kappa_0)I+\kappa_0e^{-B}.\quad}
 \label{kernels:exp:orderineq}
\end{equation}
The coefficient $\kappa_0$ is the largest universal coefficient in this inequality. Its optimality already holds for real $2\times2$ matrices.
The assertion also holds for nonnegative selfadjoint operators ordered as quadratic forms, including unbounded operators. For every $t>0$,
\begin{equation}
 I-e^{-tA}\succeq\kappa_0(I-e^{-tB}).
 \label{kernels:exp:deficit}
\end{equation}
In particular, for every vector $v$ in the Hilbert space,
\begin{equation}
 \norm v^2-\norm{e^{-tA/2}v}^2
 \ge\kappa_0\bigl(\norm v^2-\norm{e^{-tB/2}v}^2\bigr).
 \label{kernels:exp:semigroup}
\end{equation}
\end{theorem}

\begin{proof}
Functional calculus, inversion, and the scalar definition of $\kappa_0$ give
\[
 e^{-A}\preceq(I+A)^{-1}\preceq(I+B)^{-1}
 \preceq(1-\kappa_0)I+\kappa_0e^{-B}.
\]
For unbounded operators, form order means
$D(A^{1/2})\subseteq D(B^{1/2})$ and
$\norm{B^{1/2}v}\le\norm{A^{1/2}v}$ on $D(A^{1/2})$.
The standard equivalent resolvent order is
$(\lambda I+A)^{-1}\preceq(\lambda I+B)^{-1}$ for every $\lambda>0$.
All functions in the displayed comparison are bounded, so precisely the same functional-calculus proof applies. Replacing $A,B$ by $tA,tB$ gives \eqref{kernels:exp:deficit}; taking quadratic forms gives \eqref{kernels:exp:semigroup}.
For sharpness, fix $b>0$, choose $0<a<b<M$, and put
\[
 A=\begin{pmatrix}a&0\\0&M\end{pmatrix},\qquad
 q=\frac{a(M-b)}{b(M-a)},\qquad
 p=\begin{pmatrix}\sqrt q\\\sqrt{1-q}\end{pmatrix},\qquad B=bpp^*.
\]
Here $0<q<1$ and $b\,p^*A^{-1}p=1$, so $B\preceq A$. If
$e^{-A}\preceq(1-\kappa)I+\kappa e^{-B}$, nonnegativity of the determinant of the difference implies
\[
 \kappa\le
 \frac{(1-e^{-a})(1-e^{-M})}
 {(1-e^{-b})\{q(1-e^{-M})+(1-q)(1-e^{-a})\}}.
\]
Letting $M\to\infty$ and then $a\downarrow0$ yields
$\kappa\le b/[(1+b)(1-e^{-b})]$. Since $b$ was arbitrary, $\kappa\le\kappa_0$.

For completeness, differentiation of the ratio in
\eqref{kernels:exp:kappa0} gives the critical-point equation
$e^t=1+t+t^2$. Indeed, $(e^t-1-t-t^2)/t^2=-1/2+\sum_{k\ge3}t^{k-2}/k!$ increases strictly from $-1/2$ to $+\infty$, so it has precisely one positive zero. The ratio tends to $1$ at both endpoints and hence has the stated unique minimum.
\end{proof}

\begin{theorem}[Bernstein functions]\label{kernels:exp:bernstein}
Let $f$ be any Bernstein function, and let $0\preceq B\preceq A$ be nonnegative selfadjoint operators ordered as quadratic forms. Then
\begin{equation}
 \boxed{\quad f(A)\succeq\kappa_0 f(B)\quad}
 \label{kernels:exp:bernsteinineq}
\end{equation}
as quadratic forms. The coefficient $\kappa_0$ is sharp uniformly over the entire Bernstein class and all Hilbert-space dimensions. More precisely, if
\begin{equation}
 f(\lambda)=\alpha+\beta\lambda+
 \int_{(0,\infty)}(1-e^{-s\lambda})\,\rho(ds),
 \quad \alpha,\beta\ge0,\quad
 \int(1\wedge s)\,\rho(ds)<\infty,
 \label{kernels:exp:levy}
\end{equation}
then the drift may be retained at $A$:
\begin{equation}
 f(A)\succeq\alpha I+\beta A+
 \kappa_0\int_{(0,\infty)}(I-e^{-sB})\,\rho(ds).
 \label{kernels:exp:driftretained}
\end{equation}
The integral and the drift are nonnegative quadratic forms; the drift is omitted when $\beta=0$. In particular,
\begin{equation}
 f(A)\succeq\kappa_0f(B)+(1-\kappa_0)(\alpha I+\beta B).
 \label{kernels:exp:bernsteinrefined}
\end{equation}
\end{theorem}

\begin{proof}
Representation \eqref{kernels:exp:levy} is the L\'evy--Khintchine representation of a Bernstein function \cite[Chapter~3]{SSV}. For any vector $v$, the spectral theorem and Tonelli's theorem express its possibly infinite quadratic form as
\[
 q_{f(A)}[v]=\alpha\norm v^2+\beta q_A[v]
 +\int_{(0,\infty)}\ip{(I-e^{-sA})v}{v}\,\rho(ds).
\]
Here the drift term is omitted when $\beta=0$. Apply
\eqref{kernels:exp:deficit} under the nonnegative integral, retaining $\beta q_A$. This proves \eqref{kernels:exp:driftretained}; using $q_A\ge q_B$ gives \eqref{kernels:exp:bernsteinrefined}. These are inequalities of extended quadratic forms and prove the requisite form-domain inclusions. The function $f(\lambda)=1-e^{-\lambda}$ belongs to the Bernstein class, so Theorem~\ref{kernels:exp:order} proves sharpness of the universal coefficient.
\end{proof}

For complete Bernstein functions, the classical coefficient is $1$ because they are operator monotone. Theorem~\ref{kernels:exp:bernstein} determines the best coefficient valid uniformly for all Bernstein functions. The positive comparator obtained by replacing $1-e^{-s\lambda}$ in \eqref{kernels:exp:levy} by $s\lambda/(1+s\lambda)$ is an established complete Bernstein construction \cite[Lemma~2.9]{GLT}; the sharp universal coefficient and its endpoint sharpness follow from the preceding proof.

\begin{lemma}[Order--Jensen equivalence]
\label{kernels:jensen:equivalence}
Let $f,h:[0,\infty)\to[0,\infty)$ be continuous. The following are
equivalent:
\begin{enumerate}
\item $f(A)\succeq h(B)$ whenever $0\preceq B\preceq A$ are bounded
positive operators.
\item $f(\Phi X)\succeq\Phi(h(X))$ for every unital positive map
between unital C*-algebras and every bounded positive $X$.
\item For all bounded positive $X,Y$ and $0\le\lambda\le1$,
\[
 f(\lambda X+(1-\lambda)Y)
 \succeq\lambda h(X)+(1-\lambda)h(Y).
\]
\item For every positive subunital map $\Phi$ between unital
C*-algebras and bounded positive $X,Y$ with $\Phi(X)\preceq Y$,
\[
 f(Y)\succeq\Phi(h(X))+h(0)(I-\Phi(I)).
\]
\end{enumerate}
In the first condition it is enough to test finite complex matrices
of every size. Real matrices also suffice, by realification.
In particular, the best universal order coefficient in
$f(A)\succeq c f(B)$ equals the best universal Jensen coefficient in
$f(\Phi X)\succeq c\Phi(f(X))$. It also equals the best coefficient in
$f(Y)\succeq c\Phi(f(X))$ under the hypotheses of the fourth condition.
\end{lemma}

\begin{proof}
We first derive a compression comparison from the first condition.
Relative to an orthogonal decomposition, write
\[
 Z=\begin{pmatrix}Z_{11}&Z_{12}\\Z_{21}&Z_{22}\end{pmatrix}\succeq0.
\]
For any bounded $Y\succeq Z_{11}$ and $\varepsilon>0$, put
\[
 A_\varepsilon=
 \begin{pmatrix}
 Y+\varepsilon I&0\\
 0&Z_{22}+\varepsilon^{-1}Z_{21}Z_{12}
 \end{pmatrix}.
\]
Then
\[
 A_\varepsilon-Z=
 \begin{pmatrix}\sqrt\varepsilon I\\
                 -\varepsilon^{-1/2}Z_{21}\end{pmatrix}
 \begin{pmatrix}\sqrt\varepsilon I&
                 -\varepsilon^{-1/2}Z_{12}\end{pmatrix}
 +\begin{pmatrix}Y-Z_{11}&0\\0&0\end{pmatrix}
 \succeq0.
\]
Applying the order comparison and compressing to the first summand gives
$f(Y+\varepsilon I)\succeq[h(Z)]_{11}$.
Norm continuity of functional calculus as $\varepsilon\downarrow0$
gives $f(Y)\succeq[h(Z)]_{11}$.

Now let $\Phi$ be positive subunital with $\Phi(X)\preceq Y$,
and represent its target algebra faithfully on a Hilbert space.
The map
\[
 \Psi(a\oplus z)=\Phi(a)+z(I-\Phi(I))
\]
is unital positive. Its restriction to the commutative algebra
generated by $X\oplus0$ and the identity is completely positive,
so it has a unital Stinespring representation
$\Psi(a)=V^*\pi(a)V$ with $V$ an isometry.
For $Z=\pi(X\oplus0)$, the compression to $\operatorname{ran}V$,
identified with the target Hilbert space, is $Z_{11}=\Phi(X)\preceq Y$.
The preceding block comparison therefore gives
\[
 f(Y)\succeq V^*h(\pi(X\oplus0))V
 =\Phi(h(X))+h(0)(I-\Phi(I)).
\]
This proves the fourth condition. Taking $\Phi$ unital and $Y=\Phi X$
gives the second condition, which implies the third by applying
the positive map $(Z_1,Z_2)\mapsto\lambda Z_1+(1-\lambda)Z_2$.

Conversely, if $A\succeq B\succeq0$, set
$C_\lambda=\lambda(A-B)/(1-\lambda)$ for $0<\lambda<1$.
Then $\lambda A=\lambda B+(1-\lambda)C_\lambda$, so the third condition
and $h\ge0$ give
$f(\lambda A)\succeq\lambda h(B)$.
Letting $\lambda\uparrow1$ proves the first condition.

To pass from all finite matrices to arbitrary bounded operators,
fix a vector $v$ and compress $A,B$ to
\[
 \operatorname{span}\{v,Av,\ldots,A^mv,Bv,\ldots,B^mv\}.
\]
The compressed pair remains ordered, and its polynomial moments at $v$
agree with those of the original pair through degree $m$.
Uniform polynomial approximation of $f,h$ on a common spectral interval
therefore proves the operator comparison at $v$.
The constant statement follows by taking $h=cf$. The fourth condition
then gives the combined comparison with an additional nonnegative
term $cf(0)(I-\Phi(I))$, while its version without that term implies
the order comparison by taking $\Phi$ to be the identity.
\end{proof}

\begin{remark}
The full half-line in Lemma~\ref{kernels:jensen:equivalence} is part of its
hypothesis. Both auxiliary constructions may have arbitrarily large
norm, even when the original operators lie in a fixed bounded interval.
The lemma does not assert the same equivalence on a restricted interval.
\end{remark}

\section[Scalar classification]{Scalar classification by positive Pick functions}
\label{order:sec:pick-classification}

The classification in this section requires neither endpoint asymptotics
nor a harmonic lower bound. Its scalar representation uses the standard
cone of nonnegative operator-monotone functions, equivalently complete
Bernstein functions with their continuous value at zero.
For $x>0$, normalize the representing kernels by
\begin{equation}
 k_s(x)=\frac{(1+s)x}{x+s}\quad(0<s<\infty),
 \qquad k_0(x)=1,\qquad k_\infty(x)=x.
 \label{order:pick:kernel}
\end{equation}
Thus $k_s(1)=1$ for every $s\in[0,\infty]$.
The positive Pick functions have the representation
$g(x)=\int_{[0,\infty]}k_s(x)\,\mu(ds)$, where $\mu$ is a finite
positive measure; the endpoint masses encode the constant and linear
terms.

We use the following consequence of Ameur's theorem on Hilbert couples
\cite[Theorem~2.2, Lemma~3.1 and formula~(3.2)]{refAmeurCalderon}.
If $A,B$ are positive definite matrices, possibly of different sizes,
and vectors $u,v$ satisfy
\begin{equation}
 \langle u,A(A+sI)^{-1}u\rangle
 \ge \langle v,B(B+sI)^{-1}v\rangle
 \qquad(s>0),
 \label{order:pick:calderon-hyp}
\end{equation}
then there is a linear map $T$ with
\begin{equation}
 Tu=v,\qquad T^*T\preceq I,\qquad T^*BT\preceq A.
 \label{order:pick:calderon-conclusion}
\end{equation}
Indeed, the two sides of \eqref{order:pick:calderon-hyp} are the
squared quadratic $K$-functionals at parameter $1/s$ for the Hilbert
couples with defining operators $A$ and $B$. Ameur's theorem produces
a contraction on both endpoints. Only the finite-dimensional case
of that theorem is used below.

\begin{theorem}[Positive Pick interpolation between two bounds]
\label{order:pick-sandwich}
Let $F,h:[0,\infty)\to[0,\infty)$ be continuous.
The following assertions are equivalent.
\begin{enumerate}
\item For all bounded positive operators of every dimension,
\[
 A\succeq B\quad\Longrightarrow\quad F(A)\succeq h(B).
\]
\item There is a nonnegative operator-monotone function $g$ on
$[0,\infty)$ such that
\begin{equation}
 h(x)\le g(x)\le F(x)\qquad(x\ge0).
 \label{order:pick-sandwich:bounds}
\end{equation}
\item For every finite list $x_1,\ldots,x_N>0$ and real numbers
$a_1,\ldots,a_N$, the condition
\begin{equation}
 \sum_{i=1}^N a_i\frac{x_i}{x_i+s}\ge0
 \qquad\text{for every }s>0
 \label{order:pick-sandwich:dual-cone}
\end{equation}
implies
\begin{equation}
 \sum_{i=1}^N a_i^+ F(x_i)
 \ge \sum_{i=1}^N a_i^- h(x_i),
 \qquad
 a_i^+=\max\{a_i,0\},\quad a_i^-=\max\{-a_i,0\}.
 \label{order:pick-sandwich:scalar}
\end{equation}
\end{enumerate}
Finite matrices suffice in the first assertion. The equivalent comparison
also holds for nonnegative selfadjoint operators ordered as quadratic
forms, with the conclusion interpreted as an inequality of extended forms.
\end{theorem}

\begin{proof}
The second assertion implies the first by
$F(A)\succeq g(A)\succeq g(B)\succeq h(B)$.
The positive resolvent representation of $g$ gives the same implication
for form-ordered nonnegative selfadjoint operators; the surrounding
scalar bounds hold by spectral calculus.

Suppose the first assertion holds and
\eqref{order:pick-sandwich:dual-cone} is given.
If every $a_i\ge0$, the conclusion is immediate.
Otherwise the cone condition also requires a positive coefficient.
Let $A$ be the diagonal matrix of the $x_i$ with $a_i>0$,
let $B$ be the diagonal matrix of those with $a_i<0$, and give
$u$ and $v$ the respective coordinates $\sqrt{a_i^+}$ and
$\sqrt{a_i^-}$. The cone condition is
\eqref{order:pick:calderon-hyp}, so choose $T$ as in
\eqref{order:pick:calderon-conclusion}.
The positive map $Z\mapsto T^*ZT$ is subunital.
Lemma~\ref{kernels:jensen:equivalence}, applied to $F,h$, gives
\[
 F(A)\succeq T^*h(B)T.
\]
Evaluation at $u$, using $Tu=v$, proves
\eqref{order:pick-sandwich:scalar}.

Now assume the third assertion and fix a finite set of positive
nodes containing $1$. Consider the cone of value vectors
\[
 \mathcal P_N=
 \left\{\left(\int k_s(x_i)\,\mu(ds)\right)_{i=1}^N:
                  \mu\ge0\text{ on }[0,\infty]\right\}
 \subset\mathbb R^N.
\]
This is a closed convex cone. To see closedness, the coordinate at
the node $1$ equals the total mass of $\mu$, so every convergent
sequence of value vectors has uniformly bounded representing
masses. Weak compactness of positive measures on the compactified
half-line then gives a representing measure for its limit.

Taking a single positive node twice, with coefficients $1,-1$,
shows $h(x)\le F(x)$. Hence
$\mathcal J_N=\prod_i[h(x_i),F(x_i)]$ is a nonempty compact box.
If $\mathcal P_N$ and $\mathcal J_N$ were disjoint, finite-dimensional
separation, and the fact that $\mathcal P_N$ is a cone containing
zero, would give real $a_i$ with
\[
 \sum_i a_i k_s(x_i)\ge0\quad(s\in[0,\infty]),
 \qquad
 \sup_{y\in\mathcal J_N}\sum_i a_i y_i<0.
\]
The supremum is
$\sum_i a_i^+F(x_i)-\sum_i a_i^-h(x_i)$.
After division by $1+s$, the first inequality is
\eqref{order:pick-sandwich:dual-cone}; the second contradicts
\eqref{order:pick-sandwich:scalar}.
Thus every such finite set admits a representing measure that
satisfies all its lower and upper bounds.

All these measures have mass at most $F(1)$.
Within that weakly compact set, each constraint at a fixed $x>0$
is closed, since $s\mapsto k_s(x)$ is continuous on $[0,\infty]$.
The finite-intersection property therefore gives one measure
satisfying every constraint on $(0,\infty)$.
Its integral $g$ is operator monotone because every kernel
\eqref{order:pick:kernel} is operator monotone.
The bound $g(x)\le F(x)$ near zero makes its increasing limit
$g(0+)$ finite. Continuity of $F,h$ then extends
\eqref{order:pick-sandwich:bounds} to zero.
\end{proof}

\subsection{Sharp propagation for continuous functions}
\label{order:subsec:general-propagation}

Let $f:[0,\infty)\to[0,\infty)$ be continuous, nonzero, and satisfy
$f(0)=0$. For $c>0$, define its universal relative-order coefficient by
\begin{equation}
 \tau_f(c)=
 \inf_{\substack{d\ge1,\ A,B\in M_d^+,\ A\succeq cB\\
                  v\in\mathbb C^d,\ \langle v,f(B)v\rangle>0}}
 \frac{\langle v,f(A)v\rangle}{\langle v,f(B)v\rangle}.
 \label{order:general:transition}
\end{equation}
Also put $\tau_f(0)=0$.
No scalar monotonicity, concavity, differentiability, or boundedness
of $f$ on the entire half-line is assumed.

\begin{proposition}
\label{order:general:scalar-transition}
For every $c>0$,
\begin{equation}
 \tau_f(c)=
 \max\left\{d\ge0:
 \begin{array}{c}
 \text{there is a finite positive measure }\mu\text{ on }[0,\infty]
 \\[-1pt]
 d f(x)\le\displaystyle\int k_s(x)\,\mu(ds)\le f(cx)
 \quad\text{for every }x>0
 \end{array}\right\}.
 \label{order:general:pick-transition}
\end{equation}
Equivalently,
\begin{equation}
 \tau_f(c)=
 \inf
 \frac{\sum_i a_i^+ f(cx_i)}{\sum_i a_i^- f(x_i)},
 \label{order:general:dual-transition}
\end{equation}
where the infimum runs over all finite positive lists $x_i$ and real
coefficients $a_i$ satisfying
\eqref{order:pick-sandwich:dual-cone}, with positive denominator.
\end{proposition}

\begin{proof}
The defining coefficient is the largest $d$ for which
$f(cA)\succeq d f(B)$ whenever $A\succeq B\succeq0$.
Apply Theorem~\ref{order:pick-sandwich} to
$F(x)=f(cx)$ and $h(x)=d f(x)$.
The universal inequality holds at its infimum coefficient, so the
feasible scalar maximum is attained. The third assertion of that
theorem gives \eqref{order:general:dual-transition}.
\end{proof}

\begin{lemma}[Completely positive transfer of a pair]
\label{order:cp-transfer}
Let $C,D\succeq0$ be finite matrices, with $D\ne0$, and let
$r=\max\{a\ge0:C\succeq aD\}$.
Suppose there is a vector $w$ with $Dw=0$ and
$\langle w,Cw\rangle>0$.
For every target pair $C',D'\succeq0$ with $C'\succeq rD'$,
there is a completely positive map $\Phi$ such that
$\Phi(C)=C'$ and $\Phi(D)=D'$.
\end{lemma}

\begin{proof}
There is a vector $v$ with
$\langle v,Dv\rangle>0$ and
$\langle v,Cv\rangle=r\langle v,Dv\rangle$.
If $\ker C$ is not contained in $\ker D$, take $v\in\ker C$ with
$\langle v,Dv\rangle>0$, in which case $r=0$.
Otherwise restrict to the support of $C$ and use a top eigenvector
of $C^{-1/2}DC^{-1/2}$ to obtain the minimizing quotient.
Define positive functionals
\[
 \ell(X)=\frac{\langle v,Xv\rangle}{\langle v,Dv\rangle},
 \qquad
 m(X)=\frac{\langle w,Xw\rangle}{\langle w,Cw\rangle}.
\]
They satisfy
$\ell(D)=1$, $\ell(C)=r$, $m(D)=0$, and $m(C)=1$.
The map
\begin{equation}
 \Phi(X)=\ell(X)D'+m(X)(C'-rD')
 \label{order:cp-transfer:formula}
\end{equation}
is completely positive and has the required values.
\end{proof}

\begin{theorem}[Sharp coefficients without endpoint assumptions]
\label{order:general:classification}
For the continuous nonzero function $f\ge0$ with $f(0)=0$, set
\[
 \gamma_0=1,\qquad \gamma_{n+1}=\tau_f(\gamma_n).
\]
Then $\gamma_n$ is the largest universal coefficient after $n$
uses of $f$, interspersed with arbitrary common positive linear
maps on bounded positive operators and starting from an ordered
pair $A_0\succeq B_0$.
Finite-dimensional completely positive maps suffice for sharpness.
The fixed initial pair $(I_2,\operatorname{diag}(1,0))$ suffices,
provided an initial completely positive map is allowed.

The sequence decreases to a number $\gamma_f\in[0,1]$, and
\begin{align}
 \gamma_f
 &=\max\bigl(\{0\}\cup
       \{c\in(0,1]:\tau_f(c)\ge c\}\bigr) \notag\\
 &=\max\left(\{0\}\cup
       \left\{c\in(0,1]:
        \begin{array}{c}
        \text{some complete Bernstein function }g\text{ satisfies}\\[-1pt]
        f(t)\le g(t)\le f(ct)/c\quad(t\ge0)
        \end{array}\right\}\right).
 \label{order:general:classification-formula}
\end{align}
In particular, a positive coefficient uniform in depth exists if
and only if the displayed scalar interpolation is possible for
some $c>0$. When $\gamma_f>0$, it is a fixed point of $\tau_f$ and
the interpolation is possible with $c=\gamma_f$.
\end{theorem}

\begin{proof}
The transition $\tau_f$ is nondecreasing, since increasing $c$
restricts the pairs in \eqref{order:general:transition}.
It is right-continuous at every $c>0$.
Indeed, choose a pair and vector whose quotient is within
$\varepsilon$ of $\tau_f(c)$. The pair $(A+\delta B,B)$ is admissible
at $c+\delta$, and continuity of functional calculus makes its
quotient tend to the original one as $\delta\downarrow0$.
Thus
$\limsup_{\delta\downarrow0}\tau_f(c+\delta)
 \le\tau_f(c)+\varepsilon$; monotonicity and then
$\varepsilon\downarrow0$ give right continuity.
For any fixed $t$ with $f(t)>0$,
\[
 0\le\tau_f(c)\le\frac{f(ct)}{f(t)}\longrightarrow0
 \quad(c\downarrow0),
\]
so the extension at zero is right-continuous as well.
For $0\le c\le1$, the test $A=B$ gives $\tau_f(c)\le1$.

A positive map preserves the current order coefficient, while
functional calculus updates it to $\tau_f$.
The finite-matrix definition also gives the comparison on bounded
operators by Lemma~\ref{kernels:jensen:equivalence}, applied to
$f(c\,\cdot)$ and $\tau_f(c)f$.
Hence $\gamma_n$ is a universal coefficient.
Because $\gamma_1\le1$ and $\tau_f$ is nondecreasing, these iterates
decrease. Right continuity identifies their limit as a fixed point.
If $\tau_f(c)\ge c$, induction gives $\gamma_n\ge c$ for all $n$.
This proves the first equality in
\eqref{order:general:classification-formula}. The second follows from
Proposition~\ref{order:general:scalar-transition}, after dividing
its interpolating function by $c$.

To prove finite-depth sharpness, choose a finite near-minimizer of
\eqref{order:general:transition} at the current coefficient.
Adjoin to its input pair a scalar block $(a,0)$ with $f(a)>0$.
After applying $f$, that block is $(f(a),0)$, so the resulting pair
has the auxiliary direction required by
Lemma~\ref{order:cp-transfer}. Its largest comparison coefficient
is unchanged by this additional block.
The lemma maps that output pair to any desired input pair whose
comparison coefficient is at least the current one.
We can therefore concatenate arbitrary finite near-minimizers.
Right continuity of $\tau_f$, including at zero, permits the
successive errors to be chosen small enough at any prescribed
finite depth. The starting pair in the theorem has largest
coefficient $1$ and already has the required auxiliary direction.
This proves optimality of every $\gamma_n$ and of their limit.
\end{proof}

\begin{remark}
\label{order:general:zero-and-concavity}
If $f$ has a zero at any positive point, then
$\tau_f(c)=0$ for every $c>0$.
Otherwise a positive feasible coefficient in
\eqref{order:general:pick-transition} would give a nonzero
nonnegative operator-monotone function that vanishes at an
interior point, which its positive-kernel representation excludes.
Thus every nonzero function with a positive coefficient is positive
on the open half-line.

If $f$ is scalar concave, then $\tau_f$ is concave.
Write $A=cX$ in \eqref{order:general:transition}; for fixed
$X\succeq B$ and $v$, its quotient is a concave function of $c$,
and the infimum preserves concavity.
Since $\tau_f(0)=0$, the ratio $\tau_f(c)/c$ is nonincreasing.
Consequently the positive coefficients preserved in one step form
an interval with endpoint $\gamma_f$.
\end{remark}

\begin{corollary}[Families of functions]
\label{order:family:classification}
\label{order:general:family}
Let $\mathcal F$ be any nonempty family of continuous nonnegative
nonzero functions on $[0,\infty)$, each vanishing at zero. Put
\[
 \tau_{\mathcal F}(c)=\inf_{f\in\mathcal F}\tau_f(c)\quad(c>0),
 \qquad \tau_{\mathcal F}(0)=0,
 \qquad \gamma_0=1,\quad
 \gamma_{n+1}=\tau_{\mathcal F}(\gamma_n).
\]
Then $\gamma_n$ is the optimal universal coefficient after $n$
functional-calculus stages selected from $\mathcal F$, interspersed
with arbitrary common positive linear maps and starting from an
ordered pair. Finite-dimensional completely positive maps suffice
for sharpness. Different functions may be chosen at different stages.

The optimal coefficient uniform in depth is
\begin{align}
 \gamma_{\mathcal F}
 &=\lim_{n\to\infty}\gamma_n
 =\max\bigl(\{0\}\cup
       \{c\in(0,1]:\tau_{\mathcal F}(c)\ge c\}\bigr) \notag\\
 &=\max\left(\{0\}\cup
 \left\{c\in(0,1]:
 \begin{array}{c}
 \text{for every }f\in\mathcal F\text{ there is a complete Bernstein}
 \\[-1pt]
 \text{function }g_f\text{ with }
 f(t)\le g_f(t)\le f(ct)/c\quad(t\ge0)
 \end{array}\right\}\right).
 \label{order:family:classification-formula}
\end{align}
If every member of $\mathcal F$ is scalar concave, then
\begin{equation}
 \gamma_{\mathcal F}=\inf_{f\in\mathcal F}\gamma_f.
 \label{order:family:concave}
\end{equation}
No compactness or boundedness assumption on the family is required.
\end{corollary}

\begin{proof}
The transition $\tau_{\mathcal F}$ is nondecreasing.
For right continuity at $c>0$, choose one member $f$ and one finite
pair and vector whose quotient is within $\varepsilon$ of the joint
infimum. Replacing $A$ by $A+\delta B$ gives an admissible pair at
$c+\delta$ whose quotient converges to the chosen quotient.
Monotonicity and $\varepsilon\downarrow0$ prove right continuity.
At zero, fix any $f\in\mathcal F$ and $t$ with $f(t)>0$; then
\[
 0\le\tau_{\mathcal F}(c)\le\frac{f(ct)}{f(t)}\longrightarrow0.
\]

Every member of $\mathcal F$ preserves the lower coefficient
$\tau_{\mathcal F}(c)$ whenever the input coefficient is $c$.
Consequently the displayed recurrence gives universal bounds.
For sharpness, at each stage choose both a function and a finite
pair near the joint infimum. Adjoin a scalar block $(a,0)$ with
$f(a)>0$ for that chosen function. Lemma~\ref{order:cp-transfer}
then concatenates the stages, while right continuity controls
their finitely many approximation errors as in
Theorem~\ref{order:general:classification}.
The decreasing-limit and largest-fixed-point argument from that
theorem applies to $\tau_{\mathcal F}$.
Finally, $\tau_{\mathcal F}(c)\ge c$ is equivalent to
$\tau_f(c)\ge c$ for every $f\in\mathcal F$; the positive Pick
interpolation theorem gives
\eqref{order:family:classification-formula}.

For scalar-concave $f$, Remark~\ref{order:general:zero-and-concavity}
shows that its positive preserved coefficients form the interval
$(0,\gamma_f]$, interpreted as empty when $\gamma_f=0$.
Intersecting these intervals proves \eqref{order:family:concave}.
\end{proof}

\begin{remark}
\label{order:family:closure}
For a fixed $c\in(0,1]$, the continuous nonnegative nonzero functions
vanishing at zero and satisfying $\tau_f(c)\ge c$ are closed under
composition, positive finite linear combinations, and locally
uniform limits that retain these standing assumptions.
Apply the operator comparisons successively for composition, add
them for linear combinations, and use continuity of functional
calculus on compact spectral intervals for the limit assertion.
Thus \eqref{order:family:classification-formula} also characterizes
families whose common coefficient survives these operations.
\end{remark}

\subsection{Propagation with nonzero endpoint values}
A constant term can turn a one-sided constraint into a two-sided
constraint. For example a function taking values between one and two
forces each output to lie between half and twice the other. Dropping
the second endpoint then permits inputs unavailable in a longer
composition. We give a recurrence that keeps both endpoints.

Write $\mathcal P(l,u)$ for pairs of positive matrices $(A,B)$
satisfying $l B\preceq A\preceq u B$, with the upper constraint
omitted for $u=\infty$. Take $0\le l\le1\le u\le\infty$.
For a collection of pairs containing a nonzero equal pair define its
endpoints to be the greatest universal lower and least universal upper
coefficients, with infinity admitted. Equivalently normalize every
nonzero scalar compression $(a,b)$ to $a+b=1$ and take the infimum
and supremum of $a$; the endpoint ratios are $a/(1-a)$, including
infinity.

\begin{theorem}\label{intervalprop}
Start with all ordered pairs $A\succeq B\succeq0$ and apply prescribed
continuous nonnegative functions $f_1,\ldots,f_q$ on $[0,\infty)$,
none identically zero, with arbitrary common positive linear maps
between steps. Starting at $(l_0,u_0)=(1,\infty)$, take $(l_j,u_j)$
to be the endpoints of
\[
 \{(f_j(A),f_j(B)):(A,B)\in\mathcal P(l_{j-1},u_{j-1})\}
\]
over all finite sizes. They are sharp for the whole sequence,
including on arbitrary bounded operators. After allowing one further
common positive map, the norm closure in each finite size is precisely
$\mathcal P(l_j,u_j)$. Finite completely positive maps suffice for
this closure. In particular, if each $f_j$ before the last either
vanishes at zero or is unbounded, the upper endpoint stays infinite
up to the last step and the lower endpoint follows the one-sided
Pick recurrence, without a zero-at-zero restriction on unbounded
functions.
\end{theorem}
\begin{proof}
For a lower or upper inequality on a fixed input interval of ratios,
finite tests imply the bounded-operator assertion by compressing both
operators onto the span of their powers up to degree $m$ applied to
a test vector. Both order inequalities survive simultaneous compression,
and polynomial approximation on a common bounded interval recovers the
two functional calculi. Common positive maps preserve both inequalities.

At the initial stage the pair $(\diag(1,1),\diag(1,0))$ generates
any ordered pair by sending its two diagonal units to $B,A-B$.
Suppose inductively the input interval is available in the closure.
Continuity gives the prescribed functional outputs in the closure.
Both endpoints can be approached by scalar compressions normalized
to have sum one. Direct sums of two histories are again histories,
since the functions at each stage are prescribed and the maps can
pinch to the chosen summands. Thus both scalar endpoint pairs
$(a_-,1-a_-)$ and $(a_+,1-a_+)$ are simultaneously available in the
closure.

Conversely for any desired pair $(C,D)$ in the new interval write
$H=C+D$. Then $a_-H\preceq C\preceq a_+H$. When $a_-<a_+$ use
the positive matrices
\[
 P_-=(a_+H-C)/(a_+-a_-),\qquad
 P_+=(C-a_-H)/(a_+-a_-).
\]
The map taking the two diagonal units to $P_-,P_+$ sends the scalar
pairs to $C,D$. For coincident endpoints use a single scalar pair
and the positive matrix $H$. These constructions are completely
positive. Nonzero equal outputs are always available since equal
inputs of every size are available before each step. The argument
also shows sharpness immediately after each calculus, before the
optional last map. Finally, when the incoming upper endpoint is
infinite the pairs $(a,0)$ show that the upper endpoint stays
infinite if $f_j(0)=0$ or $f_j$ is unbounded. For a positive lower
endpoint use Theorem~\ref{order:pick-sandwich} on $f_j(l\,\cdot)$
and $c f_j$. At $l=0$ the two inputs are independent and the lower
coefficient is $\inf f_j/\sup f_j$, interpreted as zero for infinite
supremum.
\end{proof}

\subsection{The harmonic lower hypothesis cannot be omitted from the endpoint formula}
\label{order:subsec:endpoint-counterexample}

\begin{proposition}
\label{order:endpoint-counterexample}
Consider the Bernstein function
\[
 f(t)=\tfrac12(1-e^{-t})+\tfrac12(1-e^{-t/100}).
\]
Its endpoint parameters are $s=101/200$ and $L=1$.
The expression from \eqref{order:endpoint:constants} satisfies
\[
 \inf_{t>0}\left(\frac1{f(t)}-\frac1{st}\right)\ge\frac9{10},
\]
whereas the largest coefficient uniform in depth satisfies
$\gamma_f<3/4$.
Thus the endpoint formula for $\sigma_f$ depends on its harmonic
lower hypothesis, even within the Bernstein class.
\end{proposition}

\begin{proof}
Write $\delta=1/100$, so $s=(1+\delta)/2$.
The inequality used in \eqref{order:eta:fixed} gives
\[
 f(t)\le
 q(t):=\frac12\frac{t}{1+t/2}
       +\frac12\frac{\delta t}{1+\delta t/2},
 \qquad f(t)\le1.
\]
Set $c=9/10$. For $t\ge1/[s(1-c)]=2000/101$,
the inequality $f(t)\le st/(1+cst)$ follows from $f(t)\le1$.
For the remaining interval, elementary rearrangement gives
\[
 q(t)\le\frac{st}{1+cst}
 \quad\Longleftrightarrow\quad
 s(1-c)-\frac{\delta}{1+\delta}
       -\delta\left(\frac c2-\frac14\right)t\ge0.
\]
The expression on the right is at least
\[
 \frac{101}{2000}-\frac1{101}-\frac1{500}\frac{2000}{101}
 =\frac{201}{202000}>0.
\]
Hence $f(t)\le st/(1+(9/10)st)$ for all $t>0$,
which proves the lower bound for the displayed infimum.

For the second assertion, use the pair from
Lemma~\ref{order:rank-one-sharpness} with $c=3/4$, $t=1$,
and the upper eigenvalue fixed at $R=20$, while
$\varepsilon$ there tends to zero.
The limiting output coefficient is
\[
 \left[
 f(1)\left\{\frac{4/3-1/20}{101/200}+\frac1{f(20)}\right\}
 \right]^{-1}.
\]
The elementary estimates $e>8/3$ and
$1-e^{-x}\ge x-x^2/2$ give
$f(1)>5/16+199/40000=12699/40000$.
Also $1-e^{-x}<x$ gives $f(20)<3/5$.
Therefore the reciprocal of this limiting coefficient is larger than
\[
 \frac{12699}{40000}
 \left(\frac{770}{303}+\frac53\right)
 =\frac{12699}{40000}\frac{425}{101}
 >\frac43.
\]
It follows that $\tau_f(3/4)<3/4$.
Since $f$ is concave, Remark~\ref{order:general:zero-and-concavity}
makes $\tau_f(c)/c$ nonincreasing. The maximal preserved
coefficient is attained by Theorem~\ref{order:general:classification},
so $\gamma_f<3/4$.
\end{proof}

\begin{theorem}[Jensen bound]\label{kernels:exp:jensen}
For every Bernstein function $f$, every unital positive linear map $\Phi$ between unital C*-algebras, and every bounded positive element $A$,
\begin{equation}
 \boxed{\quad f(\Phi A)\succeq\kappa_0\Phi(f(A)).\quad}
 \label{kernels:exp:jensenineq}
\end{equation}
The coefficient is sharp uniformly over all such functions, maps, and dimensions. For the representation \eqref{kernels:exp:levy}, the stronger statement is
\begin{equation}
 f(\Phi A)\succeq\kappa_0\Phi(f(A))
 +(1-\kappa_0)(\alpha I+\beta\Phi A).
 \label{kernels:exp:jensenrefined}
\end{equation}
In particular,
\begin{equation}
 e^{-\Phi A}\preceq(1-\kappa_0)I+\kappa_0\Phi(e^{-A}),
 \label{kernels:exp:expjensen}
\end{equation}
again with the best universal coefficient.
\end{theorem}

\begin{proof}
Define the complete Bernstein comparator
\begin{equation}
 \begin{split}
 \widetilde f(x)
 &=\alpha+\beta x+\int_{(0,\infty)}\frac{sx}{1+sx}\,\rho(ds)\\
 &=\int_0^\infty e^{-u}f(ux)\,du.
 \end{split}
 \label{kernels:exp:comparator}
\end{equation}
The scalar inequalities
$\kappa_0(1-e^{-x})\le x/(1+x)\le1-e^{-x}$ imply
\[
 \kappa_0 f(x)+(1-\kappa_0)(\alpha+\beta x)
 \le\widetilde f(x)\le f(x).
\]
Each function $x\mapsto sx/(1+sx)$ is operator concave, so inverse Jensen under the positive integral gives
\[
 f(\Phi A)\succeq\widetilde f(\Phi A)
 \succeq\Phi(\widetilde f(A))
 \succeq\kappa_0\Phi(f(A))
 +(1-\kappa_0)(\alpha I+\beta\Phi A).
\]
All scalar functions are bounded on the spectrum of $A$, and the L\'evy integrability condition justifies the positive-map integral.

For sharpness, suppose a coefficient $c$ were valid for all two-term positive averages and the function $f(x)=1-e^{-x}$. Given finite-dimensional $A\succeq B\succeq0$ and $0<\lambda<1$, put
$C_\lambda=\lambda(A-B)/(1-\lambda)$. Since
$\lambda B+(1-\lambda)C_\lambda=\lambda A$, the proposed Jensen bound would give
\[
 f(\lambda A)\succeq
 c\{\lambda f(B)+(1-\lambda)f(C_\lambda)\}
 \succeq c\lambda f(B).
\]
Letting $\lambda\uparrow1$ yields $f(A)\succeq c f(B)$. Theorem~\ref{kernels:exp:order} forces $c\le\kappa_0$.
\end{proof}

\begin{theorem}[Optimal complete Bernstein approximation]
\label{kernels:exp:approximation}
The smallest constant $C$ with the following property is
$C=\kappa_0^{-1}$: every Bernstein function $f$ admits a complete
Bernstein function $g$ such that
\begin{equation}
 g(x)\le f(x)\le Cg(x)\qquad(x\ge0).
 \label{kernels:exp:approximation-inequality}
\end{equation}
In particular, the coefficient is optimal over all possible choices
of $g$, and the function $f(x)=1-e^{-x}$ already forces it.
\end{theorem}

\begin{proof}
The complete Bernstein comparator $\widetilde f$ in
\eqref{kernels:exp:comparator} satisfies
$\kappa_0f\le\widetilde f\le f$, proving existence with
$C=\kappa_0^{-1}$. Conversely, suppose a complete Bernstein $g$
satisfies \eqref{kernels:exp:approximation-inequality} for
$f(x)=1-e^{-x}$. For every ordered positive pair $A\succeq B$,
operator monotonicity of $g$ gives
\[
 f(A)\succeq g(A)\succeq g(B)\succeq C^{-1}f(B).
\]
The sharpness in Theorem~\ref{kernels:exp:order} forces
$C^{-1}\le\kappa_0$.
\end{proof}

\begin{corollary}[Completely monotone functions]
\label{kernels:jensen:completely-monotone}
Let $g:[0,\infty)\to[0,\infty)$ be completely monotone on $(0,\infty)$
with finite continuous value $g(0)$. For every unital positive map
$\Phi$ and bounded positive $X$,
\begin{equation}
 \boxed{\qquad
 g(\Phi X)\preceq
 (1-\kappa_0)g(0)I+\kappa_0\Phi(g(X)).
 \qquad}
 \label{kernels:jensen:cm}
\end{equation}
The coefficient $\kappa_0$ is sharp uniformly over this class,
already for $g(t)=e^{-t}$.
For nonnegative selfadjoint $A\succeq B$ ordered as quadratic forms,
the same coefficient gives the bounded-operator inequality
\[
 g(A)\preceq(1-\kappa_0)g(0)I+\kappa_0g(B).
\]
\end{corollary}

\begin{proof}
The function $f(t)=g(0)-g(t)$ is a Bernstein function vanishing at zero.
Apply Theorem~\ref{kernels:exp:jensen} and use $\Phi(I)=I$.
The form-order statement follows from Theorem~\ref{kernels:exp:bernstein}.
Sharpness follows from the respective exponential cases. If $g(0)=0$,
nonnegativity and complete monotonicity force $g=0$.
\end{proof}

\begin{theorem}[Subunital maps and order comparison]
\label{kernels:jensen:subunital}
Let $f$ have the Bernstein representation \eqref{kernels:exp:levy}.
Suppose $\Phi$ is positive, $\Phi(I)\preceq I$, and $X,Y$ are bounded
positive operators with $\Phi(X)\preceq Y$. Then
\begin{equation}
 \boxed{\quad
 f(Y)\succeq\kappa_0\Phi(f(X))
 +\alpha(I-\kappa_0\Phi(I))
 +\beta(Y-\kappa_0\Phi X)
 \succeq\kappa_0\Phi(f(X)).\quad}
 \label{kernels:jensen:subunital-inequality}
\end{equation}
The coefficient is sharp uniformly over this class. Taking $Y=\Phi X$
gives subunital Jensen with its affine part retained precisely.
In particular, if $A_i\succeq0$ and bounded operators $V_i$ satisfy
$\sum_iV_i^*V_i\preceq I$, then
\begin{equation}
 f\!\left(\sum_iV_i^*A_iV_i\right)
 \succeq\kappa_0\sum_iV_i^*f(A_i)V_i.
 \label{kernels:jensen:kraus}
\end{equation}
The left side may be replaced by $f(Y)$ whenever
$Y\succeq\sum_iV_i^*A_iV_i$.
\end{theorem}

\begin{proof}
Write $f(t)=\alpha+\beta t+f_0(t)$, where $f_0$ is the jump part of the
Bernstein representation, and let $\widetilde f_0$ be its comparator
\eqref{kernels:exp:comparator}. It is operator monotone, operator concave,
and vanishes at zero. The map
\[
 \Psi(Z\oplus z)=\Phi(Z)+z(I-\Phi(I))
\]
is unital positive. Applying inverse Jensen to the resolvent kernels
of $\widetilde f_0$ at $X\oplus0$ gives subunital Jensen. Thus
\[
 f_0(Y)\succeq\widetilde f_0(Y)
 \succeq\widetilde f_0(\Phi X)
 \succeq\Phi(\widetilde f_0(X))
 \succeq\kappa_0\Phi(f_0(X)).
\]
Adding the affine part proves
\eqref{kernels:jensen:subunital-inequality}.
For \eqref{kernels:jensen:kraus}, use the positive subunital map
$(Z_i)\mapsto\sum_iV_i^*Z_iV_i$ on the direct-sum algebra.
Sharpness follows by taking $\Phi$ to be the identity in the sharp
order examples; the operator-weight form also includes the sharp
weighted Jensen examples.
\end{proof}

\begin{corollary}[Hilbert space interpolation]
\label{kernels:jensen:interpolation}
Let $T$ be a contraction, and let $A,B\succeq0$ be bounded operators
with $T^*AT\preceq B$. For every Bernstein function $f$,
\begin{equation}
 T^*f(A)T\preceq\kappa_0^{-1}f(B).
 \label{kernels:jensen:interpolation-inequality}
\end{equation}
The constant is sharp uniformly over the Bernstein class, already for
real two-by-two matrices and $T=I$.
The assertion also holds for nonnegative selfadjoint $A,B$ under the
form assumption
\[
 T D(B^{1/2})\subseteq D(A^{1/2}),\qquad
 \norm{A^{1/2}Tv}\le\norm{B^{1/2}v}
 \quad(v\in D(B^{1/2})).
\]
In this case $T D(f(B)^{1/2})\subseteq D(f(A)^{1/2})$ and
\[
 \norm{f(A)^{1/2}Tv}^{2}
 \le\kappa_0^{-1}\norm{f(B)^{1/2}v}^{2}
 \quad(v\in D(f(B)^{1/2})).
\]
\end{corollary}

\begin{proof}
For bounded inputs, apply Theorem~\ref{kernels:jensen:subunital} to
$\Phi(X)=T^*XT$. For the form extension, set
$A_n=A(I+A/n)^{-1}$. These bounded operators increase spectrally to
$A$, and $T^*A_nT\preceq B$ as forms. Resolvent monotonicity and
subunital Jensen for the comparator give
\[
 f(B)\succeq\widetilde f(B)
 \succeq\widetilde f(T^*A_nT)
 \succeq T^*\widetilde f(A_n)T
 \succeq\kappa_0T^*f(A_n)T.
\]
All statements involving an unbounded term are interpreted as
quadratic forms. Since a Bernstein function is increasing,
$f(A_n)$ increases spectrally to $f(A)$. Monotone convergence of
quadratic forms gives both the domain inclusion and the inequality.
\end{proof}

\begin{corollary}[Sharp constant for a single Hilbert couple]
\label{kernels:jensen:singlecouple}
Let $A$ be a nonnegative selfadjoint operator with trivial kernel.
For a bounded operator $T$, write $\norm T_A$ for its norm with
respect to the Hilbert norm $\norm{A^{1/2}v}$, with the domain
condition $T D(A^{1/2})\subseteq D(A^{1/2})$ understood. If
$\norm T_A<\infty$, then every nonzero Bernstein function $f$
satisfies
\begin{equation}
 \boxed{\quad
 \norm T_{f(A)}\le\kappa_0^{-1/2}
 \max\{\norm T,\norm T_A\}.
 \quad}
 \label{kernels:jensen:singlecouple-inequality}
\end{equation}
Here the norms extend to the corresponding Hilbert completions.
The constant $\kappa_0^{-1/2}$ is the smallest uniform constant,
already for a strictly positive real $4\times4$ matrix $A$ and
$f(x)=1-e^{-x}$.
\end{corollary}

\begin{proof}
Set $M=\max\{\norm T,\norm T_A\}$. If $M>0$, then $T/M$ is a
contraction and
\[
 \norm{A^{1/2}(T/M)v}\le\norm{A^{1/2}v}
 \quad(v\in D(A^{1/2})).
\]
Corollary~\ref{kernels:jensen:interpolation}, with the two defining
operators both equal to $A$, proves
\eqref{kernels:jensen:singlecouple-inequality}, including its domain
inclusion. The case $M=0$ is immediate.

For sharpness, let $0\le c<\kappa_0^{-1/2}$ and use
Theorem~\ref{kernels:exp:order} to choose real $2\times2$ matrices
$A_0\succeq B_0\succeq0$ for which
\[
 f(B_0)\not\preceq c^2f(A_0),\qquad f(x)=1-e^{-x}.
\]
Replacing both inputs by $A_0+\delta I,B_0+\delta I$ for sufficiently
small $\delta>0$ preserves the strict failure and makes both
matrices positive definite. Use these regularized matrices to form
\[
 S=\begin{pmatrix}A_0&0\\0&B_0\end{pmatrix},\qquad
 T=\begin{pmatrix}0&0\\I&0\end{pmatrix}.
\]
Then $T^*T\preceq I$, $\norm T=1$, and
\[
 T^*ST=\begin{pmatrix}B_0&0\\0&0\end{pmatrix}\preceq S,
 \qquad
 T^*f(S)T=\begin{pmatrix}f(B_0)&0\\0&0\end{pmatrix}
 \not\preceq c^2f(S).
\]
Thus $\max\{\norm T,\norm T_S\}=1$ and
$\norm T_{f(S)}>c$, which proves sharpness for a single
four-dimensional Hilbert couple.
\end{proof}

\begin{proposition}[Kernels of the comparison gaps]
\label{kernels:jensen:kernels}
Under the bounded-input hypotheses of
Theorem~\ref{kernels:jensen:subunital}, suppose $f$ is a nonzero Bernstein
function with $f(0)=0$. Then
\begin{equation}
 \ker\bigl(f(Y)-\kappa_0\Phi(f(X))\bigr)=\ker Y.
 \label{kernels:jensen:gap-kernel}
\end{equation}
If $f(0)>0$, the gap is at least $(1-\kappa_0)f(0)I$.
After subtracting the affine correction in
\eqref{kernels:jensen:subunital-inequality}, the gap has kernel $\ker Y$
when the L\'evy measure is nonzero and is identically zero for affine
$f$.
For unbounded form-ordered $A\succeq B$, a nonzero Bernstein function
vanishing at zero satisfies
\[
 q_{f(A)}[v]-\kappa_0q_{f(B)}[v]=0
 \quad\Longleftrightarrow\quad v\in\ker A,
 \qquad v\in D(f(A)^{1/2}).
\]
\end{proposition}

\begin{proof}
If the L\'evy measure is nonzero, then
$f_0(t)-\widetilde f_0(t)>0$ for every $t>0$, because
$1-e^{-st}-st/(1+st)>0$ for $s,t>0$.
This is the first positive gap in the proof of
Theorem~\ref{kernels:jensen:subunital}, so every null vector of the
refined gap lies in $\ker Y$. If $v\in\ker Y$, then
$\Phi(X)v=0$. For any continuous nonnegative $u$ with $u(0)=0$,
continuity on the bounded spectrum gives
$u(t)\le\varepsilon+C_\varepsilon t$.
Positivity of $\Phi$ and $\varepsilon\downarrow0$ imply
$\Phi(u(X))v=0$. This proves the reverse inclusion.
For a pure nonzero drift, the unrefined gap is
$\beta(Y-\kappa_0\Phi X)\succeq(1-\kappa_0)\beta Y$,
which has precisely the same kernel. The claims about the constant
and affine parts follow from the correction.
The form-order assertion follows by the same argument using the
positive integral gap; a pure drift is handled by
$q_A-\kappa_0q_B\ge(1-\kappa_0)q_A$.
\end{proof}

For a Bernstein function $f$, its perspective is
\[
 \mathcal P_f(A,B)
 =B^{1/2}f(B^{-1/2}AB^{-1/2})B^{1/2},
 \qquad A\succeq0,\quad B>0.
\]
All operators in the following corollary are bounded; $B>0$ denotes
positive invertibility.

\begin{corollary}[Perspectives]
\label{kernels:jensen:perspective}
Let $\Phi$ be any positive linear map between unital C*-algebras,
let $A\succeq0$, $B>0$, and assume $\Phi(B)>0$. Then
\begin{equation}
 \boxed{\qquad
 \mathcal P_f(\Phi(A),\Phi(B))
 \succeq\kappa_0\,\Phi(\mathcal P_f(A,B)).
 \qquad}
 \label{kernels:jensen:perspective-map}
\end{equation}
Neither unitality nor complete positivity of $\Phi$ is required.
In particular, for finitely many $A_i\succeq0$, $B_i>0$,
\begin{equation}
 \mathcal P_f\!\left(\sum_iA_i,\sum_iB_i\right)
 \succeq\kappa_0\sum_i\mathcal P_f(A_i,B_i).
 \label{kernels:jensen:perspective-sum}
\end{equation}
There is also a joint order comparison with the same single coefficient:
if $A\succeq C\succeq0$ and $B\succeq D>0$, then
\begin{equation}
 \mathcal P_f(A,B)\succeq\kappa_0\mathcal P_f(C,D)
 +\alpha(B-\kappa_0D)+\beta(A-\kappa_0C)
 \succeq\kappa_0\mathcal P_f(C,D).
 \label{kernels:jensen:perspective-order}
\end{equation}
The coefficient is sharp uniformly over Bernstein functions in all
three inequalities.
\end{corollary}

\begin{proof}
The normalized map
\[
 \Psi(X)=\Phi(B)^{-1/2}
 \Phi(B^{1/2}XB^{1/2})\Phi(B)^{-1/2}
\]
is unital positive. Apply Theorem~\ref{kernels:exp:jensen} to $\Psi$ and
$X=B^{-1/2}AB^{-1/2}$, and then conjugate by $\Phi(B)^{1/2}$.
This gives \eqref{kernels:jensen:perspective-map}.
The sum map from a direct-sum algebra gives
\eqref{kernels:jensen:perspective-sum}.
Setting $B=I$ and taking $\Phi$ unital recovers Jensen sharpness.
For sharpness of the sum form, set
$A_i=\lambda_iX_i$, $B_i=\lambda_iI$ with
$\lambda_i>0$ and $\sum_i\lambda_i=1$. The two sides become
$f(\sum_i\lambda_iX_i)$ and
$\kappa_0\sum_i\lambda_if(X_i)$, respectively.
For joint order, first apply \eqref{kernels:jensen:perspective-sum} to
$(C,D)$ and $(A-C,B-D+\varepsilon I)$, discard the nonnegative second
perspective, and let $\varepsilon\downarrow0$.
This proves the basic comparison. Apply it to the jump part $f_0$ and
add the affine perspective $\alpha B+\beta A$ to retain the stated
correction. Finally $B=D=I$ recovers the sharp order comparison.
\end{proof}

\begin{corollary}[Finite compositions]\label{kernels:exp:composition}
Let $f_1,\ldots,f_m$ be Bernstein functions, interpreted continuously at zero, and put $F=f_m\circ\cdots\circ f_1$. For every form-ordered pair $0\preceq B\preceq A$,
\[
 F(A)\succeq\kappa_0F(B).
\]
If $\Psi=\Phi_\ell\circ\cdots\circ\Phi_1$ is any compatible finite composition of unital positive maps, then for bounded $A\succeq0$,
\[
 F(\Psi A)\succeq\kappa_0\Psi(F(A)).
\]
The coefficient is independent of both numbers of compositions. It is sharp uniformly for each positive number of functional compositions and map compositions. The functional composition and the map composition in this statement are formed separately.
In particular, for every $t>0$ the subordinated semigroups satisfy
\begin{equation}
 I-e^{-tF(A)}\succeq\kappa_0[I-e^{-tF(B)}],
 \label{kernels:exp:subordinated}
\end{equation}
or, equivalently, for every vector $v$,
\[
 \norm v^2-\norm{e^{-tF(A)/2}v}^2
 \ge\kappa_0\bigl(\norm v^2-\norm{e^{-tF(B)/2}v}^2\bigr).
\]
This coefficient is uniform over the function $F$, the time $t$, and the Hilbert-space dimension.
\end{corollary}

\begin{proof}
The Bernstein class is closed under finite functional composition \cite[Chapter~3]{SSV}, and a composite of unital positive maps is unital positive. Apply Theorems~\ref{kernels:exp:bernstein} and \ref{kernels:exp:jensen} once to the composite objects. Uniform sharpness at any depth follows by inserting identity functions and maps into the sharp examples. The same conclusion applies after positive sums, and after finite-valued pointwise limits that retain the continuous value at zero, since these operations preserve the Bernstein class.
For \eqref{kernels:exp:subordinated}, apply the order theorem to the single Bernstein function $x\mapsto1-e^{-tF(x)}$. Taking quadratic forms gives the energy statement. Its sharpness follows from $F(x)=x$.
\end{proof}

\section{Lower functions from endpoint data}
\label{sec:bernstein-envelope}

\begin{proposition}\label{kernels:exp:boundedf}
Let $f:[0,\infty)\to[0,\infty)$ be bounded and continuous, with
\[
 f(0)=0,\qquad f'(0+)=s>0,\qquad
 \lim_{x\to\infty}f(x)=L>0.
\]
Suppose
$f(x)\ge g(x):=sLx/(L+sx)$ for every $x\ge0$. For every nonnegative continuous $h$ with $h(0)=0$, one has the equivalence
\begin{equation}
 f(A)\succeq h(B)\text{ for every }0\preceq B\preceq A
 \quad\Longleftrightarrow\quad h(x)\le g(x)\text{ for every }x\ge0.
 \label{kernels:exp:envelope}
\end{equation}
Here operator pairs may be unbounded and form-ordered, with the inequality interpreted as an extended quadratic-form inequality. In particular, $g$ is the greatest nonnegative operator-monotone minorant of $f$. The largest coefficient $c$ for which
$f(A)\succeq c f(B)$ holds for every form-ordered pair
$0\preceq B\preceq A$ is precisely
\begin{equation}
 c_f=\inf_{x>0}\frac{sLx}{(L+sx)f(x)}.
 \label{kernels:exp:generalconstant}
\end{equation}
It is strictly positive, and its optimality is already witnessed by real $2\times2$ matrices.
The same $c_f$ is the largest coefficient in
$f(\Phi A)\succeq c_f\Phi(f(A))$ for all unital positive maps and positive bounded inputs. More generally, the two conditions in \eqref{kernels:exp:envelope} are equivalent to
\[
 f(\Phi A)\succeq\Phi(h(A))
 \quad\text{for every unital positive $\Phi$ and bounded $A\succeq0$.}
\]
\end{proposition}

\begin{proof}
The function $g(x)=L-L^2/(L+sx)$ is operator monotone, including for form order. Thus $h\le g$ implies
$f(A)\succeq g(A)\succeq g(B)\succeq h(B)$.
Conversely, use the matrices $A,B$ in the proof of Theorem~\ref{kernels:exp:order}. Since $h(B)=h(b)pp^*$, the determinant condition gives
\[
 h(b)\le\frac{f(a)f(M)}{qf(M)+(1-q)f(a)}.
\]
First let $M\to\infty$ and then $a\downarrow0$. This gives $h(b)\le sLb/(L+sb)=g(b)$, proving \eqref{kernels:exp:envelope}. If $h$ is an operator-monotone minorant of $f$, then $f(A)\succeq h(A)\succeq h(B)$, so the same argument proves its pointwise domination by $g$.

Taking $h=c f$ in \eqref{kernels:exp:envelope} gives \eqref{kernels:exp:generalconstant}.
The ratio in \eqref{kernels:exp:generalconstant} tends to $1$ at both endpoints and is strictly positive and continuous inside, so its infimum is positive.
The mixed-function Jensen equivalence and the equality of the optimal coefficients follow from Lemma~\ref{kernels:jensen:equivalence}.
\end{proof}

\begin{corollary}[Powers of the resolvent]\label{kernels:exp:resolventpowers}
For $r>0$, let $f_r(x)=1-(1+x)^{-r}$. Its largest universal order coefficient and its largest universal Jensen coefficient coincide. They are
\begin{equation}
 c_r=
 \begin{cases}
 1,&0<r\le1,\\[2pt]
 \displaystyle\min_{x>0}
 \frac{rx}{(1+rx)[1-(1+x)^{-r}]},&r>1.
 \end{cases}
 \label{kernels:exp:resolventconstant}
\end{equation}
Thus $f_r(A)\succeq c_rf_r(B)$ for nonnegative form-ordered $A\succeq B$, and $f_r(\Phi X)\succeq c_r\Phi(f_r(X))$ for every unital positive $\Phi$ and bounded $X\succeq0$. For $r>1$ the minimum occurs at the unique positive root $x_r$ of
\begin{equation}
 (1+x_r)^{r+1}=1+(r+1)x_r+r^2x_r^2.
 \label{kernels:exp:resolventroot}
\end{equation}
In particular,
\[
 c_1=1,\qquad c_2=\frac89\quad(x_2=1),\qquad
 c_r\downarrow\kappa_0\quad\text{as }r\to\infty,
\]
with strict decrease for $r\ge1$. Optimality for $r>1$ is already witnessed by real $2\times2$ matrices.
\end{corollary}

\begin{proof}
Every $f_r$ is Bernstein, since $f_r'(x)=r(1+x)^{-r-1}$ is completely monotone. For $0<r\le1$, the function $(1+x)^{-r}$ is operator-monotone decreasing by inversion and the L\"owner--Heinz inequality. Therefore $f_r$ is operator monotone, and Lemma~\ref{kernels:jensen:equivalence} gives coefficient $1$ also for Jensen. Equal positive scalar inputs show that the coefficient cannot exceed $1$.

For $r>1$, the endpoint data are $s=r$ and $L=1$. Bernoulli's inequality gives
\[
 (1+x)^r\ge1+rx,
 \qquad f_r(x)\ge\frac{rx}{1+rx}.
\]
Proposition~\ref{kernels:exp:boundedf} proves \eqref{kernels:exp:resolventconstant} and its sharpness. Differentiating the ratio gives \eqref{kernels:exp:resolventroot}. The function
\[
 \frac{(1+x)^{r+1}-1-(r+1)x}{x^2}
 =r(r+1)\int_0^1(1-u)(1+ux)^{r-1}\,du
\]
increases strictly from $r(r+1)/2<r^2$ to infinity. Hence the critical root is unique. The ratio tends to $1$ at both endpoints and is strictly less than $1$ inside, so that root is its minimum. For $r=2$ the root equation reduces to $x^2(x-1)=0$, giving $c_2=8/9$.

Finally, put $x=u/r$. For every fixed $u>0$,
\[
 \frac{u}{(1+u)[1-(1+u/r)^{-r}]}
 \downarrow\frac{u}{(1+u)(1-e^{-u})}
 \quad(r\to\infty),
\]
because $(1+u/r)^r$ increases strictly to $e^u$. Taking the infimum over $u$ and then over $r$ proves $c_r\downarrow\kappa_0$. The decrease is strict by evaluating a larger $r$ at an interior minimizer for the smaller $r$; the case $r=1$ follows from $c_r<1$ for $r>1$.
\end{proof}

The simpler coefficient $3/4$ is also valid. Indeed, for $0<t<3$,
\[
 \frac d{dt}\left[\log\frac{3(1+t)}{3-t}-t\right]
 =\frac{(t-1)^2}{(1+t)(3-t)}\ge0.
\]
Consequently $(1+t)^{-1}\le1/4+3e^{-t}/4$ on that interval; for $t\ge3$ the same inequality is immediate. This proves $\kappa_0\ge3/4$ directly.

\section[Mixed Jensen and arbitrary words]{Mixed Jensen comparison and arbitrary words}
\label{order:sec:jensen}

\begin{theorem}[Scaled mixed Jensen comparison]
\label{order:scaled-jensen}
Let $\Phi$ be a positive subunital map between unital C*-algebras,
let $X,Y$ be bounded positive elements, and let $c>0$.
For every Bernstein function $f$,
\begin{equation}
 Y\succeq c\Phi(X)
 \quad\Longrightarrow\quad
 f(Y)\succeq
 \eta(c)\Phi(f(X))
 +\eta(c)f(0)(I-\Phi(I)).
 \label{order:scaled-jensen:bound}
\end{equation}
The coefficient $\eta(c)$ is optimal over these data.
For a function satisfying \eqref{order:endpoint:hypotheses},
the sharp coefficient in the same assertion is $\eta_f(c)$.
For the class $\mathcal T_{1,1-R}$, it is $\eta_R(c)$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{kernels:jensen:equivalence} to the two functions
$F_c(t)=f(ct)$ and $h_c(t)=\eta(c)f(t)$.
The required universal order comparison
$F_c(A)\succeq h_c(B)$ for $A\succeq B\succeq0$ is
Theorem~\ref{order:relative-order}, applied to $cA\succeq cB$.
Since $Y/c\succeq\Phi(X)$, the fourth assertion of the equivalence
gives \eqref{order:scaled-jensen:bound}.
The identity map recovers the sharp relative-order problem.
The same argument applies to the transition functions in
Theorems~\ref{order:endpoint} and \ref{order:thorin}.
\end{proof}

Consider a finite word $W$ consisting of positive subunital maps and
Bernstein functional calculi, in any order. The maps have compatible
domains and codomains. Let $\Psi$ be the composition of all maps
in their order of occurrence, and let $F$ be the scalar composition
of all functions in their order of occurrence. An empty composition
is the identity. For instance, if the operations are applied in the
order $\Phi_1,f_1,\Phi_2,f_2$, then
\[
 W(X)=f_2\bigl(\Phi_2(f_1(\Phi_1(X)))\bigr),\qquad
 \Psi=\Phi_2\circ\Phi_1,\qquad F=f_2\circ f_1.
\]

\begin{theorem}[Moving the maps outside a finite word]
\label{order:word}
With the preceding notation, combine consecutive Bernstein functions
into one block, and let $q$ be the number of nonlinear blocks that
occur after the first map. Then, for every bounded positive $X$,
\begin{equation}
 W(X)\succeq c_q\,\Psi(F(X))
 \succeq\tfrac12\,\Psi(F(X)),
 \qquad c_q=\eta^{\circ q}(1).
 \label{order:word:bound}
\end{equation}
If there is no map, take $q=0$.
The nonlinear block before the first map incurs no loss.
\end{theorem}

\begin{proof}
After each prefix of the word, denote its value by $Y$, the composition
of the maps already encountered by $\Psi_0$, and the composition of
the functions already encountered by $F_0$. Maintain
\[
 Y\succeq d\,\Psi_0(F_0(X)).
\]
Before the first map this is equality with $d=1$.
A new positive map preserves $d$ and extends $\Psi_0$.
At a subsequent nonlinear block $f$, the accumulated map $\Psi_0$
is positive subunital. Apply Theorem~\ref{order:scaled-jensen} to
$Y\succeq d\,\Psi_0(F_0(X))$ and discard the nonnegative term involving
$I-\Psi_0(I)$. This gives
\[
 f(Y)\succeq\eta(d)\Psi_0(f(F_0(X))).
\]
It therefore updates $d$ to $\eta(d)$ and extends $F_0$ in its
original order. Consecutive Bernstein functions form a Bernstein
function, so each nonlinear block can be treated by one such update.
After all prefixes this is \eqref{order:word:bound}.
\end{proof}

For functions from $\mathcal T_{1,1-R}$ the same prefix proof gives
the coefficient $\eta_R^{\circ q}(1)\ge\sigma_R$, with one update for
each function following the first map. Consecutive functions may be
combined whenever their composition remains in that class.
The endpoint transition $\eta_f$ likewise applies to words formed
from one fixed function satisfying
\eqref{order:endpoint:hypotheses}, counting its individual uses
after the first map.

Theorem~\ref{rearrangement:sharp-rearrangement} proves optimality over all
Bernstein words at every fixed $q$. Prescribing the scalar functions
can retain more information, as Theorem~\ref{rearrangement:bounded-word} shows.
Subunitality is necessary for this
formulation with arbitrary Bernstein functions: for the scalar map
$\Phi_a(x)=ax$, the function $f(x)=1-e^{-x}$ and $X=1$,
$f(\Phi_a(X))/\Phi_a(f(X))$ tends to zero as $a\to\infty$.

\subsection{Optimality for the rearrangement of an entire word}
\label{rearrangement:subsec:sharp-rearrangement}

The shared input in the two arrangements still permits the full
finite-depth loss. A large scalar coordinate makes the necessary
positive additions available inside unital completely positive maps.

\begin{theorem}[Sharp rearrangement coefficients]
\label{rearrangement:sharp-rearrangement}
Let $b_q$ be the largest coefficient valid in
\[
 W(X)\succeq b_q\,\Psi(F(X))
\]
for all words of positive subunital maps and Bernstein functional
calculi, where $q$ counts the nonlinear blocks after the first map
as in Theorem~\ref{order:word}. Then
\begin{equation}
 b_q=c_q=\eta^{\circ q}(1),
 \qquad \inf_{q\ge0}b_q=\tfrac12.
 \label{rearrangement:sharp-rearrangement:constants}
\end{equation}
For every $q\ge1$ and every coefficient larger than $c_q$, a strict
violation is obtained with a positive definite input in $M_4$ and
unital completely positive maps on $M_4$ with real Kraus operators.
The nonlinear functions may be chosen as
\begin{equation}
 f_j(x)=1-e^{-s_jx}+\zeta x\quad(j<q),
 \qquad f_q(x)=1-e^{-s_qx},
 \qquad s_j>0,\quad\zeta>0.
 \label{rearrangement:sharp-rearrangement:functions}
\end{equation}
They may alternatively all be chosen as probability mixtures of at
most two exponential deficit kernels, with range in $[0,1]$ and
limit one at infinity, while the input is a positive definite density
matrix.
The coefficients are sharp infima; finite extremizers are not asserted.
\end{theorem}

\begin{lemma}
\label{rearrangement:contraction-addition}
Let $C$ be a real positive definite $2\times2$ matrix, let $u$ be a
real unit vector, and let $t>0$. Put
\[
 r=\max\{d\ge0:C\succeq d\,tuu^*\}.
\]
Fix $0<\rho<1$. There are real matrices $S,Q$, with
$\|S\|<1$ and $Q\succeq0$ of rank at most one, and real unit vectors
$u'$ such that
\begin{equation}
 SCS^*+Q=A:=\diag(\varepsilon,R),
 \qquad Su=\sqrt\rho\,u',
 \label{rearrangement:contraction-addition:identities}
\end{equation}
where the largest coefficient of $A$ relative to
$\rho t u'u'^*$ is $r$.
The parameters can be chosen with $R\to\infty$ and
$\varepsilon\downarrow0$.
The same assertion holds for $C=tuu^*$ with $r=1$.
\end{lemma}

\begin{proof}
Write $C=r t uu^*+vv^*$, where
$v=\alpha u+\beta e$, $e\perp u$, $\|e\|=1$, and $\beta>0$.
For $0<\varepsilon<r\rho t<R$, set
\[
 u'=\begin{pmatrix}\sqrt p\\\sqrt{1-p}\end{pmatrix},
 \qquad
 p=\frac{(r\rho t)^{-1}-R^{-1}}
          {\varepsilon^{-1}-R^{-1}}.
\]
Then $A-r\rho t u'u'^*=ww^*$. Choose the sign of $w$ so that
$a=\langle u',w\rangle>0$ and put
\[
 k=\frac{\alpha\sqrt\rho}{a},
 \qquad Su=\sqrt\rho\,u',
 \qquad Se=\frac{kw-\alpha\sqrt\rho\,u'}{\beta}.
\]
The two displayed images are orthogonal. For fixed
$R>r\rho t+\rho\alpha^2$, as $\varepsilon\downarrow0$ one has
$u'\to e_2$ and $w\to\sqrt{R-r\rho t}\,e_2$.
Hence $|k|<1$ and $\|Se\|<1$ for sufficiently small $\varepsilon$.
Thus $\|S\|<1$. Since $Sv=kw$, the choice
$Q=(1-k^2)ww^*$ proves
\eqref{rearrangement:contraction-addition:identities}.
The bounds allow arbitrarily large $R$ and then arbitrarily small
$\varepsilon$. For $C=tuu^*$, take
$S=\sqrt\rho\,u'u^*$ and $Q=A-\rho t u'u'^*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rearrangement:sharp-rearrangement}]
The lower bound is Theorem~\ref{order:word}. When $q=0$, the two
arrangements agree, so $b_0=1$. Fix $q\ge1$ and a tolerance
$\epsilon>0$.

First fix $0<\rho<1$ and define
\[
 d_0(\rho)=1,\qquad
 d_j(\rho)=\eta(\rho d_{j-1}(\rho)).
\]
Continuity gives
\begin{equation}
 d_q(\rho)/\rho^q\longrightarrow c_q
 \qquad(\rho\uparrow1).
 \label{rearrangement:sharp-rearrangement:rho-limit}
\end{equation}
Choose $\rho$ so that this quotient is smaller than
$c_q+\epsilon/3$.

We first construct a finite sequence using positive affine operations.
Start with $u_0=e_1$, $C_0=u_0u_0^*$, and $t_0=r_0=1$.
At stage $j$, use Lemma~\ref{rearrangement:contraction-addition} and a kernel
$k_j(x)=1-e^{-s_jx}$ to form
\[
 A_j=S_jC_{j-1}S_j^*+Q_j,\qquad
 C_j=k_j(A_j),\qquad t_j=k_j(t_{j-1}),
 \qquad S_ju_{j-1}=\sqrt\rho\,u_j.
\]
Let $r_j$ be the largest coefficient in
$C_j\succeq r_jt_ju_ju_j^*$.
Lemma~\ref{order:rank-one-sharpness}, with the argument scale
$s_j$, makes $r_j$ approach
\[
 \frac{\rho r_{j-1}s_jt_{j-1}}
 {(1+\rho r_{j-1}s_jt_{j-1})(1-e^{-s_jt_{j-1}})}.
\]
The time $s_j$ may be chosen freely. Consequently, for any fixed
$\delta>0$, finite endpoint choices give
\begin{equation}
 \eta(\rho r_{j-1})\le r_j
 \le\eta(\rho r_{j-1})+\delta.
 \label{rearrangement:sharp-rearrangement:stage-error}
\end{equation}
The lower inequality follows from Theorem~\ref{order:relative-order}.
The function $\eta$ is nondecreasing and concave and equals $c$ on
$[0,1/2]$, so it is $1$-Lipschitz. Thus
$0\le r_j-d_j(\rho)\le j\delta$.
Choose $\delta<\epsilon\rho^q/(3q)$. The finite affine construction
then satisfies
\begin{equation}
 r_q/\rho^q<c_q+2\epsilon/3.
 \label{rearrangement:sharp-rearrangement:affine-bound}
\end{equation}
Its times, matrices $S_j,Q_j$, and vectors are now fixed.

For $\zeta>0$, set $f_j^\zeta=k_j+\zeta x$ for $j<q$ and
$f_q^\zeta=k_q$. Let $F_j^\zeta$ compose the first $j$ functions,
with $F_0^\zeta(x)=x$, and write $F^\zeta=F_q^\zeta$.
Define
\[
 C_0^\zeta=C_0,\qquad
 C_j^\zeta=f_j^\zeta(S_jC_{j-1}^\zeta S_j^*+Q_j).
\]
Continuous functional calculus gives
$C_q^\zeta\to C_q$ and $F^\zeta(1)\to t_q$.
For the fixed vector $v=C_q^{-1}u_q$, choose $\zeta>0$ small enough
that
\begin{equation}
 \frac{\langle v,C_q^\zeta v\rangle}
 {\rho^qF^\zeta(1)|\langle u_q,v\rangle|^2}
 <c_q+\epsilon.
 \label{rearrangement:sharp-rearrangement:drift-bound}
\end{equation}
For $q=1$, no drift is needed and
\eqref{rearrangement:sharp-rearrangement:affine-bound} already gives this bound.

Choose $M>0$ and put $H_j=F_{j-1}^\zeta(M)$.
All preceding functions have drift $\zeta$, so
$H_j\ge\zeta^{j-1}M$.
Since $D_j:=I_2-S_jS_j^*\succ0$, a sufficiently large finite $M$
ensures
\begin{equation}
 V_j:=Q_j/H_j\preceq D_j\qquad(1\le j\le q).
 \label{rearrangement:sharp-rearrangement:aux-size}
\end{equation}
For example, take $M$ larger than
$\max_j\zeta^{-(j-1)}\|D_j^{-1/2}Q_jD_j^{-1/2}\|$.

Relative to $\mathbb C^4=\mathbb C^2\oplus\mathbb C\oplus\mathbb C$,
let $X_{00}$ denote the upper $2\times2$ corner and define
\begin{equation}
 \Phi_j(X)=\diag\!\left(
 S_jX_{00}S_j^*+X_{33}V_j+X_{44}(D_j-V_j),
 X_{33},X_{44}\right).
 \label{rearrangement:sharp-rearrangement:ucp}
\end{equation}
Each term is a corner compression or a positive scalar functional
followed by preparation of a positive matrix, so the map is completely
positive. Equation~\eqref{rearrangement:sharp-rearrangement:aux-size} and
$S_jS_j^*+V_j+(D_j-V_j)=I_2$ show that it is unital.
All matrices are real, so real Kraus operators may be used.

Start at $X_M=\diag(1,0,M,0)$ and apply
$\Phi_1,f_1^\zeta,\ldots,\Phi_q,f_q^\zeta$.
The third coordinate is retained by every map, and the fourth stays
zero. Before $\Phi_j$, the third coordinate is $H_j$, so its
contribution to the upper corner is $H_jV_j=Q_j$.
The word therefore has value
\begin{equation}
 W(X_M)=\diag(C_q^\zeta,F^\zeta(M),0).
 \label{rearrangement:sharp-rearrangement:word-value}
\end{equation}

Put $\Psi=\Phi_q\circ\cdots\circ\Phi_1$.
The upper corner of $F^\zeta(X_M)$ is
$F^\zeta(1)u_0u_0^*$, and every additional contribution in
\eqref{rearrangement:sharp-rearrangement:ucp} is positive.
Since $S_ju_{j-1}=\sqrt\rho\,u_j$, the upper corner $B_q$ of
$\Psi(F^\zeta(X_M))$ satisfies
\begin{equation}
 B_q\succeq\rho^qF^\zeta(1)u_qu_q^*.
 \label{rearrangement:sharp-rearrangement:denominator}
\end{equation}
Extend $v$ by zero on the scalar coordinates. The larger denominator
in \eqref{rearrangement:sharp-rearrangement:denominator} gives
\[
 \frac{\langle v,W(X_M)v\rangle}
 {\langle v,\Psi(F^\zeta(X_M))v\rangle}
 \le
 \frac{\langle v,C_q^\zeta v\rangle}
 {\rho^qF^\zeta(1)|\langle u_q,v\rangle|^2}
 <c_q+\epsilon.
\]
This disproves every coefficient larger than $c_q$.
The construction first fixes $\rho$ and finite endpoints, then a small
positive drift, and finally a large finite scalar $M$.
The strict violation persists after replacing $X_M$ by
$X_M+\theta I_4$ for sufficiently small $\theta>0$.
Unitality and positivity of the functions on $(0,\infty)$ make every
intermediate matrix positive definite.

To obtain bounded functions, fix the finite strict witness and replace
each intermediate drift by
\[
 \zeta x\quad\longmapsto\quad
 \zeta R(1-e^{-x/R}).
\]
The resulting functions converge locally uniformly to those in
\eqref{rearrangement:sharp-rearrangement:functions}. Continuity of each finite
word and its scalar composite preserves the strict violation for all
sufficiently large finite $R$. Every new function is a positive sum of
at most two exponential deficit kernels.

They can also be normalized to limit one. Write these bounded functions
as $h_j$, let $X$ be the positive definite strict witness, put
$a_0=\Tr X$ and $a_j=h_j(\infty)>0$, and set
\[
 \widetilde h_j(x)=a_j^{-1}h_j(a_{j-1}x).
\]
Linearity of the maps gives
$W_{\widetilde h}(X/a_0)=a_q^{-1}W_h(X)$, while their scalar
composites satisfy
$F_{\widetilde h}(X/a_0)=a_q^{-1}F_h(X)$.
The comparison quotient is unchanged, the new input has trace one,
and each $\widetilde h_j$ is a probability mixture of at most two
exponential deficit kernels.
\end{proof}

\begin{corollary}[Generalized Stieltjes derivatives and perspectives]
\label{rearrangement:sharp-rearrangement:hierarchy}
For the class $\mathcal T_{1,1-R}$, $R>0$, the sharp rearrangement
coefficient after $q$ functional-calculus stages following the first
map is
\[
 b_{q,R}=\eta_R^{\circ q}(1),
 \qquad
 \inf_qb_{q,R}=\sigma_R.
\]
Consecutive stages may be combined whenever their composition belongs
to the same class. The coefficients in the perspective comparison
of Theorem~\ref{order:perspective-word}, and its version for
$\mathcal T_{1,1-R}$, are also sharp.
\end{corollary}

\begin{proof}
For $R>1$, replace the kernels $k_j$ in the proof by
$1-(1+s_jx)^{-R}$. The class contains these functions and their
positive linear perturbations. The rank-one endpoint formula gives
$\eta_R$, and Lemma~\ref{rearrangement:contraction-addition} does not depend
on the function. The transition is concave and equals $c$ below
$\sigma_R$, so the same finite error control applies.
The established prefix argument gives the matching lower bound.
For $0<R\le1$, operator monotonicity and operator concavity give
coefficient one, and equality with identity maps proves sharpness.
For perspectives, choose the initial base $I_4$. The unital maps
retain that base, so the perspective construction contains the
ordinary sharpness examples.
\end{proof}

\begin{remark}
\label{rearrangement:sharp-rearrangement:scope}
The construction permits functions to vary by stage. Its bounded
version uses positive mixtures of two kernels.
Theorem~\ref{rearrangement:bounded-word} and
Corollary~\ref{rearrangement:bounded-word:exponentials} determine stronger
coefficients for the specified scalar class and for pure exponential
kernels at every stage. Boundedness by itself does not improve
\eqref{rearrangement:sharp-rearrangement:constants}.
The trace-preserving restriction is treated in
Corollary~\ref{rearrangement:sharp-rearrangement:bistochastic}.
\end{remark}

\begin{theorem}[Cones generated by endpoint kernels]
\label{rearrangement:endpoint-library}
Let $\mathcal E$ be a nonempty family of continuous nonnegative
functions on $[0,\infty)$ satisfying, for each $f\in\mathcal E$,
\[
 f(0)=0,\qquad f'(0+)=s_f>0,\qquad
 \lim_{x\to\infty}f(x)=L_f>0,
 \qquad f(x)\ge\frac{s_fL_fx}{L_f+s_fx}.
\]
Let $\mathcal L$ be the cone generated by $1$, $x$, and all functions
$f(ax)$, $f\in\mathcal E$, $a>0$, under positive finite sums and
locally uniform limits. Put
\begin{align}
 \tau(c)&=\inf_{f\in\mathcal E}\inf_{t>0}
 \frac{cs_fL_ft}{(L_f+cs_ft)f(t)},\qquad \tau(0)=0,
 \label{rearrangement:endpoint-library:transition}\\
 \sigma&=\max\left\{0,
 \inf_{f\in\mathcal E}\inf_{t>0}
 \left(\frac{L_f}{f(t)}-\frac{L_f}{s_ft}\right)\right\}.
 \label{rearrangement:endpoint-library:uniform}
\end{align}
The sharp coefficient after $n$ functional-calculus stages selected
from $\mathcal L$ is $\tau^{\circ n}(1)$ for arbitrary common positive
maps acting on an ordered pair. It is also the sharp coefficient for
whole-word rearrangement with positive subunital maps, counting stages
after the first map. The optimal coefficient uniform in depth is
$\sigma$ in both problems.

For rearrangement, unital completely positive maps on $M_4$ suffice
for sharpness. No scalar monotonicity or concavity of the generators
is assumed. Consecutive stages may be combined whenever their scalar
composition belongs to $\mathcal L$.
\end{theorem}

\begin{proof}
Theorem~\ref{order:endpoint} gives the sharp transition for each
generator. Argument scaling leaves it unchanged. Positive sums
preserve the infimum in \eqref{rearrangement:endpoint-library:transition},
and the affine terms preserve it because
$\tau(c)\le\min\{c,1\}$. Locally uniform convergence passes the
inequality through continuous functional calculus on bounded
operators. Since every generator belongs to $\mathcal L$, the
common transition is precisely $\tau$.
The order--Jensen equivalence proves the rearrangement lower bound.

For sharpness, at each stage select a generator and an argument
scale whose rank-one endpoint ratio is within the prescribed error
of $\tau(\rho r)$. Lemma~\ref{rearrangement:contraction-addition} applies
independently of that function. Its positive linear perturbation
belongs to $\mathcal L$, so the scalar-coordinate construction in
Theorem~\ref{rearrangement:sharp-rearrangement} gives the matching
rearrangement coefficient. The transition is nondecreasing and
concave and satisfies $0\le\tau(c)\le c$, hence is $1$-Lipschitz.
The same finite error estimates therefore apply to the joint
infimum, whether or not a minimizing generator exists.
The original rank-one congruence argument proves sharpness for
ordered-pair propagation.

For $0<c\le1$, the endpoint theorem gives
$\tau(c)=c$ if and only if every generator satisfies
\begin{equation}
 f(t)\le\frac{s_fL_ft}{L_f+cs_ft}\qquad(t>0).
 \label{rearrangement:endpoint-library:scalar-condition}
\end{equation}
These common fixed coefficients are precisely $0<c\le\sigma$.
The decreasing transition iterates converge to their largest
fixed point, or to zero when there is no positive fixed point.
This proves \eqref{rearrangement:endpoint-library:uniform} and both
depth-uniform optimality assertions.
\end{proof}

For the Bernstein class the generating family consists of
$1-e^{-x}$. For $\mathcal T_{1,1-R}$ with $R\ge1$, it consists of
$1-(1+x)^{-R}$. Their positive integral representations show that
the locally closed cones above are the full respective classes.
Theorem~\ref{rearrangement:endpoint-library} gives a necessary and sufficient
scalar condition for a positive coefficient to survive every
rearrangement formed from either class, or from any union of
endpoint generating families satisfying its hypotheses.

\begin{corollary}[Trace-preserving sharpness]
\label{rearrangement:sharp-rearrangement:bistochastic}
The sharp coefficient in Theorem~\ref{rearrangement:sharp-rearrangement}
remains $c_q$ if every map is required to be unital, trace preserving,
and completely positive. Dimension $2q+3$ suffices for a strict
violation of every larger coefficient. Each map may be chosen as
a real orthogonal conjugation followed by the fixed pinching onto
one two-dimensional block and the remaining scalar coordinates.
For the Bernstein class, the input may simultaneously be a positive
definite density matrix and every function a probability mixture of
at most two exponential deficit kernels with limit one at infinity.
The conclusion about sharp coefficients and the stated maps also
holds for the generalized Stieltjes derivative classes and the
cones of endpoint kernels of
Theorem~\ref{rearrangement:endpoint-library}.
\end{corollary}

\begin{proof}
Keep the finite affine construction and the small drift $\zeta$
from the proof of Theorem~\ref{rearrangement:sharp-rearrangement}.
Write
\[
 A_j^\zeta=S_jC_{j-1}^\zeta S_j^*+Q_j,\qquad
 D_j=I_2-S_jS_j^*,
\]
and put
\[
 B_j=\|D_j^{-1/2}Q_jD_j^{-1/2}\|,\qquad
 K_j=\max\{0,\Tr A_j^\zeta-\Tr C_{j-1}^\zeta\}.
\]
Choose thresholds backward by
\[
 L_q=\max\{1,B_q\},\qquad
 L_j=\max\{1,B_j,K_j+3L_{j+1}/\zeta\}\quad(j<q).
\]
Start in dimension $2q+3$ with main block $C_0$, a scalar
$M\ge L_1$, and $2q$ zero coordinates.

At stage $j$, take two zero coordinates not previously used.
They remain zero because every preceding function vanishes at zero.
The active block is
\[
 \diag(C_{j-1}^\zeta,H_j,0,0),\qquad H_j\ge L_j.
\]
Write $Q_j=w_jw_j^*$. The real $2\times5$ matrix
\[
 T_j=\left[S_j\ \ \frac{w_j}{\sqrt{H_j}}\ \
             (D_j-Q_j/H_j)^{1/2}\right]
\]
has orthonormal rows, so it extends to a real orthogonal matrix.
Conjugation gives upper corner $A_j^\zeta$.
The remaining $3\times3$ principal block is positive, with trace
\[
 H_j+\Tr C_{j-1}^\zeta-\Tr A_j^\zeta.
\]
Rotate within those three coordinates to place its largest
eigenvalue $\widetilde H_j$ in the retained scalar coordinate,
and then pinch onto the main block and all scalar coordinates.
The resulting map is unital, trace preserving, and completely
positive. Moreover,
\[
 \widetilde H_j\ge(H_j-K_j)/3.
\]
For $j<q$, the drift gives
$H_{j+1}=f_j^\zeta(\widetilde H_j)
 \ge\zeta\widetilde H_j\ge L_{j+1}$.
The two other active scalar coordinates are retained but never
used again. Previously used coordinates lie outside the next
active block.

The upper main corner of the image of
$u_{j-1}u_{j-1}^*$ is
$S_ju_{j-1}u_{j-1}^*S_j^*=\rho u_ju_j^*$.
All remaining pinched blocks are positive. Hence the rearranged
expression still dominates the embedded rank-one operator
$\rho^qF^\zeta(1)u_qu_q^*$, while the nonlinear word retains main
block $C_q^\zeta$.
The quotient estimate from
\eqref{rearrangement:sharp-rearrangement:drift-bound} proves sharpness.
Positive definite inputs follow by the same small scalar
perturbation. For the Bernstein class, the bounded approximation and
normalization at the end of the proof of
Theorem~\ref{rearrangement:sharp-rearrangement} apply to this fixed finite
witness and leave its maps unchanged.
The construction uses only the positive drift and
the fixed affine main sequence, so it applies to the other stated
function classes as well.
\end{proof}

\subsection{The largest lower function for prescribed bounded calculi}
\label{rearrangement:subsec:bounded-words}

The sharp transition for arbitrary ordered pairs need not determine the
sharp coefficient of a word evaluated at a common input. The next theorem
characterizes all lower functions for a class of prescribed words.
It includes exponential deficits, powers of resolvents and clipping.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{bounded-operator-word.pdf}
\caption{The optimal lower function keeps the scalar composite through
all intermediate maps. For clipping, every scalar iterate is
$F(x)=\min(x,1)$, and the largest lower function is $x/(1+x)$.
Its sharp ratio to $F$ is $1/2$. Iterating the arbitrary-pair transition
$c\mapsto c/(1+c)$ would retain only $1/(q+1)$.
Theorem~\ref{rearrangement:bounded-word} proves the stronger full-function
comparison and its necessity.}
\label{fig:rearrangement:bounded-word}
\end{figure}

\begin{theorem}
\label{rearrangement:bounded-word}
For $1\le j\le q$, let $f_j:[0,\infty)\to[0,\infty)$ be bounded,
continuous and nondecreasing, where $q\ge1$. Suppose
\[
 f_j(0)=0,\qquad s_j=f_j'(0+)\in(0,\infty),\qquad
 L_{f_j}=\lim_{t\to\infty}f_j(t)\in(0,\infty),
\]
and the function
\begin{equation}
 b_{f_j}(t)=\frac1{f_j(t)}-\frac1{s_jt},\qquad t>0,
 \label{rearrangement:bounded-word:scalar-condition}
\end{equation}
is nonnegative and nondecreasing. Put
\[
 F=f_q\circ\cdots\circ f_1,\qquad
 a=F'(0+)=\prod_{j=1}^q s_j,\qquad L=F(\infty),\qquad
 G_F(t)=\frac{aLt}{L+at}.
\]
Given positive subunital maps $\Phi_j$ between compatible unital
C*-algebras, define
\[
 Y_0=X,\qquad Y_j=f_j(\Phi_j(Y_{j-1})),\qquad
 W(X)=Y_q,\qquad \Psi=\Phi_q\circ\cdots\circ\Phi_1.
\]
For every continuous nonnegative $h$ with $h(0)=0$,
\begin{equation}
 \begin{split}
 &W(X)\succeq\Psi(h(X))
   \quad\text{for all such maps and bounded }X\succeq0\\
 &\hspace{35mm}\Longleftrightarrow\quad
 h(t)\le G_F(t)\quad(t\ge0).
 \end{split}
 \label{rearrangement:bounded-word:criterion}
\end{equation}
The same equivalence holds when the universal tests on the first line
are restricted to unital trace-preserving completely positive maps on
$M_4$. Real matrices suffice.

Consequently the largest coefficient for this prescribed list is
\begin{equation}
 \gamma_F=\inf_{t>0}\frac{aLt}{(L+at)F(t)},
 \qquad
 W(X)\succeq\gamma_F\Psi(F(X)).
 \label{rearrangement:bounded-word:coefficient}
\end{equation}
Every such list has $\gamma_F\ge1/2$, and $1/2$ is optimal uniformly
over the scalar class and over all lengths.
\end{theorem}

\begin{proof}
For a function $f$ in the statement and $K>0$, define
\[
 g_{f,K}(t)=\frac{t}{s_f^{-1}+b_f(K)t},\qquad
 g_{f,\infty}(t)=\frac{s_fL_ft}{L_f+s_ft}.
\]
These functions are operator monotone and operator concave on the full
half-line; if $b_f(K)=0$, the first is linear. The scalar condition gives
\begin{equation}
 g_{f,K}\le f\text{ on }[0,K],\qquad
 g_{f,K}'(0+)=s_f,\qquad g_{f,K}(K)=f(K).
 \label{rearrangement:bounded-word:minorant}
\end{equation}
Also $g_{f,\infty}\le f$, since $b_f(t)\uparrow1/L_f$.
The scalar hypotheses pass to composition because
\begin{equation}
 b_{f\circ g}(t)=b_f(g(t))+s_f^{-1}b_g(t).
 \label{rearrangement:bounded-word:composition}
\end{equation}
In particular, $F\ge G_F$.

Write $F_j=f_j\circ\cdots\circ f_1$, $a_j=F_j'(0+)$,
$L_j=F_j(\infty)$, $G_j(t)=a_jL_jt/(L_j+a_jt)$ and
$\Psi_j=\Phi_j\circ\cdots\circ\Phi_1$. We prove
\[
 0\preceq Y_j\preceq L_jI,
 \qquad Y_j\succeq\Psi_j(G_j(X)).
\]
For $j=1$, the range bound and subunital Jensen for
$g_{f_1,\infty}$ give both assertions. If they hold at $j-1$, then
$\Phi_jY_{j-1}\preceq L_{j-1}I$, and scalar monotonicity gives
$Y_j\preceq f_j(L_{j-1})I=L_jI$. Put
$g_j=g_{f_j,L_{j-1}}$. Functional calculus on this interval, followed
by operator monotonicity and subunital Jensen, gives
\[
 \begin{aligned}
 Y_j
 &\succeq g_j(\Phi_jY_{j-1})\\
 &\succeq g_j(\Psi_j(G_{j-1}(X)))\\
 &\succeq\Psi_j(g_j(G_{j-1}(X))).
 \end{aligned}
\]
For $t>0$,
\[
 \begin{aligned}
 \frac1{g_j(G_{j-1}(t))}
 &=\frac1{s_jG_{j-1}(t)}+b_{f_j}(L_{j-1})\\
 &=\frac1{a_jt}+\frac1{s_jL_{j-1}}
    +\frac1{f_j(L_{j-1})}-\frac1{s_jL_{j-1}}\\
 &=\frac1{a_jt}+\frac1{L_j}.
 \end{aligned}
\]
Thus $g_j\circ G_{j-1}=G_j$, which proves sufficiency in
\eqref{rearrangement:bounded-word:criterion}.

For necessity, take every map after the first to be the identity.
The inequality becomes $F(\Phi X)\succeq\Phi(h(X))$.
Lemma~\ref{kernels:jensen:equivalence} and
Proposition~\ref{kernels:exp:boundedf}, applied to $F$, give $h\le G_F$.
The latter proposition applies because $F$ has the stated slope and
limit, and \eqref{rearrangement:bounded-word:composition} gives $F\ge G_F$.

We verify the stronger restriction in the statement directly.
If $h(b)>G_F(b)$, the endpoint proof in
Proposition~\ref{kernels:exp:boundedf} gives real $2\times2$ matrices
$A\succeq B\succeq0$ for which $F(A)\not\succeq h(B)$.
For $\lambda<1$ sufficiently close to one,
$F(\lambda A)\not\succeq\lambda h(B)$. Set
\[
 C_\lambda=\frac{\lambda}{1-\lambda}(A-B),\qquad
 X=\operatorname{diag}(B,C_\lambda),\qquad
 U_\lambda=
 \begin{pmatrix}
 \sqrt\lambda I_2&\sqrt{1-\lambda}I_2\\
 -\sqrt{1-\lambda}I_2&\sqrt\lambda I_2
 \end{pmatrix}.
\]
Let $\Phi$ be conjugation by $U_\lambda$, followed by pinching onto
the two diagonal $2\times2$ blocks. This map is unital,
trace-preserving and completely positive, and
\[
 [\Phi(X)]_{11}=\lambda A,\qquad
 [\Phi(h(X))]_{11}
 =\lambda h(B)+(1-\lambda)h(C_\lambda)
 \succeq\lambda h(B).
\]
It violates the proposed comparison. Taking all later maps to be
identities proves necessity under the restricted tests as well.
Strict coefficient violations persist under a sufficiently small
positive definite perturbation of $X$.

Finally \eqref{rearrangement:bounded-word:composition} gives
$F(t)\le at$, while monotonicity gives $F(t)\le L$. Hence
\[
 G_F(t)\ge\tfrac12\min\{at,L\}\ge\tfrac12F(t).
\]
The clipping example below attains the coefficient $1/2$.
\end{proof}

\begin{corollary}[Pure exponential kernels]
\label{rearrangement:bounded-word:exponentials}
For every prescribed list $f_j(t)=A_j(1-e^{-s_jt})$ with
$A_j,s_j>0$, the largest lower function is $G_F$ from
Theorem~\ref{rearrangement:bounded-word}, and its sharp coefficient is
$\gamma_F$ from \eqref{rearrangement:bounded-word:coefficient}.
In particular,
\[
 W(X)\succeq\kappa_0\Psi(F(X)).
\]
For every fixed number $q\ge1$ of uses, $\kappa_0$ is the largest
coefficient uniform over all positive argument scales, already when
every amplitude is one and all maps are bistochastic completely
positive maps on $M_4$.
\end{corollary}

\begin{proof}
For the unscaled exponential kernel,
\[
 \frac{d}{dt}\left(\frac1{1-e^{-t}}-\frac1t\right)
 =\frac1{t^2}-\frac1{4\sinh^2(t/2)}\ge0,
\]
and the difference is nonnegative because $1-e^{-t}\le t$.
Argument and amplitude scaling preserve the hypotheses.
The scalar composite $F$ is Bernstein, so
Theorem~\ref{kernels:exp:bernstein} and the endpoint characterization
give $G_F\ge\kappa_0F$.

For sharpness at a prescribed $q$, take $f_1(t)=1-e^{-t}$ and
$f_j(t)=1-e^{-\varepsilon t}$ for $j\ge2$. Uniformly for
$t\in[0,\infty]$,
\[
 \varepsilon^{1-q}F(t)\longrightarrow1-e^{-t},\qquad
 a=\varepsilon^{q-1},\qquad
 \varepsilon^{1-q}L\longrightarrow1.
\]
Evaluate $G_F/F$ at a minimizer in the definition of $\kappa_0$,
and apply the sharpness part of Theorem~\ref{rearrangement:bounded-word}.
\end{proof}

\begin{remark}
For the fixed function $f(t)=1-e^{-t}$ used $q$ times, the sharp
coefficient is $\gamma_{f^{\circ q}}$, which retains the prescribed
scalar composite. At $q=2$,
\[
 \gamma_{f\circ f}\ge\kappa_0>
 \eta(\kappa_0)=\eta^{\circ2}(1).
\]
Thus the arbitrary-pair transition recurrence is already strictly
smaller than the sharp shared-input coefficient for this single function.

The same lower-function criterion applies to every prescribed list
$A_j[1-(1+s_jt)^{-R_j}]$ with $R_j\ge1$. For the unscaled kernel,
the inequality $b_f'(t)\ge0$, after $1+t=e^{2u}$, is equivalent to
$\sinh(R_ju)\ge R_j\sinh u$. Its scalar composite is also Bernstein,
so the coefficient $\kappa_0$ remains valid.
\end{remark}

\begin{corollary}[Clipping]
\label{rearrangement:bounded-word:clipping}
For every prescribed list $f_j(t)=\min(s_jt,L_j)$ with $s_j,L_j>0$,
the sharp coefficient in the shared-input word comparison is $1/2$,
independently of the number of uses. It is sharp for bistochastic
completely positive maps on $M_4$.

For the singleton $f(t)=\min(t,1)$, the arbitrary-pair transition
and its iterates are
\[
 \tau_f(c)=\frac{c}{1+c},\qquad
 \tau_f^{\circ q}(1)=\frac1{q+1}.
\]
Consequently the sharp arbitrary-pair recurrence does not extend to
arbitrary families as a sharp shared-input word recurrence.
\end{corollary}

\begin{proof}
For $f(t)=\min(t,1)$, the function in
\eqref{rearrangement:bounded-word:scalar-condition} is zero on $(0,1]$
and $1-1/t$ on $[1,\infty)$. Scaling preserves the hypotheses,
and every scalar composite of clippings is another clipping,
$F(t)=\min(at,L)$. Therefore
\[
 \inf_{t>0}\frac{aLt}{(L+at)\min(at,L)}=\frac12.
\]
The endpoint transition formula gives
$\tau_f(c)=c/(1+c)$, whose iterates have the displayed form.
\end{proof}

\begin{remark}[Only the visited spectral intervals are required]
\label{rearrangement:bounded-word:local}
For a prescribed list, Theorem~\ref{rearrangement:bounded-word}'s
lower-function equivalence needs weaker local assumptions.
It suffices that $f_1$ have slope $s_1>0$, positive finite limit
$L_1$, range in $[0,L_1]$, and the harmonic lower bound
$s_1L_1t/(L_1+s_1t)$. Recursively, with $K=L_{j-1}$, suppose
\[
 s_j=f_j'(0+)>0,\quad L_j=f_j(K)>0,\quad
 0\le f_j(t)\le L_j\quad(0\le t\le K),
\]
and
\[
 b_j=\frac1{L_j}-\frac1{s_jK}\ge0,\qquad
 f_j(t)\ge\frac{t}{s_j^{-1}+b_jt}\quad(0\le t\le K).
\]
For $j\ge2$, no condition outside $[0,K]$, other than continuity
and nonnegativity, is used. The rational-minorant induction proves
\eqref{rearrangement:bounded-word:criterion} and
\eqref{rearrangement:bounded-word:coefficient} under these assumptions.
The coefficient $1/2$ additionally uses $F(t)\le at$ and is not
asserted from these local conditions alone.
\end{remark}

\subsection{Perspectives and arbitrary positive maps}
\label{order:subsec:perspectives}

For a positive invertible base $B$, the operator perspective of $f$ is
\begin{equation}
 P_f(A,B)=B^{1/2}
        f(B^{-1/2}AB^{-1/2})B^{1/2}.
 \label{order:perspective:def}
\end{equation}
A support formulation includes singular bases. For a bounded positive
$B$ on a Hilbert space, put
$\mathcal S_B=\overline{\operatorname{ran}B^{1/2}}$.
If $0\preceq A\preceq KB$ for a finite $K$, there is a unique bounded
positive operator $X$ on $\mathcal S_B$ such that
\[
 A=B^{1/2}XB^{1/2}.
\]
Define $P_f(A,B)=B^{1/2}f(X)B^{1/2}$, with the functional calculus
taken on $\mathcal S_B$. In particular $P_f(0,0)=0$.
The next lemma justifies this definition and the normalization used
in the proof.

\begin{lemma}[Positive maps normalized on the support]
\label{order:support-normalization}
Let $B\succeq0$ be bounded on $\mathcal H$, let
$\Phi:\mathcal B(\mathcal H)\to\mathcal B(\mathcal K)$ be a positive
linear map, and set $B'=\Phi(B)$. If $B'\ne0$, there is a unique
unital positive map
\[
 \Phi_B:\mathcal B(\mathcal S_B)\to\mathcal B(\mathcal S_{B'})
\]
such that
\begin{equation}
 \Phi(B^{1/2}YB^{1/2})
 =(B')^{1/2}\Phi_B(Y)(B')^{1/2}
 \quad\text{for every }Y\in\mathcal B(\mathcal S_B).
 \label{order:support-normalization:identity}
\end{equation}
Normalized maps compose according to
\begin{equation}
 (\Phi_2\circ\Phi_1)_B
 =(\Phi_2)_{\Phi_1(B)}\circ(\Phi_1)_B
 \label{order:support-normalization:composition}
\end{equation}
whenever the resulting base is nonzero.
Neither normality nor complete positivity of the maps is required.
\end{lemma}

\begin{proof}
First suppose $0\preceq A\preceq KB$. On
$\operatorname{ran}B^{1/2}$ define the sesquilinear form
\[
 q(B^{1/2}u,B^{1/2}v)=\langle Au,v\rangle.
\]
Domination makes it well defined, and Cauchy--Schwarz for the positive
form of $A$ gives
\[
 |\langle Au,v\rangle|
 \le K\|B^{1/2}u\|\,\|B^{1/2}v\|.
\]
Thus $q$ extends to a bounded positive form on $\mathcal S_B$.
Its representing operator $X$ is unique, satisfies
$0\preceq X\preceq K I_{\mathcal S_B}$, and obeys
$A=B^{1/2}XB^{1/2}$.
If a selfadjoint $D$ satisfies $-KB\preceq D\preceq KB$,
apply this construction to $D+KB$ and then subtract $K I_{\mathcal S_B}$.

For selfadjoint $Y\in\mathcal B(\mathcal S_B)$, positivity yields
\[
 -\|Y\|B'
 \preceq\Phi(B^{1/2}YB^{1/2})
 \preceq\|Y\|B'.
\]
The preceding construction gives a unique selfadjoint
$\Phi_B(Y)$ in \eqref{order:support-normalization:identity}.
Uniqueness makes this assignment real linear on selfadjoint
operators; its complex linear extension is positive.
For $Y=I_{\mathcal S_B}$, the representing density of $B'$ is
$I_{\mathcal S_{B'}}$, so the map is unital.
Apply two original maps successively in
\eqref{order:support-normalization:identity}. Uniqueness of the
final relative density proves
\eqref{order:support-normalization:composition}.
\end{proof}

\begin{theorem}[Interleaved perspectives]
\label{order:perspective-word}
Let $A_0,B_0$ be bounded positive operators on an arbitrary Hilbert
space and assume $A_0\preceq KB_0$ for some finite $K$.
Build a finite word on the pair $(A,B)$ from either of the operations
\[
 (A,B)\longmapsto(\Phi(A),\Phi(B)),
 \qquad
 (A,B)\longmapsto(P_f(A,B),B),
\]
where each $\Phi$ is a positive linear map between the full bounded
operator algebras of the corresponding Hilbert spaces and each $f$
is Bernstein. Let $\Psi$ compose the original maps and let $F$
compose the scalar functions, both in their order of occurrence.
Combine consecutive nonlinear functions, and let $q$ count their
blocks after the first map. Then
\begin{equation}
 A_{\rm out}\succeq
 c_q\,\Psi\bigl(P_F(A_0,B_0)\bigr)
 \succeq\tfrac12\,\Psi\bigl(P_F(A_0,B_0)\bigr).
 \label{order:perspective-word:bound}
\end{equation}
This statement also holds for positive maps between arbitrary unital
C*-algebras when all propagated bases are invertible.
\end{theorem}

\begin{proof}
The base is changed only by a map, so its final value is $\Psi(B_0)$.
Relative boundedness persists: a positive map preserves
$A\preceq KB$, while
\[
 P_f(A,B)=B^{1/2}f(X)B^{1/2}
 \preceq \|f(X)\|B.
\]
If a propagated base becomes zero, its numerator is also zero,
and all subsequent pairs remain zero. The conclusion then holds.

On nonzero supports, normalize every map by
Lemma~\ref{order:support-normalization}.
A map step becomes the unital positive map $\Phi_B$ on relative
densities, while a perspective step becomes $X\mapsto f(X)$.
The composition identity in that lemma shows that the composition
of all normalized maps is the normalization $\Psi_{B_0}$ of the
original composite map. Apply Theorem~\ref{order:word} to the
normalized word, starting from the relative density $X_0$.
Congruence by $\Psi(B_0)^{1/2}$ gives
\eqref{order:perspective-word:bound}.

For invertible bases in a C*-algebra, the normalized map is directly
\[
 \Phi_B(Y)=
 (\Phi B)^{-1/2}\Phi(B^{1/2}YB^{1/2})(\Phi B)^{-1/2}.
\]
It is unital positive, and adjacent factors cancel under composition.
The same proof therefore applies in that setting.
\end{proof}

The support construction keeps the perspective on the closed support
of its current base and permits continuous spectrum at zero.
A lower bound $B\succeq\varepsilon I$ is unnecessary under the
relative boundedness assumption.
For the class $\mathcal T_{1,1-R}$, replace $c_q$ in
\eqref{order:perspective-word:bound} by the corresponding iterate
of $\eta_R$, counting individual nonlinear stages when needed;
the depth-independent coefficient becomes $\sigma_R$.

\section[Exponential moment inequalities]{Exponential moment inequalities for positive maps}
\label{sec:bernstein-moments}

\begin{corollary}\label{kernels:exp:unrestrictedmap}
Let $\Phi$ be a unital positive linear map between unital C*-algebras, and let $X>0$ satisfy $\Phi(X^2)=I$. Then
\begin{equation}
 \exp(2\Phi(\log X))
 \preceq(1-\kappa_0)I+\kappa_0(\Phi X)^2
 \preceq\frac{I+3(\Phi X)^2}{4}.
 \label{kernels:exp:unrestrictedmapineq}
\end{equation}
No upper spectral bound on $X$ is required. Corollary~\ref{momentlimit} proves sharpness even under this second-moment constraint.
\end{corollary}

\begin{proof}
Put $H=\Phi X$. Kadison's inequality gives $0<H\preceq I$, while logarithmic Jensen gives
$-2\Phi(\log X)\succeq-2\log H\succeq0$. Apply Theorem~\ref{kernels:exp:order} with these two operators. Both standard positive-map inequalities can be applied on the commutative algebra generated by $X$, where a positive map is completely positive.
\end{proof}

\subsection{A stronger inequality from a one-sided spectral bound}

\begin{theorem}\label{kernels:exp:map}
Let $\Phi$ be a unital positive linear map between unital C*-algebras. If
\begin{equation}
 0<X\preceq\sqrt2 I,\qquad \Phi(X^2)=I,
 \label{kernels:exp:hyp}
\end{equation}
then
\begin{equation}
 \boxed{\quad
 \exp(2\Phi(\log X))
 \preceq\frac{3(\Phi X)^2-I}{2}.
 \quad}
 \label{kernels:exp:mapineq}
\end{equation}
In any Hilbert-space representation of the target algebra,
\begin{equation}
 \ker\left(\frac{3(\Phi X)^2-I}{2}-e^{2\Phi(\log X)}\right)
 =\ker(I-\Phi X).
 \label{kernels:exp:mapkernel}
\end{equation}
In particular, equality as an operator holds precisely when $\Phi X=I$. Complete positivity of $\Phi$ is unnecessary.
\end{theorem}

We first prove the logarithmic moment bound used in the argument. This also records its dependence on the spectral endpoint.

\begin{lemma}\label{kernels:exp:twomoment}
Let $0<Y\preceq I$, let $\Phi$ be unital positive, and set
$H=\Phi Y$, $Q=\Phi(Y^2)$. Suppose $H<I$ and $H^2\preceq Q<H$. Put
\[
 D=I-H,\qquad C=D^{-1/2}(H-Q)D^{-1/2}.
\]
Then $0<C\preceq H<I$ and
\begin{equation}
 \Phi(\log Y)\preceq
 D^{1/2}\frac{\log C}{I-C}D^{1/2}.
 \label{kernels:exp:twomomentineq}
\end{equation}
\end{lemma}

\begin{proof}
The inequality $C\preceq H$ is equivalent to $H-Q\preceq H-H^2$. On the commutative algebra generated by $Y$, define
\[
 \Psi(b)=D^{-1/2}\Phi((I-Y)b)D^{-1/2}.
\]
This is unital positive and satisfies $\Psi(Y)=C$. The function
\[
 g(t)=\frac{\log t}{1-t}
 =-\int_0^1\frac{ds}{(1-s)+st},\qquad g(1)=-1,
\]
is operator concave, since it is a negative average of positive resolvents. Thus operator Jensen gives $\Psi(g(Y))\preceq g(C)$ and
\[
 \Phi(\log Y)=D^{1/2}\Psi(g(Y))D^{1/2}
 \preceq D^{1/2}g(C)D^{1/2}.
\]
One can obtain the needed Jensen step directly from inverse Jensen under the integral: the positive block matrix with entries $Z,I,I,Z^{-1}$ remains positive under the completely positive restriction to the algebra generated by $Y$, and its Schur complement gives $(\Psi Z)^{-1}\preceq\Psi(Z^{-1})$.
\end{proof}

\begin{lemma}\label{kernels:exp:scalar}
For $0<a\le1/\sqrt2$,
\begin{equation}
 -\log2-\frac{\log a}{1-a^2}
 \ge\frac{3(1-2a^2)}{10a^2+8a+1},
 \label{kernels:exp:scalarineq}
\end{equation}
with equality precisely at $a=1/\sqrt2$.
\end{lemma}

\begin{proof}
Let $f$ be the difference of the two sides. Then $f(1/\sqrt2)=0$, and
\[
 f'(a)=-\frac1{a(1-a^2)}-\frac{2a\log a}{(1-a^2)^2}
 +\frac{24(2a+1)(a+1)}{(10a^2+8a+1)^2}.
\]
Define the rational function
\[
 U(a)=\frac{1-a}{12}\left[\frac1a+\frac{16}{3a+1}
 +\frac4{a+1}+\frac{16}{a+3}+1\right].
\]
It satisfies $U(1)=0$ and
\[
 \frac d{da}[U(a)+\log a]
 =-\frac{(a-1)^4(9a^4+6a^3+2a^2+6a+9)}
 {12a^2(a+1)^2(a+3)^2(3a+1)^2}\le0.
\]
Hence $-\log a\le U(a)$ for $0<a<1$. Substituting this upper bound into $f'$ gives the identity and inequality
\[
 f'(a)\le\frac{P(a)}{6a(a+1)^3(a+3)(3a+1)(10a^2+8a+1)^2},
\]
where
\begin{align*}
 P(a)={}&564a^8-1412a^7-9336a^6-12640a^5\\
 &-5831a^4+39a^3+569a^2+33a-18.
\end{align*}
Here is a rational certificate of $P<0$ on $[0,1]$. On each interval $[u,v]$ in the table, write
\[
 P(u+(v-u)t)=\sum_{k=0}^8b_k\binom8k t^k(1-t)^{8-k}.
\]
Every Bernstein coefficient is negative; their maxima are
\[
\begin{array}{c|c}
 [u,v]&\max_kb_k\\\hline
 {[0,1/8]}&-28327419/4194304\\
 {[1/8,1/4]}&-11121787/9175040\\
 {[1/4,1/2]}&-181143/16384\\
 {[1/2,1]}&-49185/64
\end{array}
\]
These values are obtained by the finite formula
$b_k=\sum_{j=0}^kc_j\binom{k}{j}/\binom8j$ when
$P(u+(v-u)t)=\sum_{j=0}^8c_jt^j$. Since the Bernstein basis is nonnegative and sums to one, this is a polynomial sign certificate. Thus $f'<0$ throughout $(0,1)$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{kernels:exp:map}]
Set
\[
 Y=X/\sqrt2,\quad H=\Phi Y,\quad
 C=(H-I/2)(I-H)^{-1},\quad L=-2\Phi(\log X).
\]
Since $Y^2\preceq Y$ and $\Phi(Y^2)=I/2$, while Kadison gives $H^2\preceq I/2$, one has
$I/2<H\preceq I/\sqrt2$ and $0<C\preceq I/\sqrt2$. The strict lower inequality follows from invertibility of $Y$: if $Y\succeq\delta I$, then
$\Phi(Y-Y^2)\succeq\delta(I-H)>0$.
Lemma~\ref{kernels:exp:twomoment} gives
\[
 L\succeq F(C),\qquad F(a)=-\log2-\frac{\log a}{1-a^2}.
\]
Indeed, $H=(C+I/2)(I+C)^{-1}$, so
$2(I-H)(I-C)^{-1}=(I-C^2)^{-1}$.
For $G=[3(\Phi X)^2-I]/2$, direct substitution gives
\[
 G=\frac{10C^2+8C+I}{4(I+C)^2},\qquad
 G^{-1}-I=\frac{3(I-2C^2)}{10C^2+8C+I}.
\]
Lemma~\ref{kernels:exp:scalar} therefore implies
$L\succeq F(C)\succeq G^{-1}-I\succeq0$. Functional calculus and order reversal under inversion yield
\[
 e^{-L}\preceq(I+L)^{-1}\preceq(I+F(C))^{-1}\preceq G.
\]

For the kernel statement, the first difference
$(I+L)^{-1}-e^{-L}$ has kernel $\ker L$, since
$(1+t)^{-1}-e^{-t}>0$ for $t>0$. Furthermore,
\[
 L=\Phi(X^2-I-2\log X),\qquad
 2(I-\Phi X)=\Phi((X-I)^2).
\]
On the compact positive spectrum of $X$, the quotient
$(x^2-1-2\log x)/(x-1)^2$ has positive finite upper and lower bounds, with continuous value $2$ at $1$. Positivity of $\Phi$ shows that $L$ and $I-\Phi X$ have the same kernel. This proves one inclusion in \eqref{kernels:exp:mapkernel}; evaluating the functions on a vector in that common kernel proves the converse.
\end{proof}

\begin{corollary}\label{kernels:exp:weighted}
For a probability vector $p$, positive invertible operators $A_i\preceq2I$, and $\sum_i p_iA_i=I$,
\begin{equation}
 \exp\left(\sum_i p_i\log A_i\right)
 \preceq\frac{3(\sum_i p_i\sqrt{A_i})^2-I}{2}.
 \label{kernels:exp:weightedineq}
\end{equation}
The same conclusion holds for operator-valued integration when it defines a unital positive map on the commutative functional calculus of the positive variable and the logarithm is bounded.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{kernels:exp:map} to $X=\diag(\sqrt{A_i})$ and the unital positive map $(Z_i)\mapsto\sum_i p_iZ_i$. The integration version is the same application of the positive-map theorem.
\end{proof}

\section[Log-Euclidean completions]{Log-Euclidean completions and square-root inequalities}
\label{sec:bernstein-completion}

\begin{theorem}\label{kernels:exp:completion}
Let $n\ge3$, let $B_i>0$ belong to a unital C*-algebra, and suppose
\[
 \sum_iB_i=I,\qquad B_i\preceq\frac2nI\quad(1\le i\le n).
\]
Set $J=[I\ \cdots\ I]$, $E=\exp(n^{-1}\sum_i\log(nB_i))$ and $S_0=\sum_i\sqrt{B_i}$. Then
\begin{equation}
 E\preceq\frac{3S_0^2/n-I}{2}
 \preceq\frac{S_0^2-I}{n-1}=:G_n.
 \label{kernels:exp:simplexineq}
\end{equation}
The explicit block matrix
\begin{equation}
 K_{ii}=B_i,\qquad
 K_{ij}=-\frac{\sqrt{B_i}\sqrt{B_j}}{n-1}\quad(i\ne j)
 \label{kernels:exp:explicitK}
\end{equation}
satisfies
\begin{equation}
 0\preceq K\preceq\frac n{n-1}\diag(B_i),\qquad
 JKJ^*\preceq I-E.
 \label{kernels:exp:budget}
\end{equation}
The block coefficient $n/(n-1)$ is optimal. For finite-dimensional inputs and every rectangular $T$,
\begin{equation}
 \boxed{\quad
 \Tr\sqrt{T[I+(n-1)E]T^*}
 \le\sum_i\Tr\sqrt{TB_iT^*}.
 \quad}
 \label{kernels:exp:rootineq}
\end{equation}
The analogous inequality holds for every unitarily invariant norm. Equality in \eqref{kernels:exp:rootineq} holds precisely when
$\operatorname{ran}T^*\subseteq\bigcap_i\ker(B_i-I/n)$.
\end{theorem}

\begin{proof}
Corollary~\ref{kernels:exp:weighted} with $A_i=nB_i$ proves the first bound. Since $S_0^2\preceq nI$, the difference in the second bound is
$ (n-3)(nI-S_0^2)/(2n(n-1))\succeq0$.
The scalar simplex correlation matrix has diagonal $1$, off-diagonal $-1/(n-1)$, and spectrum $\{0,n/(n-1)\}$. Congruence by $\diag(\sqrt{B_i})$ gives the block bounds, and
\[
 JKJ^*=\frac{nI-S_0^2}{n-1}=I-G_n\preceq I-E.
\]
For optimality of the budget, take scalar inputs $B_i=1/n$. Then $E=1$, so any admissible positive $n\times n$ block has the all-ones vector in its kernel and has trace $1$. Its norm is therefore at least $1/(n-1)$. A bound $K\preceq\beta I/n$ forces $\beta\ge n/(n-1)$.
Finally $I+(n-1)E\preceq S_0^2$, so for any unitarily invariant norm, with its standard rectangular extension,
\[
 \left\|\sqrt{T[I+(n-1)E]T^*}\right\|
 \le\|TS_0\|\le\sum_i\|T\sqrt{B_i}\|
 =\sum_i\left\|\sqrt{TB_iT^*}\right\|.
\]
For equality in the trace norm, put $A=-n^{-1}\sum_i\log(nB_i)$. The proof bounds $G_n-E$ below by $(I+A)^{-1}-e^{-A}$, hence its kernel equals $\ker A$. Since
\[
 A=\frac1n\sum_i[nB_i-I-\log(nB_i)],
\]
positivity of each summand gives
$\ker A=\bigcap_i\ker(B_i-I/n)$. Strict monotonicity of the trace square root makes the displayed range condition necessary. Under that condition all the compressed inputs equal $TT^*/n$, so it is sufficient.
\end{proof}

For $n=2$, normalization gives $B_2=I-B_1$ and commutativity. The full target then holds without a cap, with $E=2\sqrt{B_1B_2}=G_2$. The $n\ge3$ equality characterization above is not asserted in this binary case.

\begin{corollary}\label{kernels:exp:congruence}
Let $A_i>0$, $S=\sum_iA_i$, and $A_i\preceq2S/n$ for every $i$, with $n\ge3$. Define
\[
 \mathcal E(A)=S^{1/2}
 \exp\left(\frac1n\sum_i\log(nS^{-1/2}A_iS^{-1/2})\right)S^{1/2}.
\]
There is one block completion with diagonal $A_i$, bound
$K\preceq n\diag(A_i)/(n-1)$, and sum at most $S-\mathcal E(A)$. For finite-dimensional inputs, every rectangular $T$, and every unitarily invariant norm,
\[
 \left\|\sqrt{T[S+(n-1)\mathcal E(A)]T^*}\right\|
 \le\sum_i\left\|\sqrt{TA_iT^*}\right\|.
\]
\end{corollary}

\begin{proof}
Normalize by $B_i=S^{-1/2}A_iS^{-1/2}$, apply Theorem~\ref{kernels:exp:completion}, and transform its explicit block by the common congruence $S^{1/2}$. Apply the norm inequality with $TS^{1/2}$.
\end{proof}

\begin{remark}[Semidefinite matrix extension]\label{kernels:exp:singular}
For normalized semidefinite matrices, use
$B_i^{(\varepsilon)}=(B_i+\varepsilon I)/(1+n\varepsilon)$. The cap $2I/n$ is preserved, and $E(B^{(\varepsilon)})$ has a norm limit. To see existence, let $P_i$ project onto $\ker B_i$, put $Q=n^{-1}\sum_iP_i$, and let $P$ project onto
$\ker Q=\bigcap_i\operatorname{ran}B_i$. Write $\log_+B_i$ for the logarithm on its range, extended by zero. Then
\[
 \frac1n\sum_i\log(nB_i^{(\varepsilon)})
 =(\log\varepsilon)Q+C+o(1),\qquad
 C=(\log n)I+\frac1n\sum_i\log_+B_i.
\]
Relative to $\ker Q\oplus(\ker Q)^\perp$, the second diagonal block tends uniformly to $-\infty$, with gap of order $|\log\varepsilon|$, while the off-diagonal block remains bounded. Finite-dimensional spectral perturbation, or the Schur complement across these blocks, therefore gives
\[
 E(B^{(\varepsilon)})\longrightarrow P\exp(PCP|_{P\C^d})P.
\]
Thus \eqref{kernels:exp:simplexineq}--\eqref{kernels:exp:rootineq} pass to the limit, as does the explicit block. This statement does not assert Loewner monotonicity of the regularized exponentials. For singular $S$ in the congruence formulation, work on its support.
\end{remark}

\section[The full moment function]{The full moment function and variational improvement}
\label{sec:bernstein-variational}

For $M>1$ and $0\le r<1-M^{-1/2}$, define
\begin{equation}
 \begin{split}
 h&=\frac{1-r}{\sqrt M},\qquad
 a=\frac{h-1/M}{1-h},\\
 F_M(r)&=-\log M-\frac{2(1-h)}{1-a}\log a.
 \end{split}
 \label{kernels:exp:FM}
\end{equation}
If $\Phi(X^2)=I$ and $X\preceq\sqrt M I$, then $R=I-\Phi X$ has spectrum in this interval. Lemma~\ref{kernels:exp:twomoment}, applied to $X/\sqrt M$, gives
\begin{equation}
 -2\Phi(\log X)\succeq F_M(R),\qquad
 e^{2\Phi(\log X)}\preceq[I+F_M(R)]^{-1}.
 \label{kernels:exp:FMbound}
\end{equation}
The scalar bound is sharp from these two moments: the probability on $\{a,1\}$ with mass $(1-h)/(1-a)$ at $a$ has first moment $h$, second moment $1/M$, and attains the displayed logarithmic bound.

The tangent is
\[
 F_M'(0)=c(M):=\frac{2(M-1-\log M)}{(\sqrt M-1)^2},\qquad c(1)=4.
\]
Define
\begin{equation}
 \kappa_{\rm res}(M)=
 \inf_{0<r<1-M^{-1/2}}
 \frac{F_M(r)}{[1+F_M(r)](2r-r^2)}.
 \label{kernels:exp:kappares}
\end{equation}
Then \eqref{kernels:exp:FMbound} proves the stronger, precisely specified coefficient inequality
\begin{equation}
 e^{2\Phi(\log X)}
 \preceq I-\kappa_{\rm res}(M)[I-(\Phi X)^2].
 \label{kernels:exp:variational}
\end{equation}
In fact the coefficient is optimal for the operator inequality
itself. We prove necessity below by determining the range of the
logarithmic moment.

At $M=2$, Lemma~\ref{kernels:exp:scalar} gives a strict inequality for every interior $r$. The endpoint limits of the ratio in \eqref{kernels:exp:kappares} are $c(2)/2>3/2$ and $2$. Compactness away from the endpoints therefore gives
\[
 \kappa_{\rm res}(2)>3/2.
\]
Numerically it is approximately $1.531385928$; the assertion is \eqref{kernels:exp:kappares}. Thus the elementary coefficient $3/2$ in
Theorem~\ref{kernels:exp:map} can be strictly increased.

\subsection{Attainment of the logarithmic moment}
\begin{theorem}\label{logrange}
Let $0<H<I$ and $H^2\prec Q\prec H$ be $d$-dimensional matrices, with
no commutativity assumption. Set $D=I-H$,
$C=D^{-1/2}(H-Q)D^{-1/2}$ and
\[
 L_0(H,Q)=D^{1/2}\frac{-\log C}{I-C}D^{1/2}.
\]
For all finite UCP realizations with
$0<Y\preceq I$, $\Phi Y=H$ and $\Phi(Y^2)=Q$, the closed range of
$-\Phi(\log Y)$ in operator norm is
\[
 L_0(H,Q)+M_d^+,\qquad d=\dim H .
\]
Commutative source algebras of size at most $d+2$ suffice.
For every $Z\succeq0$, the value $L_0+Z$ is attained if and only if
\[
 \ker(D^{-1/2}ZD^{-1/2})\quad\text{reduces }C.
\]
In every attainable case $d+2$ atoms suffice. This includes every $Z\succ0$.
The least value is attained with at most $d+1$ atoms, also when
$H^2\preceq Q$ and $Q\prec H$.
\end{theorem}
\begin{proof}
Lemma~\ref{kernels:exp:twomoment} gives necessity. On $\sigma(C)$
use the effects
\[
 d\mu(y)=D^{1/2}(I-C)^{-1}dE_C(y)D^{1/2},
\]
where $E_C$ is the spectral resolution. The remaining mass at $1$
is positive since $C\preceq H$ gives $I-C\succeq D$.
The integrals of $1-y$ and $y(1-y)$ are $D$ and $H-Q$, and that
of $-\log y$ is $L_0$. Thus all three moments are attained.

We first examine the equality directions. Write $\mu$ for the
matrix weights of an arbitrary realization. On $(0,1)$ pass to
\[
 d\nu(y)=(1-y)D^{-1/2}d\mu(y)D^{-1/2},\qquad
 g(y)=\frac{-\log y}{1-y}.
\]
This is a positive operator-valued probability measure of mean $C$.
The normalized increment is
$W=\int g\,d\nu-g(C)=D^{-1/2}ZD^{-1/2}$.
Conversely a finite such law gives the required original law whenever
\[
 \int(1-y)^{-1}d\nu(y)\preceq D^{-1}.
\]
Indeed, undo the change of weights and put the remaining mass at one.
At the spectral law of $C$ this last inequality is strict since
$H^2\prec Q$ gives $C\prec H$.

Realize $\nu$ as the compression by an isometry $V$ of a spectral
measure with operator $T$. For finitely many atoms, stack the square
roots of the weights and take $T$ diagonal by blocks. Write $T$ in the
splitting determined by $V$ as
$\left(\begin{smallmatrix}C&B^*\\ B&A\end{smallmatrix}\right)$.
Since $g(y)=\int_0^1(1-s+sy)^{-1}\,ds$, the increment $W$ integrates
positive inverse Jensen gaps. At $0<s<1$ the quadratic gap on $v$
vanishes precisely when
\[
 B((1-s)I+sC)^{-1}v=0.
\]
Indeed the compressed inverse is the inverse of the Schur complement,
which subtracts $s^2B^*((1-s)I+sA)^{-1}B$ from $(1-s)I+sC$.
Conjugating by the inverse square root of the latter proves the
criterion. Continuity and expansion near $s=0$ now give
$\ker W=\bigcap_{k\ge0}\ker BC^k$. This subspace reduces $C$.

Conversely split off $\ker W$ and use the spectral law there.
On its orthogonal complement write $C_1,W_1$ for the restrictions,
so $W_1\succ0$ if this space is nonzero. Take $U$ in a closed ball
about $W_1$ inside the positive definite cone. Put
$\delta=e^{-1/\varepsilon}$, $P=I-\varepsilon U$ and
$C'=P^{-1/2}(C_1-\delta\varepsilon U)P^{-1/2}$.
Use mass $\varepsilon U$ at $\delta$ and the spectral law of $C'$
conjugated by $P^{1/2}$ for the rest. For small $\varepsilon>0$
the spectrum stays inside $(0,1)$, the mean is $C_1$ and the inverse
moment tends uniformly to $(I-C_1)^{-1}$. The strict bound on the
full inverse moment therefore persists. Since $\varepsilon g(\delta)
=1/(1-\delta)$, the increment on this block is $U+R_\varepsilon(U)$
with a continuous remainder tending uniformly to zero.
Brouwer's fixed point theorem applied to $U\mapsto W_1-R_\varepsilon(U)$
on that ball gives the desired law. The two spectral laws together
use at most $d$ atoms, with at most one further atom at each of $\delta$ and $1$.
Finally $Z+\varepsilon I$ tends to any $Z\succeq0$, proving the closure
assertion.
\end{proof}

\begin{theorem}[The sharp spectral function]\label{bestmoment}
Fix $M>1$ and write $R=I-\Phi X$ for $0<X\preceq\sqrt M I$,
$\Phi$ unital positive and $\Phi(X^2)=I$.
For a continuous nonnegative $h$ on $[0,1-M^{-1/2})$, the universal
inequality
\begin{equation}\label{eq:best}
 I-\exp(2\Phi(\log X))\succeq h(R)
\end{equation}
holds if and only if
\[
 h(r)\le \frac{F_M(r)}{1+F_M(r)}
 \qquad(0\le r<1-M^{-1/2}).
\]
Testing commutative inputs with at most four atoms and output $M_2$
already suffices. In particular $\kappa_{\rm res}(M)$ in
\eqref{kernels:exp:kappares} is the largest coefficient in
\eqref{kernels:exp:variational}.
\end{theorem}
\begin{proof}
Sufficiency is \eqref{kernels:exp:FMbound}. For necessity first
take $X=I$, giving $h(0)=0$. For a two-dimensional $R$ with spectrum
strictly inside the stated interval set $H=(I-R)/\sqrt M$ and
$Q=I/M$. Theorem~\ref{logrange} applies. On rescaling
$X=\sqrt M Y$ the closed range of $-2\Phi(\log X)$ therefore
contains every $L\succeq F_M(R)$. Indeed
$2L_0(H,Q)-(\log M)I=F_M(R)$ by \eqref{kernels:exp:FM}.
It follows that $I-e^{-L}\succeq h(R)$ for all these $L$.
The same implication holds for $R=r vv^*$ with $v$ a unit vector
and $r$ interior: approximate the zero eigenvalue by positive values
and add the corresponding change in $F_M$ to $L$.

Fix $b=F_M(r)>0$, which is positive by strict scalar logarithmic
Jensen on the two-point model. Thus for all $L\succeq b vv^*$,
$I-e^{-L}\succeq h(r)vv^*$. Take $L=\diag(a,B)$ with
$0<a<b<B$, choosing $|v_1|^2=(1/b-1/B)/(1/a-1/B)$.
By the rank-one comparison formula,
\[
 h(r)\le\left(\frac{|v_1|^2}{1-e^{-a}}+
                 \frac{1-|v_1|^2}{1-e^{-B}}\right)^{-1}.
\]
Let $B\to\infty$ and $a\downarrow0$ to obtain $b/(1+b)$.
Taking $h(r)=c(2r-r^2)$ proves the coefficient assertion.
\end{proof}

\begin{corollary}\label{momentlimit}
Without the upper spectral cap the largest universal coefficient
in \eqref{kernels:exp:unrestrictedmapineq} is $\kappa_0$, already
for four scalar atoms with two-dimensional matrix weights.
In fact $\kappa_{\rm res}(M)\downarrow\kappa_0$ as $M\to\infty$.
\end{corollary}
\begin{proof}
The constants decrease by inclusion of the input classes and are
bounded below by Corollary~\ref{kernels:exp:unrestrictedmap}.
For fixed $0<r<1$, \eqref{kernels:exp:FM} gives
$a\sqrt M\to1-r$ and $(1-h)/(1-a)=1+O(M^{-1/2})$.
Thus $F_M(r)\to -2\log(1-r)$. Substituting
$r=1-e^{-t/2}$ in \eqref{kernels:exp:kappares} bounds the limit
above by $t/[(1+t)(1-e^{-t})]$ for every $t>0$.
Take the infimum and use Theorem~\ref{bestmoment}.
\end{proof}

\begin{corollary}\label{capmeaning}
For $1<M<n$, the inequality
$\exp(2\Phi(\log X))\preceq [n(\Phi X)^2-I]/(n-1)$
under the same normalization holds for all unital positive maps
if and only if $\kappa_{\rm res}(M)\ge n/(n-1)$.
\end{corollary}
This follows by taking $c=n/(n-1)$. Thus any further increase of
the cap for the original $n$-tuple problem must use some feature
beyond these moments for arbitrary positive maps. The four-atom
witnesses have operator-valued weights. They need not be equal-weight
tuples.

For the $n$-tuple target, set
$G_n(r)=[n(1-r)^2-1]/(n-1)$. The full simplex completion follows whenever
\[
 F_M(r)\ge G_n(r)^{-1}-1
\]
on the spectrum of $R$. In particular, the largest endpoint cap given by these steps is the scalar quantity
\begin{equation}
 M_n^{\rm res}=
 \sup\left\{1<M<n:\ F_M(r)\ge G_n(r)^{-1}-1
 \text{ for all }0\le r<1-M^{-1/2}\right\}.
 \label{kernels:exp:Mres}
\end{equation}
The admissible caps form an interval: increasing $M$ enlarges the scalar moment class, decreases its sharp lower bound $F_M$, and enlarges the range of $r$. At $M=2$, the strict scalar inequality, the positive derivative gap at zero, and the divergent gap at the other endpoint imply by continuity that $M_n^{\rm res}>2$ for every $n\ge3$. Also $M_n^{\rm res}<n$. At $M=n$ the reciprocal target diverges faster than $F_n$ near its endpoint, so one can choose a fixed interior value of $r$ at which the comparison fails strictly. Continuity in $M$ preserves that failure throughout a neighborhood below $n$. This establishes a rigorous enlargement beyond the clean cap $2/n$ without treating a numerical threshold as a theorem.

\section[The exponential completion cap]{Upper and lower bounds for the spectral cap}
\label{sec:bernstein-open}

The cap cannot reach one. The following family proves the strict upper
bound for each $n$ in the same dimension.
\begin{proposition}\label{alln}
For every $n\ge3$ some positive definite real two-by-two matrices
$B_i$ with $\sum B_i=I$ admit no positive block matrix with diagonal
$B_i$ and $JKJ^*\preceq I-E$, even without the upper block bound.
\end{proposition}
\begin{proof}
Let $P$ project onto $e_1$ and $Q$ onto $(4,3)^T/5$.
For small $x>0$, take $n-2$ copies of
$[P+x(I-P)]/[2(n-2)]$, one term $x[Q+x(I-Q)]/2$,
and the remaining term $B_n$ making the sum one. The last term
converges to $I-P/2$. Compression of a positive completion to $e_2$
in each block gives a Gram matrix. Its first $n-1$ vectors have norms
$O(\sqrt x)$ and its last has norm $1-O(x)$. Thus
$\langle e_2,JKJ^*e_2\rangle\ge1-O(\sqrt x)$ by the reverse triangle
inequality. On the other hand
\[
 \log E=(\log x)H+O(1),\qquad
 H=\frac{(n-2)(I-P)+2I-Q}{n}.
\]
The smaller eigenvalue $\mu$ of $H$ is simple and at most
$34/(25n)<1/2$. Its eigenvector has nonzero second coordinate
since $H_{12}\ne0$. Dividing by $\log x$ gives norm convergence
to $H$. The top eigenprojection of $\log E$ thus converges to the
lower eigenprojection of $H$, and its top eigenvalue is
$\mu\log x+O(1)$. Consequently $E_{22}\ge c_n x^\mu$ for some
$c_n>0$ and all sufficiently small $x$, contradicting the required
bound.
\end{proof}

\begin{question}[The spectral cap]\label{question:bernstein-completion}
For each $n\ge3$, what is the supremum $\tau_n$ of the numbers
$\tau\in[1/n,1]$ for which every normalized positive definite matrix
tuple with $B_i\preceq\tau I$ admits
\[
 K\succeq0,\quad K_{ii}=B_i,\quad K\preceq\frac n{n-1}\diag(B_i),
 \quad JKJ^*\preceq I-E(B)?
\]
\end{question}
By \eqref{kernels:exp:Mres} and Proposition~\ref{alln},
$2/n<M_n^{\rm res}/n\le\tau_n<1$. The endpoint is included in
each finite dimension. Mix the tuple with the scalar tuple $I/n$,
then take a convergent subsequence of the bounded completions.
The accompanying \texttt{check\_constants.py} encloses the one-step
constant by rational Taylor bounds and checks the four Bernstein coefficient
maxima in Lemma~\ref{kernels:exp:scalar}. The numerical evaluation of
$\kappa_{\rm res}(2)$ there is illustrative.
\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}